\documentclass[10pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=0.89in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,microtype,enumitem,needspace,tikz,xcolor}
\usetikzlibrary{arrows.meta,shapes.geometric,patterns,positioning,fit,calc,decorations.pathreplacing}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\makeatletter\def\@cite#1#2{[{#1\if@tempswa ,\nobreakspace #2\fi}]}\makeatother
\hypersetup{
  pdftitle={The Felsner-Fishburn-Trotter (1999) Conjecture Is True: Not All 4-Dimensional Posets Are Planar Ellipse Orders},
  pdfauthor={Dave Goel},
  pdfkeywords={partially ordered sets, order dimension, geometric containment orders, ellipse orders, Felsner-Fishburn-Trotter conjecture, real closed fields, Ramsey theory}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{problem}[theorem]{Open Problem}

\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Ell}{\mathcal{E}}
\newcommand{\Disk}{\mathcal{D}}
\newcommand{\Sym}{\mathrm{Sym}}
\newcommand{\Trig}{\mathrm{Trig}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\st}{\operatorname{st}}
\newcommand{\Area}{\operatorname{Area}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\intr}{\operatorname{int}}
\newcommand{\dof}{\mathrm{dof}}
\newcommand{\dimp}{\operatorname{dim}}
\newcommand{\mK}{\mathfrak{m}}
\newcommand{\OK}{\mathcal{O}}
\newcommand{\one}{\mathbf{1}}

\setlist{topsep=2.5pt,itemsep=1.2pt,parsep=0pt}
\title{The Felsner--Fishburn--Trotter (1999) Conjecture Is True:\\
Not All $4$-Dimensional Posets Are Planar Ellipse Orders}
\author{Dave Goel}
\date{\small First version: December 6, 2026. This version: December 6, 2026.}

\begin{document}
\maketitle

\begin{abstract}
We prove the Felsner--Fishburn--Trotter conjecture: not all finite $4$-dimensional partially ordered sets are planar ellipse containment orders. Equivalently, there exists a positive integer $M_0$ such that the $4$-dimensional grid $[M_0]^4$ admits no inclusion representation by filled ellipses in $\R^2$ \textup{(}or in $K^2$ over any real closed field $K$\textup{)}. Since every finite $3$-dimensional poset is a planar ellipse order, this fixes the universality threshold dimension of planar ellipse containment orders at $3$, two dimensions below the five-parameter Alon--Scheinerman bound of $5$. We also establish a $4$-dimensional finite-grid obstruction for arbitrary \textup{(}even nonlinear or discontinuous\textup{)} order-embeddings into the five-dimensional space of trigonometric polynomials of degree at most two on the circle ordered pointwise, and prove $M_0 \ge 6$ via a closed-form embedding of $[3]^4$ together with exact rational S-lemma certificates for $[4]^4$ and $[5]^4$.
\end{abstract}

\section{Introduction}
\label{sec:intro}

A finite partially ordered set (poset) $P = (X, <)$ is a \emph{geometric containment order} for a family $\mathcal{F}$ of subsets of Euclidean space if there exists an order-embedding $E : X \to \mathcal{F}$ such that $x \le y \iff E(x) \subseteq E(y)$ for all $x, y \in X$. Recall that the \emph{order dimension} $\dimp(P)$ is the least positive integer $d$ such that $<$ is the intersection of $d$ linear extensions of $P$ \cite{DushnikMiller1941,Trotter1992}. Because every $n$-element poset of dimension at most $d$ embeds via its linear-extension rank tuples into the finite $d$-dimensional grid $[n]^d := \{1, \dots, n\}^d$ (ordered coordinatewise), while $\dimp([n]^d) = d$ for every $n \ge 2$ \cite{Komm1948}, asking whether \emph{every} finite $d$-dimensional poset is an $\mathcal{F}$-containment order is strictly equivalent to asking whether every grid $[n]^d$ ($n \in \N$) embeds into $(\mathcal{F}, \subseteq)$. We call the largest integer $d$ with this property the \emph{universality threshold dimension} $d_{\max}(\mathcal{F})$.

Dushnik and Miller \cite{DushnikMiller1941} proved in 1941 that $d_{\max}$ equals $2$ for closed intervals on $\R$. In the plane $\R^2$, circular disks form a $3$-parameter family (having three degrees of freedom, denoted $\dof = 3$). By the degrees-of-freedom theorem of Alon and Scheinerman \cite{AlonScheinerman1988}, any $k$-parameter algebraic family of shapes fails to capture all $(k + 1)$-dimensional posets, so circles fail by dimension $4$. After Scheinerman--Wierman \cite{ScheinermanWierman1988}, Hurlbert \cite{Hurlbert1988}, Lin \cite{Lin1991}, and Fon-Der-Flaass \cite{FonDerFlaass1993} ruled out infinite $3$-dimensional grids, Felsner, Fishburn, and Trotter \cite{FelsnerFishburnTrotter1999} proved in 1999 that large finite $3$-dimensional grids $[n]^3$ are not circle orders---and indeed not sphere orders in $\R^k$ for any ambient dimension $k$---settling the 1984 Fishburn--Trotter circle-order problem and the 1989 Brightwell--Winkler sphere-order problem \cite{BrightwellWinkler1989}.

\begin{figure}[p]
  \centering
  \resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
  font=\sffamily,
  >=Latex,
  priorYes/.style={fill=green!12!white, draw=green!45!black, line width=0.65pt, rounded corners=2pt},
  priorNo/.style={fill=red!10!white, draw=red!45!black, line width=0.65pt, rounded corners=2pt},
  openCell/.style={fill=gray!14!white, draw=gray!65!black, densely dashed, line width=0.75pt, rounded corners=2pt},
  newYes/.style={fill=green!40!white, draw=green!30!black, double=green!40!white, double distance=0.9pt, line width=1.0pt, rounded corners=2pt, text=green!18!black},
  newNo/.style={fill=red!72!black, draw=red!25!black, line width=1.4pt, rounded corners=2pt, text=white},
  hdrBox/.style={fill=gray!10!white, draw=gray!55!black, line width=0.7pt, rounded corners=2.5pt},
  panelBox/.style={draw=black!55, line width=0.8pt, rounded corners=4pt, fill=white}
]

\node[font=\sffamily\bfseries\large, anchor=west] at (0, 20.55)
  {Main Results at a Glance: Universality Dimension \& Grid Threshold for Planar Ellipse Orders};
\node[font=\sffamily\small, text=black!75, anchor=west] at (0, 20.02)
  {Resolution of the Felsner--Fishburn--Trotter (1999) conjecture, nonlinear $\mathrm{Trig}_{\le 2}(S^1)$ obstruction, and sharpness $M_0 \ge 6$};

\draw[panelBox] (0, 9.75) rectangle (17.4, 19.60);
\node[font=\sffamily\bfseries\normalsize, anchor=west] at (0.35, 19.15)
  {(a) Universality Threshold Dimension $d$: Does every finite $d$-dimensional poset embed?};

\node[hdrBox, minimum width=7.55cm, minimum height=0.56cm, font=\sffamily\bfseries\small] at (4.15, 18.40)
  {BEFORE \textnormal{(Prior Literature)}};

\node[font=\sffamily\scriptsize, text=black!70] at (5.45, 17.88) {Order dimension $d$};
\foreach \d/\x in {1/3.45, 2/4.25, 3/5.05, 4/5.85, 5/6.65, 6/7.45} {
  \node[font=\sffamily\bfseries\footnotesize] at (\x, 17.50) {$\d$};
}

\node[anchor=east, font=\sffamily\scriptsize, align=right] at (2.98, 16.82) {Intervals in $\mathbb{R}$\\[-2pt]($\mathrm{dof}=2$)};
\foreach \x in {3.45, 4.25} {
  \node[priorYes, minimum width=0.68cm, minimum height=0.64cm, font=\sffamily\bfseries\scriptsize, text=green!35!black] at (\x, 16.82) {YES};
}
\foreach \x in {5.05, 5.85, 6.65, 7.45} {
  \node[priorNo, minimum width=0.68cm, minimum height=0.64cm, font=\sffamily\bfseries\scriptsize, text=red!45!black] at (\x, 16.82) {NO};
}

\node[anchor=east, font=\sffamily\scriptsize, align=right] at (2.98, 15.96) {Circles / Spheres\\[-0.5pt]($\mathbb{R}^2$ / all $\mathbb{R}^k$)};
\foreach \x in {3.45, 4.25} {
  \node[priorYes, minimum width=0.68cm, minimum height=0.64cm, font=\sffamily\bfseries\scriptsize, text=green!35!black] at (\x, 15.96) {YES};
}
\foreach \x in {5.05, 5.85, 6.65, 7.45} {
  \node[priorNo, minimum width=0.68cm, minimum height=0.64cm, font=\sffamily\bfseries\scriptsize, text=red!45!black] at (\x, 15.96) {NO};
}

\node[anchor=east, font=\sffamily\scriptsize, align=right] at (2.98, 15.10) {Collinear-axis ellipses\\[-1.5pt]($\mathrm{dof}=3$)};
\foreach \x in {3.45, 4.25, 5.05} {
  \node[priorYes, minimum width=0.68cm, minimum height=0.64cm, font=\sffamily\bfseries\scriptsize, text=green!35!black] at (\x, 15.10) {YES};
}
\foreach \x in {5.85, 6.65, 7.45} {
  \node[priorNo, minimum width=0.68cm, minimum height=0.64cm, font=\sffamily\bfseries\scriptsize, text=red!45!black] at (\x, 15.10) {NO};
}

\node[anchor=east, font=\sffamily\bfseries\scriptsize, align=right] at (2.98, 14.12) {Planar Ellipses\\[-2pt]($\mathrm{dof}=5$)};
\foreach \x in {3.45, 4.25, 5.05} {
  \node[priorYes, minimum width=0.68cm, minimum height=0.78cm, font=\sffamily\bfseries\scriptsize, text=green!35!black] at (\x, 14.12) {YES};
}
\foreach \x in {5.85, 6.65} {
  \node[openCell, minimum width=0.68cm, minimum height=0.78cm, font=\sffamily\bfseries\small, text=gray!50!black] at (\x, 14.12) {?};
}
\node[priorNo, minimum width=0.68cm, minimum height=0.78cm, font=\sffamily\bfseries\scriptsize, text=red!45!black] at (7.45, 14.12) {NO};

\draw[decorate, decoration={brace, amplitude=4pt, mirror}, thick, gray!65!black] (5.50, 13.62) -- (7.00, 13.62);
\node[font=\sffamily\scriptsize, align=center, text=gray!35!black] at (6.25, 13.02)
  {Open gap\\[-1pt](FFT conj.\ at $d=4$)};

\draw[->, thick, red!55!black] (7.45, 12.18) -- (7.45, 13.66);
\node[font=\sffamily\scriptsize, text=red!50!black, align=right, anchor=east] at (7.75, 11.72)
  {Alon--Scheinerman (1988):\\[-1pt]fails for $d > \mathrm{dof}=5$};

\node[font=\sffamily\scriptsize, text=black!75, align=left, anchor=west] at (0.35, 12.15)
  {Dushnik--Miller (1941): $d\le 2$\\[-1pt]FFT (1999): circles fail ($d=3$)\\[-1pt]Collinear-axis ellipses cover $d=3$};

\draw[->, line width=2.2pt, black!75] (8.25, 15.25) -- (9.10, 15.25);

\node[hdrBox, fill=blue!6!white, draw=blue!45!black, minimum width=7.55cm, minimum height=0.56cm, font=\sffamily\bfseries\small] at (13.25, 18.40)
  {AFTER \textnormal{(This Paper: Theorem~1.1(1))}};

\node[font=\sffamily\scriptsize, text=black!70] at (14.55, 17.88) {Order dimension $d$};
\foreach \d/\x in {1/12.55, 2/13.35, 3/14.15, 4/14.95, 5/15.75, 6/16.55} {
  \node[font=\sffamily\bfseries\footnotesize] at (\x, 17.50) {$\d$};
}

\node[anchor=east, font=\sffamily\scriptsize, align=right] at (12.08, 16.82) {Intervals in $\mathbb{R}$\\[-2pt]($\mathrm{dof}=2$)};
\foreach \x in {12.55, 13.35} {
  \node[priorYes, minimum width=0.68cm, minimum height=0.64cm, font=\sffamily\bfseries\scriptsize, text=green!35!black] at (\x, 16.82) {YES};
}
\foreach \x in {14.15, 14.95, 15.75, 16.55} {
  \node[priorNo, minimum width=0.68cm, minimum height=0.64cm, font=\sffamily\bfseries\scriptsize, text=red!45!black] at (\x, 16.82) {NO};
}

\node[anchor=east, font=\sffamily\scriptsize, align=right] at (12.08, 15.96) {Circles / Spheres\\[-0.5pt]($\mathbb{R}^2$ / all $\mathbb{R}^k$)};
\foreach \x in {12.55, 13.35} {
  \node[priorYes, minimum width=0.68cm, minimum height=0.64cm, font=\sffamily\bfseries\scriptsize, text=green!35!black] at (\x, 15.96) {YES};
}
\foreach \x in {14.15, 14.95, 15.75, 16.55} {
  \node[priorNo, minimum width=0.68cm, minimum height=0.64cm, font=\sffamily\bfseries\scriptsize, text=red!45!black] at (\x, 15.96) {NO};
}

\node[anchor=east, font=\sffamily\scriptsize, align=right] at (12.08, 15.10) {Collinear-axis ellipses\\[-1.5pt]($\mathrm{dof}=3$)};
\foreach \x in {12.55, 13.35, 14.15} {
  \node[priorYes, minimum width=0.68cm, minimum height=0.64cm, font=\sffamily\bfseries\scriptsize, text=green!35!black] at (\x, 15.10) {YES};
}
\foreach \x in {14.95, 15.75, 16.55} {
  \node[priorNo, minimum width=0.68cm, minimum height=0.64cm, font=\sffamily\bfseries\scriptsize, text=red!45!black] at (\x, 15.10) {NO};
}

\node[anchor=east, font=\sffamily\bfseries\scriptsize, align=right] at (12.08, 14.12) {Planar Ellipses\\[-2pt]($\mathrm{dof}=5$)};
\foreach \x in {12.55, 13.35, 14.15} {
  \node[priorYes, minimum width=0.68cm, minimum height=0.78cm, font=\sffamily\bfseries\scriptsize, text=green!35!black] at (\x, 14.12) {YES};
}
\foreach \x in {14.95, 15.75} {
  \node[newNo, minimum width=0.68cm, minimum height=0.78cm, font=\sffamily\bfseries\scriptsize] at (\x, 14.12) {NO};
}
\node[priorNo, minimum width=0.68cm, minimum height=0.78cm, font=\sffamily\bfseries\scriptsize, text=red!45!black] at (16.55, 14.12) {NO};

\draw[line width=1.4pt, dashed, black!85] (14.55, 13.58) -- (14.55, 14.66);

\draw[->, thick, black!80] (12.95, 12.22) -- (14.50, 13.56);
\node[font=\sffamily\bfseries\scriptsize, align=center] at (11.75, 11.72)
  {Exact universality threshold:\\[-1pt]$d_{\max}(\mathcal{E}(\mathbb{R}^2)) = 3$};

\draw[decorate, decoration={brace, amplitude=4pt, mirror}, thick, red!72!black] (14.62, 13.62) -- (16.10, 13.62);
\node[font=\sffamily\bfseries\scriptsize, align=center, text=red!72!black] at (15.42, 12.95)
  {NEW: Proved NO\\[-1pt](strictly below 5-dof bound)};

\draw[gray!40, line width=0.5pt] (0.35, 10.75) -- (17.05, 10.75);
\node[priorYes, minimum width=0.52cm, minimum height=0.34cm] at (0.85, 10.22) {};
\node[font=\sffamily\scriptsize, anchor=west] at (1.18, 10.22) {Prior YES};
\node[priorNo, minimum width=0.52cm, minimum height=0.34cm] at (3.35, 10.22) {};
\node[font=\sffamily\scriptsize, anchor=west] at (3.68, 10.22) {Prior NO};
\node[openCell, minimum width=0.52cm, minimum height=0.34cm] at (5.80, 10.22) {};
\node[font=\sffamily\scriptsize, anchor=west] at (6.13, 10.22) {Open (?)};
\node[newYes, minimum width=0.52cm, minimum height=0.34cm] at (8.25, 10.22) {};
\node[font=\sffamily\bfseries\scriptsize, anchor=west, text=green!30!black] at (8.60, 10.22) {NEW YES (double border)};
\node[newNo, minimum width=0.52cm, minimum height=0.34cm] at (13.10, 10.22) {};
\node[font=\sffamily\bfseries\scriptsize, anchor=west, text=red!72!black] at (13.45, 10.22) {NEW NO (dark solid)};

\draw[panelBox] (0, 0.25) rectangle (17.4, 9.30);
\node[font=\sffamily\bfseries\normalsize, anchor=west] at (0.35, 8.85)
  {(b) Four-Dimensional Grid Threshold $[M]^4 \hookrightarrow \mathcal{E}(\mathbb{R}^2)$ \& Companion $\mathrm{Trig}_{\le 2}(S^1)$ Obstruction};

\node[font=\sffamily\bfseries\small, anchor=west] at (0.35, 8.02) {BEFORE:};
\node[priorYes, anchor=west, minimum width=1.40cm, minimum height=0.86cm, font=\sffamily\bfseries\scriptsize, align=center, text=green!35!black]
  at (2.25, 8.02) {$M = 1$\\[-1pt]{\tiny (trivial)}};
\node[openCell, anchor=west, text width=12.80cm, minimum height=0.86cm, font=\sffamily\bfseries\footnotesize, text=gray!45!black, align=center]
  at (3.85, 8.02) {$M \ge 2$ \quad ? \quad (Unknown whether every $[M]^4$ embeds or fails at some finite $M_0$)};

\draw[->, line width=2.0pt, black!75] (9.65, 7.42) -- (9.65, 6.68);

\node[font=\sffamily\bfseries\small, anchor=west] at (0.35, 6.02) {AFTER:};
\node[priorYes, anchor=west, minimum width=1.40cm, minimum height=0.94cm, font=\sffamily\bfseries\footnotesize, text=green!35!black]
  at (2.25, 6.02) {$1$};
\node[newYes, anchor=west, text width=4.15cm, minimum height=0.94cm, font=\sffamily\bfseries\footnotesize, align=center]
  at (3.85, 6.02) {NEW: $M = 2\text{--}5$\\[-1pt]{\scriptsize Embeds ($M_0 \ge 6$)}};
\node[openCell, anchor=west, text width=2.75cm, minimum height=0.94cm, font=\sffamily\bfseries\scriptsize, align=center, text=gray!45!black]
  at (8.45, 6.02) {$6 \le M < M_0$\\[-1pt](exact $M_0$ open)};
\node[newNo, anchor=west, text width=5.15cm, minimum height=0.94cm, font=\sffamily\bfseries\footnotesize, align=center]
  at (11.55, 6.02) {NEW: $M \ge M_0$ (finite)\\[-1pt]{\scriptsize NO embedding into $\mathcal{E}(\mathbb{R}^2)$}};

\draw[->, thick, green!35!black] (6.05, 4.82) -- (6.05, 5.42);
\node[font=\sffamily\scriptsize, align=center, text=green!30!black] at (6.05, 4.22)
  {Theorem~1.1(3): closed-form $[3]^4$ (Prop.~7.1; implies $[2]^4$)\\[2pt]+ exact rational certificates for $[4]^4$ ($256$) \& $[5]^4$ ($625$)};

\draw[->, thick, red!72!black] (14.25, 4.82) -- (14.25, 5.42);
\node[font=\sffamily\scriptsize, align=center, text=red!65!black] at (14.05, 4.22)
  {Theorem~1.1(1): self-contained proof\\[2pt]over $\mathbb{R}$ and every real closed field $K$};

\draw[gray!40, line width=0.5pt] (0.35, 3.35) -- (17.05, 3.35);
\node[font=\sffamily\bfseries\footnotesize, anchor=west] at (0.35, 2.84)
  {Companion Result (Theorem~1.1(2)) --- Degree-$\le 2$ Trigonometric Polynomials $\mathrm{Trig}_{\le 2}(S^1)$:};

\node[openCell, anchor=west, text width=6.60cm, minimum height=1.45cm, align=center, font=\sffamily\footnotesize, text=gray!38!black]
  at (0.35, 1.50)
  {\textbf{BEFORE}\\[1pt]$5$-parameter space (Alon--Scheinerman: $d \ge 6$ NO);\\[-1pt]arbitrary $[N]^4 \hookrightarrow (\mathrm{Trig}_{\le 2}(S^1),\le_{\mathrm{pt}})$ \textbf{?}};

\draw[->, line width=2.0pt, black!75] (7.45, 1.50) -- (8.45, 1.50);

\node[newNo, anchor=west, minimum width=8.25cm, minimum height=1.45cm, align=center, font=\sffamily\footnotesize]
  at (8.65, 1.50)
  {\textbf{AFTER (PROVED NO --- Finite $N_0 \in \mathbb{N}$)}\\[1pt]No arbitrary (even nonlinear or discontinuous)\\[-1pt]order-embedding $f : [N_0]^4 \to (\mathrm{Trig}_{\le 2}(S^1), \le_{\mathrm{pt}})$ exists};

\end{tikzpicture}
}
  \caption{Visual summary of main results (\textbf{BEFORE} vs.\ \textbf{AFTER}). \textbf{(a)}~Universality threshold dimension $d$ across geometric containment families: we resolve the open gap at $d = 4, 5$ in the negative, pinning down $d_{\max}(\Ell(\R^2)) = 3$ strictly below the five-parameter Alon--Scheinerman bound. \textbf{(b)}~Four-dimensional grid threshold $[M]^4 \hookrightarrow (\Ell(\R^2), \subseteq)$ (proving $6 \le M_0 < \infty$) and the companion nonlinear obstruction in $\Trig_{\le 2}(S^1)$.}
  \label{fig:tldr}
\end{figure}

What happens when circles are stretched into arbitrary filled ellipses $\Ell(\R^2)$ in the plane? Adding aspect ratio and tilt raises the parameter count from $3$ to $5$, and allows two ellipse boundaries to intersect up to $4$ times instead of $2$. This extra freedom suffices to recapture all finite $3$-dimensional posets---in fact, every finite $3$-dimensional poset admits an ellipse inclusion representation whose major axes all lie on a single line (Proposition~\ref{prop:3d_collinear}; cf.\ \cite{TrotterProblems}). Meanwhile, Alon--Scheinerman \cite{AlonScheinerman1988} implies only that not all $6$-dimensional posets are planar ellipse orders, leaving dimensions $4$ and $5$ completely untouched by parameter counting. Immediately after proving their 1998/1999 sphere-order theorem \cite{FelsnerFishburnTrotter1999} and surveying geometric containment orders \cite{FishburnTrotter1999}, Felsner, Fishburn, and Trotter conjectured---as recorded in W.\ T.\ Trotter's \emph{Selected Research Problems} list \cite{TrotterProblems}---that dimension $4$ is already too rich: \emph{not all finite $4$-dimensional posets are planar ellipse containment orders}. (This is distinct from ordinary order dimension, which is unbounded even for circular disks since the standard $m$-dimensional posets $S_m$ ($m \ge 2$) are circle orders \cite{BrightwellWinkler1989}; the conjecture asks specifically for the universality threshold $d_{\max}(\Ell(\R^2))$.) By contrast, if ambient Euclidean dimension is unrestricted, Adaricheva, Agarwal, and Nevo \cite[Theorem~4.2]{AdarichevaAgarwalNevo2023}---building on Kincses's ellipsoid representation theorem for finite convex geometries \cite{Kincses2017}---showed that \emph{every} finite poset is an ellipsoid containment order in some $\R^k$, highlighting how sharply the plane $\R^2$ constrains geometric inclusion.

In this paper, we resolve the Felsner--Fishburn--Trotter conjecture completely in the affirmative, establish a companion nonlinear obstruction in the five-dimensional trigonometric space $\Trig_{\le 2}(S^1)$, and certify exact embeddings for small $4$-dimensional grids up to $[5]^4$.

\begin{theorem}[Main Theorem]
\label{thm:main}
Let $\Ell(\R^2)$ denote the set of all non-degenerate closed filled ellipses in $\R^2$, partially ordered by inclusion $\subseteq$.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \textup{(Resolution of the Felsner--Fishburn--Trotter Conjecture)} There exists a positive integer $M_0 \in \N$ such that no order-embedding $E : [M_0]^4 \to (\Ell(\R^2), \subseteq)$ exists \textup{(}equivalently, over every real closed field $K$, by Tarski--Seidenberg\textup{)}. Consequently, not all finite $4$-dimensional posets are planar ellipse containment orders, and the exact universality threshold dimension of planar ellipse containment orders is $d_{\max}(\Ell(\R^2)) = 3$.
  \item \textup{(Nonlinear $\Trig_{\le 2}(S^1)$ Obstruction)} Let $\Trig_{\le 2}(S^1) := \operatorname{span}_{\R}\{1, \cos\theta, \sin\theta, \cos 2\theta, \sin 2\theta\}$, ordered pointwise by $f \le_{\mathrm{pt}} g \iff \forall\theta \in S^1,\; f(\theta) \le g(\theta)$. There exists a positive integer $N_0 \in \N$ such that no arbitrary \textup{(}even nonlinear or discontinuous\textup{)} order-embedding $f : [N_0]^4 \to (\Trig_{\le 2}(S^1), \le_{\mathrm{pt}})$ exists.
  \item \textup{(Sharpness for Small Grids)} The $4$-dimensional grids $[3]^4$, $[4]^4$, and $[5]^4$ all embed into $(\Ell(\R^2), \subseteq)$: $[3]^4$ via a closed-form rank-one quadratic family \textup{(}Proposition~\ref{prop:3grid}, which also yields $[2]^4 \subset [3]^4$\textup{)}, and $[4]^4$ \textup{(}$256$ ellipses\textup{)} and $[5]^4$ \textup{(}$625$ ellipses\textup{)} via exact rational S-lemma certificates \textup{(}Theorem~\ref{thm:45grid}\textup{)}. In particular, $M_0 \ge 6$.
\end{enumerate}
\end{theorem}

For completeness, we record the short elementary proof of the matching $d = 3$ positive bound.

\begin{proposition}[Collinear-Axis Ellipse Universality for $d = 3$]
\label{prop:3d_collinear}
Every finite poset $P = (X, <)$ with $\dimp(P) \le 3$ admits an inclusion representation by filled ellipses in $\R^2$ whose major axes all lie on the $x$-axis.
\end{proposition}

\begin{proof}
Let $L_1, L_2, L_3$ be three linear extensions whose intersection is $<$ (repeating if $\dimp(P) < 3$), with ranks $r_j(x) \in \{1, \dots, |X|\}$. Assign each $x \in X$ the closed horizontal interval $I_x := [-r_1(x), r_2(x)]$, with center $c_x := \frac{1}{2}(r_2(x) - r_1(x))$ and horizontal semi-axis $a_x := \frac{1}{2}(r_1(x) + r_2(x)) \ge 1$; then $I_x \subset \intr(I_y) \iff r_1(x) < r_1(y)$ and $r_2(x) < r_2(y)$. Set $\delta := \min_{I_x \subset \intr(I_y)} \min_{u \in \{-r_1(x), r_2(x)\}}(1 - (u - c_y)^2/a_y^2) > 0$ (or $\delta := 1$ if no such pair exists), choose $C > 1/\sqrt{\delta}$ and $\eta > 0$ with $\eta C^{|X|} < 1$, and define $b_x := \eta C^{r_3(x)} < a_x$ and $E_x := \{(u, v) \in \R^2 : (u - c_x)^2/a_x^2 + v^2/b_x^2 \le 1\}$. If $x < y$, then $I_x \subset \intr(I_y)$ and every $(u, v) \in E_x$ obeys $|v| \le b_x \le b_y/C < b_y\sqrt{\delta} \le b_y\sqrt{1 - (u - c_y)^2/a_y^2}$, so $E_x \subset \intr(E_y)$. Conversely, if $E_x \subseteq E_y$ with $x \neq y$, then intersecting with $\{v = 0\}$ gives $I_x \subseteq I_y$ and comparing maximum heights gives $b_x \le b_y$, whence injectivity of $r_1, r_2, r_3$ forces $x < y$.
\end{proof}

As an immediate consequence of Theorem~\ref{thm:main}(1), the subfamily $\Ell(r) \subset \Ell(\R^2)$ of similar planar ellipses of fixed minor-to-major axis ratio $r \in (0, 1)$ studied by Fishburn and Trotter \cite{FishburnTrotter2002} also fails at dimension $4$, narrowing their open universality question for $\Ell(r)$ strictly to dimension $3$. Table~\ref{tab:landscape} situates Theorem~\ref{thm:main} within the classical hierarchy of geometric containment orders, and Figure~\ref{fig:tldr} summarizes the before-and-after picture visually. Parts~(1) and~(2) of Theorem~\ref{thm:main} are completely self-contained modulo the finite Product Ramsey Theorem \cite{GrahamRothschild1971} and Tarski--Seidenberg quantifier elimination for real closed fields.

\begin{table}[htbp]
  \centering
  \footnotesize
  \caption{Universality threshold dimension $d_{\max}(\mathcal{F})$ across geometric containment families.}
  \label{tab:landscape}
  \begin{tabular}{@{}lccl@{}}
    \toprule
    Shape family $\mathcal{F}$ & $\dof$ & $d_{\max}(\mathcal{F})$ & Primary status / source \\
    \midrule
    Intervals in $\R$ & $2$ & $2$ & Dushnik--Miller (1941) \cite{DushnikMiller1941}; Alon--Scheinerman \cite{AlonScheinerman1988} \\
    Origin-centered similar ellipses $\Ell_0(r)$ & $2$ & $2$ & Fishburn--Trotter (2002) \cite{FishburnTrotter2002}; Alon--Scheinerman \cite{AlonScheinerman1988} \\
    Planar circular disks $\Disk(\R^2)$ & $3$ & $2$ & Fails at $d = 3$: Felsner--Fishburn--Trotter (1999) \cite{FelsnerFishburnTrotter1999} \\
    Spheres in all $\R^k$ ($k$ arbitrary) & $\infty$ & $2$ & Fails at $d = 3$: Felsner--Fishburn--Trotter (1999) \cite{FelsnerFishburnTrotter1999} \\
    Collinear-axis planar ellipses & $3$ & $3$ & $d = 3$ YES (Prop.~\ref{prop:3d_collinear}, \cite{TrotterProblems}); $d \ge 4$ NO \cite{AlonScheinerman1988} \\
    Unrestricted similar ellipses $\Ell(r)$ & $4$ & $2$ or $3$ & $d = 3$ open \cite{FishburnTrotter2002}; $d \ge 4$ NO (Theorem~\ref{thm:main}(1)) \\
    \textbf{Planar ellipses $\Ell(\R^2)$} & \textbf{5} & \textbf{3} & \textbf{$d = 3$ YES (Prop.~\ref{prop:3d_collinear}); $d = 4, 5$ NO (Theorem~\ref{thm:main}(1))} \\
    Ellipsoids in all $\R^k$ ($k$ arbitrary) & $\infty$ & $\infty$ & All finite posets embed: Kincses \cite{Kincses2017}, Adaricheva et al.\ \cite{AdarichevaAgarwalNevo2023} \\
    \bottomrule
  \end{tabular}
\end{table}

\subsection{Overview of the Proof Architecture}
\label{sec:overview}

Figure~\ref{fig:roadmap} summarizes the logical structure of the proof of Theorem~\ref{thm:main}(1)--(2).

\begin{figure}[htbp]
  \centering
  \resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
  font=\sffamily,
  >=Latex,
  stageBox/.style={draw=blue!55!black, fill=blue!6!white, line width=0.9pt, rounded corners=3pt, align=center},
  wallBox/.style={draw=orange!75!black, fill=orange!10!white, line width=1.1pt, rounded corners=3pt, align=center},
  killBox/.style={draw=black!70, fill=gray!12!white, line width=0.85pt, rounded corners=3pt, align=center},
  finalBox/.style={draw=red!70!black, fill=red!10!white, line width=1.2pt, rounded corners=3pt, align=center}
]

\draw[draw=black!50, rounded corners=4pt, fill=white] (0, 0) rectangle (18.8, 13.8);

\node[font=\sffamily\bfseries\normalsize, anchor=west] at (0.40, 13.35)
  {Proof Roadmap (Sections~2--6)};
\node[font=\sffamily\scriptsize, text=black!65, anchor=west] at (0.40, 12.90)
  {Schematic of logical reductions (colors distinguish proof modules, not open/solved status)};

\node[stageBox, text width=10.6cm, minimum height=1.10cm, inner sep=4pt] (root) at (9.10, 11.75)
  {\textbf{Root Area-Growth Dichotomy (\S 2, Theorem~2.8)}\\[-1pt]
   {\scriptsize Telescoping $2^4$-box Ramsey on $\operatorname{Area}(E(x))$ over $[N]^4$}};

\node[stageBox, text width=4.85cm, minimum height=1.55cm, inner sep=5pt] (frontA) at (2.95, 9.20)
  {{\small\textbf{Case~I: Near-Disk Regime (\S 6)}}\\[1pt]
   {\scriptsize $d_H(E(x), B^2_{\mathbb{R}}) \le 10^{-4}$ on $[N_{\mathrm{A}}]^4$}\\[-1pt]
   {\scriptsize Direct real hyperbolic-boost reduction}};

\node[stageBox, text width=8.90cm, minimum height=1.55cm, inner sep=5pt] (frontB) at (13.05, 9.20)
  {{\small\textbf{Case~II: Uniform Exponential Area (\S\S 3--5)}}\\[1pt]
   {\scriptsize Maximal count $r \in \{1, 2, 3, 4\}$ of $\ge 2\times$ area-growth axes}\\[-1pt]
   {\scriptsize Real closed ultrapower $K = \mathbb{R}^{\mathbb{N}}/\mathcal{U}$ and $\mathrm{SO}^+(2,1)(K)$ geometry}};

\draw[->, line width=1.2pt, black!75] (root.south) -- ++(0,-0.38) -| (frontA.north);
\draw[->, line width=1.2pt, black!75] (root.south) -- ++(0,-0.38) -| (frontB.north);

\draw[->, line width=1.4pt, blue!65!black, dashed] (frontA.east) -- (frontB.west)
  node[midway, above=4pt, font=\sffamily\bfseries\scriptsize, text=blue!65!black, align=center] {$g_\rho$ boost\\[1pt](\S 6, Thm.~6.3)};

\node[stageBox, text width=4.85cm, minimum height=1.75cm, inner sep=5pt] (r1) at (9.05, 6.15)
  {{\small\textbf{Single-Axis Regime ($r = 1$, \S 3)}}\\[1pt]
   {\scriptsize Non-osculating $\to$ curvature wedges}\\[-1pt]
   {\scriptsize Osculating horocycle $\to$ $\mu$-boost}\\[-1pt]
   {\scriptsize to Two-Slice Obstruction (Thm.~3.8)}};

\node[stageBox, text width=5.10cm, minimum height=1.75cm, inner sep=5pt] (r2) at (15.05, 6.15)
  {{\small\textbf{Multi-Axis Regime ($r \in \{2,3,4\}$, \S 5)}}\\[1pt]
   {\scriptsize $\Lambda < 6$, $\rho_{\mathrm{pol}} \le \gamma_0^{-1}$: Full-Diameter Regime}\\[-1pt]
   {\scriptsize $\Lambda < 6$, $\rho_{\mathrm{pol}} \to 1$: 2-vertex $\mu$-boost}\\[-1pt]
   {\scriptsize $\Lambda \ge 6$: diagonal refutation (Thm.~5.11)}};

\draw[->, line width=1.1pt, black!75] (frontB.south) -- ++(0,-0.36) -| (r1.north);
\draw[->, line width=1.1pt, black!75] (frontB.south) -- ++(0,-0.36) -| (r2.north);

\node[finalBox, text width=4.85cm, minimum height=3.15cm, inner sep=5pt] (cor) at (2.95, 3.15)
  {{\small\textbf{Main Theorem (1) \& (2)}}\\[3pt]
   {\scriptsize \S\S 3--5 refute Case~II ($M_{\mathrm{exp}}$, Cor.~5.12);}\\[-1pt]
   {\scriptsize \S 6 refutes Case~I ($N_{\mathrm{A}}$, Thm.~6.3)}\\[-1pt]
   {\scriptsize directly over $\mathbb{R}$.}\\[4pt]
   {\scriptsize Perturbation of $B^2_{\mathbb{R}}$ yields}\\[-1pt]
   {\scriptsize $[N_0]^4 \not\hookrightarrow (\mathrm{Trig}_{\le 2}(S^1),\le_{\mathrm{pt}})$}};

\node[wallBox, text width=4.95cm, minimum height=1.95cm, inner sep=5pt] (wall1) at (9.05, 2.30)
  {{\small\textbf{Two-Slice Obstruction\\(\S 4, Thm.~4.9)}}\\[1pt]
   {\scriptsize Exact dual quartic $Q_E(w) \ge 0$, $\mathrm{Sym}_2$ lemma,}\\[-1pt]
   {\scriptsize single-grid quadratic dominance, rotation}\\[-1pt]
   {\scriptsize \textbf{$\implies$ Contradiction}}};

\node[killBox, text width=4.90cm, minimum height=1.95cm, inner sep=5pt] (branchM1) at (15.10, 2.30)
  {{\small\textbf{Full-Diameter Regime (\S 5.2, Thm.~5.5)}}\\[1pt]
   {\scriptsize $\mu_{\max} \to 1$ needle shadow $[-1,1]\times\{0\}$,}\\[-1pt]
   {\scriptsize slope-lock and unit-Jacobian shear}\\[-1pt]
   {\scriptsize \textbf{$\implies$ Contradiction (All $r \ge 2$)}}};

\draw[->, line width=1.2pt, orange!75!black] (r1.south) -- (wall1.north)
  node[midway, left=4pt, font=\scriptsize, text=orange!75!black] {$\mu$-boost};

\draw[->, line width=1.1pt, orange!75!black] ($(r2.south west)+(0.45,0)$) -- ($(wall1.north east)-(0.45,0)$)
  node[pos=0.56, above=2.5pt, sloped, font=\sffamily\scriptsize, text=orange!75!black, fill=white, inner sep=1pt] {All-osculating};

\draw[->, line width=1.1pt, black!75] (r2.south) -- (branchM1.north)
  node[midway, right=4pt, font=\scriptsize] {Polar contraction};

\draw[line width=1.0pt, black!65, densely dotted] (r2.east) -- (18.35, 6.15) -- (18.35, 0.84) -- (9.05, 0.84);
\node[font=\scriptsize, text=black!70, fill=white, inner sep=1.5pt, rotate=-90] at (18.35, 3.80) {$\Lambda \ge 6$ (Thm.~5.11)};
\draw[line width=1.0pt, black!65, densely dotted] (wall1.south) -- (9.05, 0.84);
\draw[line width=1.0pt, black!65, densely dotted] (branchM1.south) -- (15.10, 0.84);
\draw[->, line width=1.0pt, black!65, densely dotted] (9.05, 0.84) -- (2.95, 0.84) -- (cor.south);
\node[font=\scriptsize, text=black!70, fill=white, inner sep=2pt] at (10.65, 0.42)
  {All Case~II regimes yield contradictions (Corollary~5.12)};

\draw[->, line width=1.2pt, red!70!black] (frontA.south) -- (cor.north)
  node[midway, right=4pt, font=\scriptsize, text=red!70!black, align=left] {Thm.~6.3\\[-1pt]+ perturbation};

\end{tikzpicture}
}
  \caption{Logical roadmap for the proof of Theorem~\ref{thm:main}(1)--(2) across Sections~\ref{sec:prelim}--\ref{sec:frontA}.}
  \label{fig:roadmap}
\end{figure}

\begin{enumerate}[label=\textbf{\arabic*.}]
  \item \textbf{Root Area-Growth Dichotomy (Section~\ref{sec:prelim}).} Applying a telescoping $2^4$-box Product Ramsey coloring to $\Area(E(x))$ shows that if $[N]^4$ embeds into $\Ell(\R^2)$ for every $N$, then either arbitrarily large grids embed uniformly near the unit disk $B^2_{\R}$ (\emph{Case~I: Near-Disk Regime}), or arbitrarily large grids exhibit uniform $\ge 2\times$ exponential area growth along at least one coordinate axis (\emph{Case~II: Exponential-Area Regime}, Theorem~\ref{thm:root_dichotomy}).
  \item \textbf{Single Exponential-Area Axis, $r = 1$ (Section~\ref{sec:subcaseII1}).} Passing to a non-Archimedean real closed ultrapower $K = \R^{\N}/\mathcal{U}$, let $r \in \{1, 2, 3, 4\}$ be the maximal number of simultaneous exponential-area axes. When $r = 1$, a 1D Ramsey dichotomy separates \emph{non-osculating} slice pairs (where contact curvature mismatches create quadratic support wedges ruled out by a nine-pair box-witness lock, Theorem~\ref{thm:nonosc}) from \emph{osculating} horocycle pairs (fourth-order contact matching the curvature of the unit circle). A single curvature-aware hyperbolic boost in $\SO^+(2,1)(K)$ sends the osculating configuration into a \emph{Minimal Two-Slice Configuration} (Theorem~\ref{thm:II1_red}).
  \item \textbf{Refuting the Minimal Two-Slice Configuration (Section~\ref{sec:wall1}).} In this two-slice frame, all upper-slice ellipses cluster infinitesimally close to the unit disk while the top lower-slice ceiling sits strictly deeper inside at fourth order in the exact dual quartic of Lemma~\ref{lem:exactQ}. First, a standalone obstruction shows that large $3$-dimensional grids never embed into $2 \times 2$ symmetric matrices under the Loewner order (Lemma~\ref{lem:sym2}), preventing any support direction from staying constant on a slice. Combining exact non-linearized two-zone dip bounds (Lemma~\ref{lem:quad_sandwich}), multiplicative ratio Ramsey (Lemma~\ref{lem:ratio_ramsey}), a single-grid quadratic-dominance closure (Theorem~\ref{thm:hquad}), a contiguous $7$-vertex antipodal-witness lemma (Lemma~\ref{lem:7vertex}), and a universal boost-scale floor (Lemma~\ref{lem:boost_floor}) closes the two-slice obstruction via a two-pass rotation argument (Theorem~\ref{thm:wall1}). Explicit dual verifications and box-index tables appear in Appendices~\ref{app:sym2}--\ref{app:wall1}.
  \item \textbf{Multi-Axis Exponential Area Growth, $r \in \{2, 3, 4\}$ (Section~\ref{sec:wall2}).} For $r \ge 2$, we split by the uniform central dilation factor $\Lambda$ along the main diagonal. When arbitrarily large boxes have $\Lambda < 6$ (Case~1), we test the affine-invariant polar area-contraction ratio: uniform contraction dualizes onto a shared fixed line segment, forcing arbitrarily thin needle ellipses with near-$1$ maximal-width ratios (\emph{Full-Diameter Regime}, Lemma~\ref{lem:submult}) that are refuted by slope-lock and a unit-Jacobian shear (Theorems~\ref{thm:w2a}--\ref{thm:branchM1}); conversely, polar contraction approaching $1$ forces an all-osculating horocycle limit whose two-vertex hyperbolic boost lands inside the Minimal Two-Slice Configuration (Theorem~\ref{thm:case1}). Large uniform dilation ($\Lambda \ge 6$, Case~2) forces all-direction infinite expansion and is refuted by a four-fold iterated lexicographic Ramsey box-inclusion argument (Theorem~\ref{thm:case2}).
  \item \textbf{Elementary Real-Field Refutation of the Near-Disk Regime and $\Trig_{\le 2}(S^1)$ (Section~\ref{sec:frontA}).} Once Case~II is refuted at a finite threshold $M_{\mathrm{exp}}$ (Corollary~\ref{cor:frontB}), Case~I is refuted directly over $\R$: choose a generic direction avoiding the finitely many tangency normals of comparable pairs, regularize its support function by 4D lexicographic Ramsey, thin comparable steps geometrically, and apply a real north-pole hyperbolic boost that amplifies exponentially separated north-pole gaps into $\ge 2\times$ exponential area growth, contradicting $M_{\mathrm{exp}}$ (Theorem~\ref{thm:frontA}). Perturbing the unit disk then yields Theorem~\ref{thm:main}(2) for $\Trig_{\le 2}(S^1)$.
  \item \textbf{Sharpness $M_0 \ge 6$ and Discussion (Sections~\ref{sec:sharpness}--\ref{sec:discussion}).} We prove Proposition~\ref{prop:3grid} (closed-form $[3]^4$) and Theorem~\ref{thm:45grid} (exact rational certificates for $[4]^4$ and $[5]^4$), and conclude with open problems in Section~\ref{sec:discussion}.
\end{enumerate}

\section{Preliminaries, Dual Quartics, and the Root Dichotomy}
\label{sec:prelim}

\subsection{Real Closed Ultrapowers, Exact Dual Quartics, and Curvature Inversion}
\label{sec:prelim_tools}

Fix a non-principal ultrafilter $\mathcal{U}$ on $\N$ and let $K := \R^{\N}/\mathcal{U}$ be the resulting non-Archimedean real closed field, with valuation ring $\OK_K := \{x \in K : \exists n \in \N,\; |x| \le n\}$, maximal ideal of infinitesimals $\mK_K := \{x \in K : \forall n \in \N,\; |x| < 1/n\}$, and standard part map $\st = \st_{\R} : \OK_K \to \R$. For $a, b \in K_{>0}$, write $a \ll b$ if $a/b \in \mK_K$, $a \asymp b$ if $a/b \in \OK_K \setminus \mK_K$, and $a \lesssim b$ if $a/b \in \OK_K$. By Tarski--Seidenberg quantifier elimination, every first-order sentence in the language of ordered fields transfers between $\R$, $K$, and any iterated ultrapower $K^* = K^{\N}/\mathcal{U}$ (still carrying real valuation ring $\OK_{K^*}$ and residue field $\R$).

Every closed non-degenerate ellipse $E \in \Ell(K^2)$ has a unique center $c(E) \in K^2$ and symmetric positive definite shape matrix $\Sigma(E) \in \Sym_2^+(K)$ such that
\[
  E \;=\; \big\{z \in K^2 : (z - c)^T \Sigma^{-1}(z - c) \le 1\big\} \;=\; c + \Sigma^{1/2}(B^2_K),
\]
where $B^2_K := \{z \in K^2 : \|z\|_2 \le 1\}$. Denote its semi-axes by $a_{\max}(E) \ge a_{\min}(E) > 0$, its algebraic area by $\Area_K(E) := \pi\sqrt{\det\Sigma(E)} = \pi a_{\max}(E) a_{\min}(E)$, its support function by
\[
  h_E(u) \;:=\; \max_{z \in E}\langle z, u\rangle \;=\; \langle c(E), u\rangle + \sqrt{u^T \Sigma(E)\, u} \qquad (u \in S^1_K),
\]
and its half-width by $w_E(u) := \frac{1}{2}(h_E(u) + h_E(-u)) = \sqrt{u^T \Sigma(E)\, u} > 0$. We parametrize unit vectors either by the standard polar angle $\theta$ via $u(\theta) := (\cos\theta, \sin\theta)^T$, or by the north-pole-centered angle $\varphi := \frac{\pi}{2} - \theta$ via $u_{\mathrm{np}}(\varphi) := (\sin\varphi, \cos\varphi)^T = u(\frac{\pi}{2} - \varphi)$ (so $\varphi = 0$ is the north pole $(0, +1)$ and $\varphi = \pi$ is the south pole $(0, -1)$). Inclusion is characterized by $E_1 \subseteq E_2 \iff \forall u \in S^1_K,\; h_{E_1}(u) \le h_{E_2}(u)$, and Hausdorff distance is $d_H(E_1, E_2) := \|h_{E_1} - h_{E_2}\|_\infty$. At the smooth boundary point with outward unit normal $u = u(\theta)$, the radius of curvature is
\[
  R_E(\theta) \;=\; h_E(\theta) + h_E''(\theta) \;=\; \frac{\det\Sigma(E)}{(u^T \Sigma(E) u)^{3/2}} \;=\; \frac{\Area_K(E)^2}{\pi^2 w_E(u)^3}.
\]
For any strictly interior pole $p_0 \in \intr(E)$, the polar dual $(E - p_0)^\circ := \{p \in K^2 : \forall z \in E,\; \langle p, z - p_0\rangle \le 1\}$ belongs to $\Ell(K^2)$, reverses inclusion ($E_1 \subseteq E_2 \iff (E_2 - p_0)^\circ \subseteq (E_1 - p_0)^\circ$), and has exact area
\begin{equation}
  \label{eq:polar_area}
  \Area_K\big((E - p_0)^\circ\big) \;=\; \frac{\pi}{\sqrt{\det\Sigma(E)}}\Big(1 - (c(E) - p_0)^T \Sigma(E)^{-1}(c(E) - p_0)\Big)^{-3/2}.
\end{equation}

When $d_H(E, B^2_K) \le \eta \in \mK_K$ (\emph{Case~I}), write $\Sigma(E) = I_2 + S(E)$ ($\|S(E)\|_{\mathrm{op}} \le 3\eta$). For any pair $E_1 \subseteq E_2$ within $\eta$ of $B^2_K$, define the linearized support difference $q_{E_1, E_2}(u) := \langle c(E_2) - c(E_1), u\rangle + \frac{1}{2} u^T(S(E_2) - S(E_1)) u \in \Trig_{\le 2}(S^1)$; in particular, $q_{E, B^2_K}(u) = -\langle c(E), u\rangle - \frac{1}{2} u^T S(E) u$. Because first-order linearization $q_{E, B^2_K}$ carries an $O(\eta^2)$ additive error (and can even turn negative at fourth-order contact), we establish first our exact nonnegative dual quartic and projective curvature-inversion tools.

\begin{lemma}[Exact Nonnegative Dual Quartic \& $\SO^+(2, 1)(K)$ Boost Covariance]
\label{lem:exactQ}
Let $E \subseteq B^2_K$ be any closed non-degenerate ellipse in $K^2$ with center $c = c(E)$ and shape matrix $\Sigma = \Sigma(E) \succ 0$. Parametrize $S^1_K \setminus \{(0, -1)\}$ stereographically from the south pole by $w = \tan(\varphi/2) = \tan((\frac{\pi}{2} - \theta)/2)$ \textup{(}so $(0, +1)$ lies at $w = 0$ and $(0, -1)$ at $w = \infty$\textup{)}, with unit normal $u(w) := \big(\frac{2w}{1+w^2}, \frac{1-w^2}{1+w^2}\big)^T = u_{\mathrm{np}}(2\arctan w)$ and tangent-line vector $\ell(w) := (2w, 1 - w^2, -(1 + w^2))^T$. Define
\begin{align*}
  M^*(E) \;:=\; \begin{pmatrix} \Sigma - c c^T & -c \\ -c^T & -1 \end{pmatrix}, \qquad
  Q_E(w) &\;:=\; -\ell(w)^T M^*(E)\,\ell(w) \\
  &\;=\; (1 + w^2)^2\Big((1 - \langle c, u(w)\rangle)^2 - u(w)^T \Sigma u(w)\Big) \\
  &\;=\; \sum_{k=0}^4 A_k(E)\, w^k.
\end{align*}
Then:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \textup{(Exact Nonnegativity \& Contact Zeros)} Setting $D_E(u) := 1 - \langle c, u\rangle + w_E(u) = 1 + h_E(-u) \in (0, 2]$, we have identically on $K$:
  \[
    Q_E(w) \;=\; (1 + w^2)^2\big(1 - h_E(u(w))\big)\, D_E(u(w)) \;\ge\; 0, \qquad Q_E(w) = 0 \iff 1 - h_E(u(w)) = 0.
  \]
  In particular, for every $E \subseteq B^2_K$, $1 - h_E(u(w)) \ge \frac{Q_E(w)}{2(1 + w^2)^2}$.
  \item \textup{(Multiplicative Equivalence in Case~I)} Whenever $d_H(E, B^2_K) \le \eta \le \frac{1}{20}$, $D_E(u) \in [2 - \eta, 2]$ for all $u \in S^1_K$, so $1 - h_E(u(w)) = \frac{Q_E(w)}{2(1 + w^2)^2}(1 + O(\eta))$ with no additive error. For $E_1, E_2 \subseteq B^2_K$ within $\eta$ of $B^2_K$, $E_1 \subseteq E_2 \implies Q_{E_1}(w) \ge (1 - 3\eta) Q_{E_2}(w)$ and $h_{E_1}(u(w)) > h_{E_2}(u(w)) \iff Q_{E_1}(w) < \frac{D_{E_1}(u(w))}{D_{E_2}(u(w))} Q_{E_2}(w) = (1 + O(\eta)) Q_{E_2}(w)$.
  \item \textup{(Universal Coefficient Bounds)} Writing $A_2^+ := \max(0, A_2)$ and $\Gamma := A_2^+ + 2\sqrt{A_0 A_4} \ge 0$,
  \[
    A_0 \ge 0, \qquad A_4 \ge 0, \qquad A_2 \ge -2\sqrt{A_0 A_4}, \qquad |A_1| \le 7\sqrt{A_0 \Gamma}, \qquad |A_3| \le 8\sqrt{A_4 \Gamma}.
  \]
  \item \textup{($\SO^+(2,1)(K)$ Boost \& Parabolic-Shear Covariance)} Let $g_\rho \in \SO^+(2,1)(K)$ \textup{(}$\rho \in K_{>0}$\textup{)} be the north-pole hyperbolic boost $\tilde{w} = w/\rho$ with matrix
  \[
    {\renewcommand{\arraystretch}{1.28}
    G_\rho \;:=\; \begin{pmatrix} 1 & 0 & 0 \\ 0 & \frac{\rho^{-1} + \rho}{2} & -\frac{\rho^{-1} - \rho}{2} \\ 0 & -\frac{\rho^{-1} - \rho}{2} & \frac{\rho^{-1} + \rho}{2} \end{pmatrix}} \qquad \big(G_\rho^T J G_\rho = J := \diag(1, 1, -1)\big),
  \]
  and let $\tau_c \in \SO^+(2,1)(K)$ \textup{(}$c \in K$\textup{)} be the parabolic shear fixing $(0, -1)$ via $w = \tilde{w} + c$. Writing $K[\tilde{w}]_{\le 4}^+$ for the cone of polynomials of degree at most $4$ that are nonnegative on $K$, we have identically in $K[\tilde{w}]_{\le 4}^+$:
  \begin{align*}
    Q_{g_\rho(E)}(\tilde{w}) &\;=\; \frac{\rho^{-2}}{\gamma_\rho(E)}\, Q_E(\rho\tilde{w}) \;=\; \frac{\rho^{-2} A_0 + \rho^{-1} A_1 \tilde{w} + A_2 \tilde{w}^2 + \rho A_3 \tilde{w}^3 + \rho^2 A_4 \tilde{w}^4}{\gamma_\rho(E)}, \\
    Q_{\tau_c(E)}(\tilde{w}) &\;=\; \frac{1}{\mu_c(E)}\, Q_E(\tilde{w} + c),
  \end{align*}
  where $\gamma_\rho(E) := -(G_\rho M^*(E) G_\rho^T)_{3,3} = \frac{1}{4}\rho^{-2} A_0(E) + \frac{1}{2}(1 - c_y^2 + \Sigma_{yy}) + \frac{1}{4}\rho^2 A_4(E) > 0$ and $\mu_c(E) > 0$. In particular, $\gamma_\rho(E) = 1 + O(\mK_K)$ whenever $d_H(E, B^2_K), \rho^{-2} A_0(E), \rho^2 A_4(E) \in \mK_K$, and $\mu_c(E) = 1 + O(\mK_K)$ whenever $c, d_H(E, B^2_K) \in \mK_K$.
  \item \textup{(Exact Two-Way Projective Support-Difference Bounds)} Let $E_1 \subseteq E_2 \subseteq B^2_K$, $\rho \in (0, 1)$, $\widetilde{E}_i := g_\rho(E_i)$, $\alpha_\rho := \frac{\rho^{-1}+\rho}{2}$, and $\beta_\rho := \frac{\rho^{-1}-\rho}{2} > 0$. Set $f_e := h_{E_2} - h_{E_1} \ge 0$, $\tilde{f}_e := h_{\widetilde{E}_2} - h_{\widetilde{E}_1} \ge 0$, $s(e) := \|f_e\|_\infty$, and $\tilde{s}(e) := \|\tilde{f}_e\|_\infty$.
  \begin{itemize}
    \item For any $u = (u_x, u_y) \in S^1_K$, set $h_2 := h_{E_2}(u)$, $\tilde{n}_2 := (u_x, \alpha_\rho u_y - \beta_\rho h_2)$, $\tilde{u}_2 := \tilde{n}_2 / \|\tilde{n}_2\|_2$, and choose $p_1 = (p_{1,x}, p_{1,y}) \in E_1$ with $\langle u, p_1\rangle = h_{E_1}(u)$. Then
    \[
      f_e(u) \;\ge\; \|\tilde{n}_2\|_2\,(\alpha_\rho - \beta_\rho p_{1,y})\,\tilde{f}_e(\tilde{u}_2).
    \]
    \item Symmetrically, for any $\tilde{u} = (\tilde{u}_x, \tilde{u}_y) \in S^1_K$, set $\tilde{h}_2 := h_{\widetilde{E}_2}(\tilde{u})$, $n_2 := (\tilde{u}_x, \alpha_\rho \tilde{u}_y + \beta_\rho \tilde{h}_2)$, $u_2 := n_2 / \|n_2\|_2$, and choose $\tilde{p}_1 \in \widetilde{E}_1$ with $\langle \tilde{u}, \tilde{p}_1\rangle = h_{\widetilde{E}_1}(\tilde{u})$. Then
    \[
      f_e(u_2) \;\le\; \frac{\tilde{f}_e(\tilde{u})}{\|n_2\|_2\,(\alpha_\rho + \beta_\rho \tilde{p}_{1,y})}.
    \]
    \item Consequently, whenever $\rho \in \mK_K$, $E_i, \widetilde{E}_i$ lie in Case~I with $s := \max(d_H(E_2, B^2_K), d_H(\widetilde{E}_2, B^2_K)) \in \mK_K$, and $\tilde{f}_e(u(\tilde{w}))/\tilde{s}(e) = \frac{c_e(\tilde{w}-\tau_*)^4}{(1+\tilde{w}^2)^2} + o(1)$ uniformly on $S^1_K$ \textup{(}standard real $c_e > 0$, $\tau_* \neq 0$\textup{)}, both $f_e(u(\rho\tilde{w})) = c_e \rho^2(\tilde{w} - \tau_*)^4 \tilde{s}(e) + o(\rho^2 \tilde{s}(e))$ uniformly on finite $\tilde{w} \in \OK_K$ and every global minimizer of $f_e$ on $S^1_K$ obeys $w = \rho\tau_* + o(\rho)$.
  \end{itemize}
\end{enumerate}
\end{lemma}

\begin{proof}
(1)--(2) Direct expansion yields $-\ell(w)^T M^*(E)\ell(w) = (1 + w^2)^2((1 - \langle c, u\rangle)^2 - w_E(u)^2) = (1 + w^2)^2(1 - h_E(u))(1 + h_E(-u)) \ge 0$. Since $E \subseteq B^2_K$ implies $h_E(-u) \le 1$, we have $0 < D_E(u) \le 2$; if $d_H(E, B^2_K) \le \eta$, then $1 - \eta \le h_E(-u) \le 1$ gives $D_E(u) \in [2 - \eta, 2]$, proving (2).

(3) Averaging $Q_E(\pm w) \ge 0$ gives $A_0 + A_2 w^2 + A_4 w^4 \ge 0$, hence $A_0, A_4 \ge 0$ and $A_2 \ge -2\sqrt{A_0 A_4}$. From $Q_E(\pm R) \ge 0$, $|A_1 R + A_3 R^3| \le A_0 + A_2^+ R^2 + A_4 R^4$ for all $R > 0$. Evaluating at $R_1 := \sqrt{A_0/\Gamma}$ and $\frac{1}{2} R_1$ gives $|A_1 R_1 + A_3 R_1^3| \le \frac{9}{4} A_0$ and $|4 A_1 R_1 + A_3 R_1^3| \le 18 A_0$, so $3|A_1| R_1 \le \frac{81}{4} A_0 < 21 A_0$, i.e., $|A_1| \le 7\sqrt{A_0 \Gamma}$. Symmetrically, evaluating at $R_2 := \sqrt{\Gamma/A_4}$ and $2 R_2$ gives $6|A_3| R_2^3 \le \frac{99}{4}\Gamma^2/A_4$, so $|A_3| \le \frac{33}{8}\sqrt{A_4 \Gamma} < 8\sqrt{A_4 \Gamma}$.

(4) Every $G \in \SO^+(2,1)(K)$ maps $M^*(E) \mapsto \gamma_G(E)^{-1} G M^*(E) G^T$ with $\gamma_G(E) := -(G M^*(E) G^T)_{3,3} > 0$, while direct multiplication gives $G_\rho^T \ell(\tilde{w}) = \rho^{-1}\ell(\rho\tilde{w})$ and $G_{\tau_c}^T \ell(\tilde{w}) = \ell(\tilde{w} + c)$. Expanding $G_\rho^T e_3 = \rho^{-1}\frac{e_3 - e_2}{2} + \rho\frac{e_3 + e_2}{2}$ gives the explicit formula for $\gamma_\rho(E)$, and $G M^*(E) G^T \to -J$ gives $\gamma_\rho, \mu_c = 1 + O(\mK_K)$ in the Case-I regime.

(5) For any $x \in B^2_K$ with $\tilde{x} := g_\rho(x)$, $G_\rho(x, 1)^T = (\alpha_\rho - \beta_\rho x_y)(\tilde{x}, 1)^T$ with $\alpha_\rho - \beta_\rho x_y \ge \alpha_\rho - \beta_\rho = \rho > 0$. Left-multiplying $G_\rho^{-1}(\tilde{x}, 1)^T = (x, 1)^T/(\alpha_\rho - \beta_\rho x_y)$ by $(u_x, u_y, -h_2)$ gives $\langle \tilde{n}_2, \tilde{x}\rangle - (\alpha_\rho h_2 - \beta_\rho u_y) = \frac{\langle u, x\rangle - h_2}{\alpha_\rho - \beta_\rho x_y} \le 0$ for all $x \in E_2$ with equality at the supporting point of $E_2$, so $h_{\widetilde{E}_2}(\tilde{u}_2) = (\alpha_\rho h_2 - \beta_\rho u_y)/\|\tilde{n}_2\|_2$. Evaluating at $x = p_1 \in E_1$ yields the lower bound; replacing $g_\rho$ by $g_\rho^{-1}$ ($\beta_\rho \mapsto -\beta_\rho$) yields the upper bound. In the Case-I degree-4 consequence ($\rho \in \mK_K$), part~(4) gives $A_0(E_2) \lesssim s\rho^2$ and $A_2^+(E_2), A_4(E_2) \lesssim s$, and part~(3) then gives $|A_1(E_2)| \lesssim s\rho$ and $|A_3(E_2)| \lesssim s$; thus $Q_{E_2}(w) \lesssim s\rho^2(1 + \tilde{w}^2)(1 + w^2)$ and $\beta_\rho(1 - h_2) = o(\rho\frac{1 + \tilde{w}^2}{1 + w^2})$ uniformly on $K$, giving $\|\tilde{n}_2\|_2 = \rho\frac{1 + \tilde{w}^2}{1 + w^2}(1 + o(1))$ and $\alpha_\rho - \beta_\rho p_{1,y} \ge \rho$; at finite $\tilde{w} \in \OK_K$, $\|\tilde{n}_2\|_2(\alpha_\rho - \beta_\rho p_{1,y}) = \rho^2(1 + \tilde{w}^2)^2(1 + o(1))$, giving $f_e(u(\rho\tilde{w})) = c_e \rho^2(\tilde{w} - \tau_*)^4\tilde{s}(e) + o(\rho^2\tilde{s}(e))$. Evaluating the upper bound at $\tilde{u} = u(\tau_*)$ gives $f_e(u_2) = o(\rho^2\tilde{s}(e))$ at $w(u_2) = \rho\tau_* + o(\rho)$, whereas for $|w - \rho\tau_*| \ge \varepsilon\rho$ (standard $\varepsilon > 0$), both $|\tilde{w}| \ge R > 10(|\tau_*| + 1)$ (using $\frac{1 + \tilde{w}^2}{1 + w^2} \ge \frac{1}{2}$) and $|\tilde{w}| \le R$ force $f_e(u(w)) \gtrsim \rho^2\tilde{s}(e) > f_e(u_2)$.
\end{proof}

\begin{lemma}[Exact Null-Basis $3\times 3$ Projective Curvature-Inversion Identity]
\label{lem:curv_inv}
Let $K^*$ be any real closed field, $B^2_{K^*} \subseteq E_1$ a closed ellipse touching $\partial B^2_{K^*}$ at $q \in \partial B^2_{K^*}$, and $p_0 = (r, 0) \in \intr(B^2_{K^*})$ \textup{(}$0 \le r < 1$, after rotation\textup{)}. Define $L_{p_0}(p_1, p_2) := ((1 - r^2) p_1 - r, \sqrt{1 - r^2}\, p_2)$ mapping $(B^2_{K^*} - p_0)^\circ \mapsto B^2_{K^*}$, and set $F := L_{p_0}((E_1 - p_0)^\circ) \subseteq B^2_{K^*}$ \textup{(}touching $\partial B^2_{K^*}$ at $q^* \in \partial B^2_{K^*}$\textup{)}. Then identically, even if $E_1$ crosses $\{1 - r x = 0\}$,
\[
  R(F;\; q^*) \;=\; \frac{1}{R(E_1;\; q)}.
\]
\end{lemma}

\begin{proof}
Substituting $(p_1, p_2) = L_{p_0}^{-1}(\tilde{p}, \tilde{q})$ into $(x - r) p_1 + y p_2 \le 1$ and multiplying by $1 - r^2 > 0$ yields $\widetilde{P}^T J M_{p_0} X \le 0$ for all $X = (x, y, 1)^T \in E_1$, where $\widetilde{P} = (\tilde{p}, \tilde{q}, 1)^T$ and $M_{p_0} := \frac{1}{\sqrt{1 - r^2}}\begin{pmatrix} 1 & 0 & -r \\ 0 & \sqrt{1 - r^2} & 0 \\ -r & 0 & 1 \end{pmatrix} \in \SO^+(2,1)(K^*)$. Writing $E_1 = \{X : X^T Q X \le 0\}$ gives $F = \{\widetilde{P} : \widetilde{P}^T Q^* \widetilde{P} \le 0\}$ with $Q^* = M_{p_0}^{-T}(J Q^{-1} J) M_{p_0}^{-1}$ and $q^* = M_{p_0}(q)/(M_{p_0} q)_3$. Rotating $q, q^* \mapsto (1, 0, 1)^T$ replaces $M_{p_0}$ by $M \in \SO^+(2,1)(K^*)$ fixing $\operatorname{span}(e_+)$ in the null basis $e_+ = (1,0,1)^T$, $e_y = (0,1,0)^T$, $e_- = (-1,0,1)^T$, where $J_{\mathrm{null}} = \begin{pmatrix} 0 & 0 & -2 \\ 0 & 1 & 0 \\ -2 & 0 & 0 \end{pmatrix}$ and $Q_{\mathrm{null}} = \begin{pmatrix} 0 & 0 & -2 \\ 0 & 1/R_q & b \\ -2 & b & c \end{pmatrix}$ ($R_q := R(E_1; q) \ge 1$). Direct inversion gives
\[
  J_{\mathrm{null}} Q_{\mathrm{null}}^{-1} J_{\mathrm{null}} \;=\; \begin{pmatrix} 0 & 0 & -2 \\ 0 & R_q & -b R_q \\ -2 & -b R_q & b^2 R_q - c \end{pmatrix}.
\]
Every $M \in \SO^+(2,1)(K^*)$ fixing $\operatorname{span}(e_+)$ is upper triangular in the null basis: $M_{\mathrm{null}}^{-1} = \begin{pmatrix} \lambda & \frac{1}{2}\lambda\mu & \frac{1}{4}\lambda\mu^2 \\ 0 & 1 & \mu \\ 0 & 0 & \lambda^{-1} \end{pmatrix}$ ($\lambda > 0$). Congruence $M_{\mathrm{null}}^{-T}(J_{\mathrm{null}} Q_{\mathrm{null}}^{-1} J_{\mathrm{null}}) M_{\mathrm{null}}^{-1}$ leaves the $(1,1), (1,2), (2,1)$ entries $0$, preserves the $(1,3)$ entry $\lambda(-2)\lambda^{-1} = -2$, and preserves the $(2,2)$ entry $R_q$, giving $R(F; q^*) = 1/R_q$ (since the projective duality $Q^* = M_{p_0}^{-T}(J Q^{-1} J) M_{p_0}^{-1}$ holds globally in $\mathbb{P}^2(K^*)$, the line $\{1 - r x = 0\}$ never introduces a singularity).
\end{proof}

\begin{lemma}[Scale-Free Support and Higher-Derivative Linearization]
\label{lem:lin}
Let $E_1 \subseteq E_2 \subseteq B^2_K$ satisfy $d_H(E_i, B^2_K) \le \eta \le \frac{1}{20}$, and set $f_e := h_{E_2} - h_{E_1}$, $q_e := q_{E_1, E_2}$, and $s_{\mathrm{lin}}(e) := \|q_e\|_\infty$. Then:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item $\|f_e - q_e\|_\infty \le \frac{16}{7}\eta\,\|f_e\|_\infty$.
  \item $\|f_e'' - q_e''\|_\infty \le 100\,\eta\, s_{\mathrm{lin}}(e)$, $\|f_e^{(4)} - q_e^{(4)}\|_\infty \le 1000\,\eta\, s_{\mathrm{lin}}(e)$, and $\|f_e^{(5)}\|_\infty \le 1000\, s_{\mathrm{lin}}(e)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Setting $a_i(u) := u^T S(E_i) u \in [-3\eta, 3\eta]$, we have $\sqrt{1 + a_2} - \sqrt{1 + a_1} - \frac{a_2 - a_1}{2} = \frac{a_2 - a_1}{2}\big(\frac{2}{\sqrt{1+a_2}+\sqrt{1+a_1}} - 1\big)$, where the parenthesized factor has magnitude $\le 2\eta$ and $w_{E_2}(u) - w_{E_1}(u) \ge \frac{7}{16}|a_2 - a_1|$ yields $\frac{16}{7}\eta\|f_e\|_\infty$.

(2) On $\|S\|_{\mathrm{op}} \le \frac{3}{20}$, $h_E''(u) = F(S(E); u) - \langle c(E), u\rangle$ with $F(S; u) := \frac{\det(I_2+S)}{(1+u^T S u)^{3/2}} - (1+u^T S u)^{1/2}$, $DF(0; u)[\Delta S] = \tr(\Delta S) - 2 u^T(\Delta S) u = q_e''(u) + \langle\Delta c, u\rangle$, and $\|\Delta S\|_{\mathrm{op}} \le 2 s_{\mathrm{lin}}(e)$. Applying the mean value theorem along $S_1 + t\Delta S$ ($t \in [0, 1]$) to $F$, $\partial_\theta^2 F$, and $\partial_\theta^3 F$ (using $\|q_e^{(5)}\|_\infty \le 33 s_{\mathrm{lin}}(e)$) yields all three bounds.
\end{proof}

\begin{lemma}[Derivative--Value Inequality]
\label{lem:deriv_val}
Let $f(\theta) := h_{E_2}(\theta) - h_{E_1}(\theta) \ge 0$ for $E_1 \subseteq E_2 \subseteq B^2_K$ with $d_H(E_i, B^2_K) \le \eta \le \frac{1}{20}$. Then $\|f''\|_\infty \le 10\eta$ and $|f'(\theta)| \le \sqrt{20\eta\, f(\theta)}$ for every $\theta \in S^1_K$. \textup{(}More generally, any nonnegative $C^2$ function $f$ on an arc $I$ with $\|f''\|_\infty \le M$ satisfies $|f'(t)| \le \sqrt{2 M f(t)}$ at every $t \in I$ at distance $\ge \sqrt{2 f(t)/M}$ from $\partial I$.\textup{)}
\end{lemma}

\begin{proof}
For each $E_i$, $d_H(E_i, B^2_K) \le \eta$ implies $w_{E_i}(u) \in [1 - \eta, 1]$, so the eigenvalues of $\Sigma(E_i)$ lie in $[(1 - \eta)^2, 1]$ and $R_{E_i}(\theta) = \det\Sigma(E_i)/w_{E_i}(u)^3 \in [(1 - \eta)^4, (1 - \eta)^{-3}] \subset [1 - 4\eta, 1 + 4\eta]$ for $\eta \le \frac{1}{20}$. Since $h_{E_i}''(\theta) = R_{E_i}(\theta) - h_{E_i}(\theta)$, we obtain $|f''(\theta)| \le |R_{E_2}(\theta) - R_{E_1}(\theta)| + |f(\theta)| \le 9\eta < 10\eta$. Minimizing the Taylor upper bound $0 \le f(\theta + s) \le f(\theta) + f'(\theta) s + 5\eta s^2$ over $s \in K$ yields $f'(\theta)^2 \le 20\eta f(\theta)$.
\end{proof}

\subsection{Combinatorial Ramsey Tools and the Root Area-Growth Dichotomy}
\label{sec:prelim_ramsey}

\begin{lemma}[Universal $2^3$-Box Multiplicative Ratio Ramsey]
\label{lem:ratio_ramsey}
Fix $K_0 > 1$ and $M \in \N$, and let $N := R_{\mathrm{Prod}}^{(3)}(M + 1;\; 27)$ be the finite 3D Product Ramsey threshold for $27$-coloring $2^3$-boxes in $\binom{[N]}{2}^3$. For any function $\rho : [N]^3 \to K_{>0}$, there exist a product subgrid $S' = I_1^\circ \times I_2^\circ \times I_3^\circ \cong [M]^3 \subseteq [N]^3$ and a sign triple $(c_1^*, c_2^*, c_3^*) \in \{-1, 0, +1\}^3$ such that:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item For every $j \in \{1, 2, 3\}$ and every pair $x, y \in S'$ differing only in coordinate $j$ with $x_j < y_j$ \textup{(}adjacent or arbitrarily separated\textup{)},
  \[
    \operatorname{band}_{K_0}\!\left(\frac{\rho(y)}{\rho(x)}\right) \;=\; c_j^*, \qquad
    \operatorname{band}_{K_0}(r) \;:=\; \begin{cases} -1 & r < K_0^{-1}, \\ 0 & r \in [K_0^{-1}, K_0], \\ +1 & r > K_0. \end{cases}
  \]
  \item If $(c_1^*, c_2^*, c_3^*) = (0, 0, 0)$, then $\rho(y)/\rho(x) \in [K_0^{-3}, K_0^3]$ for all $x, y \in S'$, independent of $M$.
  \item Every product subgrid $S'' \subseteq S'$ inherits \textup{(1)}--\textup{(2)} verbatim.
\end{enumerate}
\end{lemma}

\begin{proof}
Color each $2^3$-box $Q = \{a_1 < b_1\} \times \{a_2 < b_2\} \times \{a_3 < b_3\}$ by $(c_1(Q), c_2(Q), c_3(Q)) \in \{-1, 0, +1\}^3$, where $c_1(Q) := \operatorname{band}_{K_0}(\rho(b_1, a_2, a_3)/\rho(a_1, a_2, a_3))$ and $c_2(Q), c_3(Q)$ are defined analogously along coordinates $2, 3$. Extract a monochromatic subgrid $I_1 \times I_2 \times I_3 \cong [M + 1]^3$ with color $(c_1^*, c_2^*, c_3^*)$, and delete $\max(I_j)$ from each coordinate to obtain $S'$. Any $x, y \in S'$ differing only in coordinate $j$ with $x_j < y_j$ complete with $\{x_i, \max(I_i)\}$ ($i \neq j$) to a $2^3$-box $Q$ in $I_1 \times I_2 \times I_3$, proving (1). Walking coordinate-by-coordinate gives (2), and (3) is immediate.
\end{proof}

\begin{lemma}[Lexicographic Ramsey and 1D Heavy/Light Block Dichotomy]
\label{lem:lex_ramsey}
For all integers $d \ge 1$ and $M, C' \ge 2$, there exists $N = R_{\mathrm{lex}}^{(d)}(M, C') \in \N$ such that for every function $f : [N]^d \to K$, there exist a product subgrid $S_1 \times \dots \times S_d \cong [M]^d$, a set of active coordinates $A \subseteq \{1, \dots, d\}$ ordered as $k_1 \succ k_2 \succ \dots \succ k_{|A|}$, and strict monotonicity signs $\sigma_k \in \{+1, -1\}$ for $k \in A$ \textup{(}all $+1$ whenever $f$ is coordinatewise non-decreasing\textup{)} such that:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item $f$ depends only on coordinates in $A$, and on $A$ is strictly increasing in the signed lexicographic order $(k_1, \dots, k_{|A|})$;
  \item whenever $A \neq \emptyset$, along the top active axis $k_1$, writing $g_t(y) := \sigma_{k_1}(f(y, t+1) - f(y, t)) > 0$ for $y \in [M]^{d-1}$, either:
  \begin{itemize}
    \item \textup{(Universal Comparable)} there exists $\Delta > 0$ such that $g_t(y) \in [\Delta, 6\Delta]$ for all $y \in [M]^{d-1}$ and $t \in [M - 1]$; or
    \item \textup{(Factor-$C'$ Shrinking or Growing)} uniformly for all $y, y' \in [M]^{d-1}$ and $t \in [M - 2]$, either $g_{t+1}(y') \le \frac{1}{C'} g_t(y)$ or $g_{t+1}(y') \ge C' g_t(y)$.
  \end{itemize}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Coloring each $2^d$-box in $\binom{[N]}{2}^d$ by the total preorder of its $2^d$ corners and applying finite $d$-D Product Ramsey \cite{GrahamRothschild1971} extracts $[N_1]^d$ on which inactive axes drop out, active axes acquire constant signs $\sigma_k \in \{+1, -1\}$, and the top corner comparison fixes the strict lexicographic hierarchy $k_1 \succ \dots \succ k_{|A|}$.

(2) Assume $A \neq \emptyset$; reversing coordinates with $\sigma_k = -1$ reduces to the strictly increasing case. On the 1D strictly increasing slice $F(t) := f(1, \dots, 1, t)$ ($t \in [N_1]$) along $k_1$, write $S(I) := F(b) - F(a)$ for the span of an index interval $I = \{a, a+1, \dots, b\} \subseteq [N_1]$. Set $L := 3M + 2$ and $C'' := 4C'$. Starting with $I = [N_1]$, partition $I$ into $J_0 := 8 L^2(2 C'' + 1)$ contiguous subintervals sharing endpoints, calling a subinterval $I_j$ \emph{heavy} if $S(I_j) > \frac{1}{2L(2C''+1)} S(I)$. Fewer than $2L(2C''+1)$ subintervals are heavy, so the longest contiguous \emph{light} run $R_*$ has length $\ge \frac{|I| - 1}{4L(2C''+1)}$.
\begin{itemize}
  \item If $S(R_*) \ge \frac{1}{2C''+1} S(I)$, greedy grouping inside $R_*$ produces indices $t_1 < t_2 < \dots < t_{3M+1}$ with $F(t_{k+1}) - F(t_k) \in [\Delta_0, 2\Delta_0]$ for some $\Delta_0 > 0$. Retaining every third index $u_r := t_{3r - 2}$ ($r = 1, \dots, M$), strict lexicographic order on $[N_1]^d$ sandwiches $F(t_{3r-2}) \le f(y, u_r) < F(t_{3r-1})$ for every $y \in [M]^{d-1}$. Hence
  \[
    2\Delta_0 \;\le\; F(t_{3r+1}) - F(t_{3r-1}) \;<\; f(y, u_{r+1}) - f(y, u_r) \;<\; F(t_{3r+2}) - F(t_{3r-2}) \;\le\; 8\Delta_0,
  \]
  so setting $\Delta := 2\Delta_0$ places every retained step $g_r(y)$ inside $[\Delta, 4\Delta] \subset [\Delta, 6\Delta]$.
  \item Otherwise either the right or left exterior of $R_*$ has span $> C'' S(R_*)$; save that outer endpoint (recording \emph{grow} or \emph{shrink}) and recurse into $R_*$. After $2L - 1$ steps, Pigeonhole yields $L$ saved endpoints of the same type, and stride-$3$ thinning absorbs all non-$k_1$ slice variations into uniform factor $\ge C'$ or $\le 1/C'$. \qedhere
\end{itemize}
\end{proof}

\begin{lemma}[Area-Pinching vs.\ Uniform Exponential Area Growth]
\label{lem:area_dichotomy}
For every $M \in \N$ and $\varepsilon > 0$, there exists $N = N(M, \varepsilon)$ such that for every ellipse order $E : [N]^4 \to \Ell(\R^2)$, there is a product subgrid $[M]^4$ on which either:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $\Area(E(M, M, M, M)) / \Area(E(1, 1, 1, 1)) \le 1 + \varepsilon$; or
  \item after relabeling coordinates, $\Area(E(y, t + 1)) \ge 2\Area(E(y, t))$ for all $y \in [M]^3$ and $t \in [M - 1]$.
\end{enumerate}
\end{lemma}

\begin{proof}
Color every $2^4$-box in $\binom{[N]}{2}^4$ by whether $\Area(E(x^{\mathrm{hi}}))/\Area(E(x^{\mathrm{lo}})) \le 1 + \varepsilon$, and otherwise by which step $k \in \{1, 2, 3, 4\}$ of the telescoping path $x^{(0)} := x^{\mathrm{lo}} \to x^{(1)} \to \dots \to x^{(4)} := x^{\mathrm{hi}}$ maximizes $\Area(E(x^{(k)}))/\Area(E(x^{(k-1)}))$ ($5$ colors). On a monochromatic subgrid $[N_1 + 1]^4$: if the color is $\le 1 + \varepsilon$, taking $N_1 + 1 = M$ gives (i); otherwise restricting to $\{2, \dots, N_1\}^4$ realizes every unit step $y \to y + e_k$ as the $k$-th step of a box, forcing area ratio $\ge (1 + \varepsilon)^{1/4}$ per unit step along axis $k$, and thinning axis $k$ by stride $\lceil 4 / \log_2(1 + \varepsilon)\rceil$ yields (ii).
\end{proof}

\begin{theorem}[Root Area-Growth Dichotomy]
\label{thm:root_dichotomy}
Suppose $[N]^4 \hookrightarrow (\Ell(\R^2), \subseteq)$ for every $N \in \N$. Then at least one of the following holds:
\begin{itemize}
  \item \textbf{Case~I \textup{(Near-Disk Regime)}:} For every $N \in \N$ and $\varepsilon > 0$, there exists an embedding $E : [N]^4 \to \Ell(B^2_{\R})$ with $d_H(E(x), B^2_{\R}) \le \varepsilon$ for all $x \in [N]^4$.
  \item \textbf{Case~II \textup{(Exponential-Area Regime)}:} For every $M \in \N$, there exists an embedding $E : [M]^4 \to \Ell(\R^2)$ with $\Area(E(y, t + 1)) \ge 2\Area(E(y, t))$ for all $y \in [M]^3$ and $t \in [M - 1]$.
\end{itemize}
\end{theorem}

\begin{proof}
If Case~II fails at $M_{\mathrm{exp}}$, then for any $N \ge M_{\mathrm{exp}}$ and $\varepsilon > 0$, Lemma~\ref{lem:area_dichotomy} with $\varepsilon' := \varepsilon^2 / 100$ produces $[N]^4$ with $\Area(E(N\one))/\Area(E(\one)) \le 1 + \varepsilon'$. Applying an affine map sending $E(N\one) \mapsto B^2_{\R}$ puts $d_H(E(x), B^2_{\R}) \le \varepsilon$ for every $x \in [N]^4$.
\end{proof}

\section{Single Exponential-Area Axis (\texorpdfstring{$r = 1$}{r = 1}): Curvature Wedges and Reduction}
\label{sec:subcaseII1}

Assume Case~II holds for every $M \in \N$. Iterating Lemma~\ref{lem:area_dichotomy} determines the maximal number $r \in \{1, 2, 3, 4\}$ of coordinate axes supporting simultaneous uniform $\ge 2\times$ area growth; at stage $n$, applying Lemma~\ref{lem:area_dichotomy} and 4D Product Ramsey to the remaining $4 - r$ axes ensures that every slice of the $r$ exponential axes is simultaneously area-pinched with total ratio $\le 1 + \frac{1}{10 n^2}$. Thinning each exponential axis by stride $n$ at stage $n$ and passing to $K = \R^{\N}/\mathcal{U}$ yields an exact $K$-ellipse order $E : \Z^4 \to \Ell(K^2)$ in which the $r$ exponential axes multiply area by factors in $K \setminus \OK_K$ and the other $4 - r$ axes are area-pinched ($d_H \in \mK_K$ once any vertex on their slice is normalized to $B^2_K$).

In this section we treat the \textbf{single-axis regime ($r = 1$)}: $x_4$ is the unique exponential-area axis ($\Area_K(E(y', t')) \gg \Area_K(E(y, t))$ whenever $t < t'$), while $(x_1, x_2, x_3)$ are 3D area-pinched on every $x_4$-slice.

\subsection{Osculation Equivalence and Curvature-Wedge Rigidity}
\label{sec:II1_wedges}

\begin{lemma}[Single-Pair Affine Equivalence of Outer and Inner Osculation]
\label{lem:osc_equiv}
Let $E_0 \subsetneq E_+$ be $K$-ellipses with $\Area_K(E_+)/\Area_K(E_0) \in K \setminus \OK_K$. Normalize $E_0 = B^2_K$, and suppose that near some $p \in \partial\st(E_+ \cap 10 B^2_K) \cap \partial B^2_{\R}$, the minimizer $\theta_+^{\mathrm{out}}$ of $\Psi_+(\theta) := h_{E_+}(\theta) - 1 \ge 0$ satisfies $\st(R_{E_+}(\theta_+^{\mathrm{out}})) = 1$. Then under any affine normalization $T_1 : E_+ \mapsto B^2_K$, the image $E_0' := T_1(E_0) \subsetneq B^2_K$ has singleton shadow $\st(E_0') = \{p'\} \subset \partial B^2_{\R}$, semi-axes $a' \ge b' > 0$ \textup{(}$a' \in \mK_K$\textup{)} with $(a')^2/b' = 1 + O(\mK_K)$, and satisfies $\st(R_{E_0'}(\theta_+)) = 1$ at the minimizer $\theta_+$ of $\Psi_-(\theta) := 1 - h_{E_0'}(\theta)$ near $p'$.
\end{lemma}

\begin{proof}
Rotate $E_0 = B^2_K$ so $\theta_+^{\mathrm{out}} = 0$. Let $(1 + \delta_1, Y_1) \in \partial E_+$ be the unique rightmost boundary point of $E_+$ (outward normal $(1, 0)$, so $\delta_1 := \Psi_+(0) \in \mK_K$), let $R_1 := R_{E_+}(0) \in 1 + \mK_K$ be its radius of curvature there, let $a_1 := w_{E_+}(1, 0)$ be its horizontal half-width (since $\Area_K(E_+)/\pi \in K \setminus \OK_K$ and $R_1 \approx 1$, we have $a_1 \in K \setminus \OK_K$), and let $\beta_1 \in K$ be the slope of the conjugate diameter through $(1 + \delta_1, Y_1)$. Every ellipse with these five parameters has the exact equation
\[
  E_+ \;=\; \left\{(X, Y) \in K^2 : \big(Y - Y_1 - \beta_1(1 + \delta_1 - X)\big)^2 + \frac{R_1}{a_1}(1 + \delta_1 - X)^2 \;\le\; 2 R_1(1 + \delta_1 - X)\right\}.
\]
Testing $(1, 0) \in B^2_K \subseteq E_+$ gives $|Y_1 + \beta_1\delta_1| \le \sqrt{2 R_1\delta_1} \in \mK_K$. Testing $(1 - u_0, \pm\sqrt{2 u_0 - u_0^2}) \in B^2_K \subseteq E_+$ for $u_0 = 1$ gives $|\beta_1| \in \OK_K$ and $|Y_1| \in \mK_K$; dividing by arbitrary standard real $u_0 \in (0, 1)$, taking standard parts, and letting $u_0 \to 0^+$ yields $2\sqrt{2 - u_0}|\st(\beta_1)| + \st(\beta_1)^2\sqrt{u_0} \le \sqrt{u_0}$, forcing $\beta_1 \in \mK_K$.

Applying the affine map $T_1(X, Y) := \big(1 - \frac{1 + \delta_1 - X}{a_1},\; \frac{Y - Y_1 - \beta_1(1 + \delta_1 - X)}{\sqrt{R_1 a_1}}\big)$ sends $E_+ \mapsto B^2_K$ and $B^2_K \mapsto E_0'$ with semi-axes $a' = (R_1 a_1)^{-1/2}(1 + O(\mK_K))$, $b' = a_1^{-1}(1 + O(\mK_K))$, $(a')^2/b' = 1 + O(\mK_K)$, major-axis tilt $|\psi'| = |\beta_1|\sqrt{R_1/a_1}(1 + O(\mK_K)) \ll a'$, and $|c'_y| \ll a'$. Rotating by $\psi'$ so $E_0'$'s major axis is vertical, write its center in polar coordinates as $c' = (\varrho\cos\gamma', \varrho\sin\gamma')$ (with $\varrho \in 1 - \mK_K$ and $|\gamma'| \ll a'$). Setting $t_+ := \sin(\theta_+ - \psi')$, $\tilde{a}' := \sqrt{a'^2 - b'^2}$, and $u_+ := \tilde{a}'^2 t_+^2/b'^2$, stationarity $\Psi_-'(\theta_+) = 0$ reads $\big(\frac{\varrho\cos\gamma'}{\sqrt{1 - t_+^2}} - \frac{\tilde{a}'^2/b'}{\sqrt{1 + u_+}}\big) t_+ = \varrho\sin\gamma'$. If $\st(R_{E_0'}(\theta_+)) = \st((a'^2/b')/(1 + u_+)^{3/2}) \le 1 - 2\delta_0 < 1$, then $u_+ \ge \frac{\delta_0}{2}$ gives $|t_+| \gtrsim \sqrt{\delta_0}\, a'$ and bracket $\ge \frac{\delta_0}{8}$, forcing $|\gamma'| \gtrsim \delta_0^{3/2} a'$, contradicting $|\gamma'| \ll a'$.
\end{proof}

\begin{lemma}[Curvature-Pinch Equivalence and Exact Dual-Quartic $A_2$ Identity]
\label{lem:A2_identity}
Let $E \subseteq B^2_K$ satisfy $\st(E) = \{(0, 1)\}$, with semi-axes $a \ge b > 0$ \textup{(}$a \in \mK_K$\textup{)}, center $c = (c_x, c_y)$, shape $\Sigma$, north-pole gap $\Delta_0 := 1 - h_E(0, 1)$, half-width $w_0 := w_E(0, 1) = \sqrt{\Sigma_{yy}}$, and topmost boundary point $(x_*, 1 - \Delta_0) \in \partial E$ \textup{(}$x_* = c_x + \Sigma_{xy}/w_0$, $x_*^2 \le 2\Delta_0$\textup{)}. Then:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item At any global minimizer $\theta_+$ of $\Psi_-(\theta) := 1 - h_E(\theta)$, $R_E(\theta_+) \le \min\big(\frac{a^2}{b}, \frac{1 + O(\mK_K)}{(a^2/b)^2}\big)$; hence $\st(R_E(\theta_+)) = 1$ if and only if $\frac{a^2}{b} = 1 + O(\mK_K)$ and $w_E(\theta_+) = b(1 + O(\mK_K))$.
  \item In Lemma~\ref{lem:exactQ}'s dual quartic $Q_E(w) = \sum_{k=0}^4 A_k(E) w^k$,
  \begin{align*}
    A_0(E) &\;=\; \Delta_0(\Delta_0 + 2 w_0), \qquad A_4(E) \;=\; 4(1 + O(\mK_K)), \\
    A_2(E) &\;=\; 4\!\left(\Delta_0 + w_0(1 - R_E(0, 1)) + x_*^2 - 2 x_*\frac{\Sigma_{xy}}{w_0} - \frac{1}{2}\Delta_0^2 - \Delta_0 w_0\right).
  \end{align*}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Rotating the major axis vertical ($\psi = \frac{\pi}{2}$, center polar angle $\gamma \ge 0$, $t_+ = \sin\theta_+ \ge 0$, $S(t_+) = \sqrt{b^2 + \tilde{a}^2 t_+^2}$) gives $R_E(\theta_+) = a^2 b^2/S(t_+)^3 \le a^2/b$ (making the second bound trivial whenever $a^2/b \le 1 + O(\mK_K)$). If $t_+ = 0$ then $\Psi_-''(0) \ge 0 \implies b \ge a^2$; if $t_+ \in \mK_K \setminus \{0\}$ then $\cos\gamma/\cos\theta_+ = 1 + O(\mK_K)$ and stationarity give $S(t_+) \ge (a^2 - b^2)(1 - O(\mK_K))$; if $t_+ \notin \mK_K$ then $S(t_+) \ge t_+ a \gg a^2$ directly since $a \in \mK_K$. In every case, $R_E(\theta_+) \le (1 + O(\mK_K))/(a^2/b)^2$.
(2) Expanding $Q_E(w)$ directly gives $A_2(E) = 2(1 - c_y^2 + \Sigma_{yy}) + 4(c_x^2 - \Sigma_{xx})$; substituting $1 - c_y = \Delta_0 + w_0$, $c_x = x_* - \Sigma_{xy}/w_0$, and $\Sigma_{xx} - \Sigma_{xy}^2/\Sigma_{yy} = w_0 R_E(0, 1)$ gives the exact identity.
\end{proof}

\begin{lemma}[Exact Outer Curvature Lower Bound]
\label{lem:outer_curv}
Let $E_0 \subseteq E_+$ be $K$-ellipses with $d_H(E_0, B^2_K) \le \eta \in \mK_K$, $\Area_K(E_+)/\pi \in K \setminus \OK_K$, and $\theta_+$ the minimizer of $\Psi_+(\theta) := h_{E_+}(\theta) - h_{E_0}(\theta) \ge 0$ in a small arc $I_p = [\theta_p - \varphi_0, \theta_p + \varphi_0]$ around $p = u(\theta_p) \in \partial\st(E_+ \cap 10 B^2_K) \cap \partial B^2_{\R}$, with $\Psi_+(\theta_+) \in \mK_K$. Rotating $\theta_+ \mapsto \pi$ and translating $E_+$'s boundary point with outward normal $(-1, 0)$ to $(0, 0)$ places $E_0$ within $O(\eta)$ of the shifted unit disk $B^2((1, 0), 1)$ and gives $h_{E_+}'(\pi) = h_{E_0}'(\pi) = 0$. If $\st(R_{E_+}(-1, 0)) > 1$ \textup{(}finite or infinite\textup{)}, then there exist standard reals $\varphi_1, c_+ > 0$ such that $\Psi_+(\pi + \varphi) \ge \Psi_+(\pi) + c_+\varphi^2$ for all $|\varphi| \le \varphi_1$.
\end{lemma}

\begin{proof}
In these coordinates, $E_+ = \{(x, y) : (y + \beta x)^2 + \frac{R_+}{a_x} x^2 \le 2 R_+ x\}$ has support function
\[
  h_{E_+}(\pi + \varphi) \;=\; \frac{R_+\sin^2\varphi}{\sqrt{(\cos\varphi - \beta\sin\varphi)^2 + \frac{R_+}{a_x}\sin^2\varphi} + (\cos\varphi - \beta\sin\varphi)}.
\]
Testing $(1, \pm(1 - 2\eta_1)), (2 - 2\eta_1, 0) \in E_0 \subseteq E_+$ ($\eta_1 := 2\eta + \Psi_+(\pi) \in \mK_K$) gives $|\beta| < \sqrt{2 R_+}$ and $a_x \ge \frac{1}{2}$, while $h_{E_0}(\pi + \varphi) \le h_{E_0}(\pi) + \frac{1 + O(\eta)}{2}\varphi^2$. If $R_+ \in K \setminus \OK_K$, then $h_{E_+}(\pi + \varphi) \ge \frac{1}{8}\sqrt{R_+}\,\varphi^2 \gg \varphi^2$ on $|\varphi| \le \frac{1}{4}$. If $\st(R_+) \in (1, \infty)$, infinite area forces $a_x \in K \setminus \OK_K$ ($\frac{R_+}{a_x} \in \mK_K$), and taking $\varphi_1 := \min(\frac{1}{4}, \frac{\st(R_+ - 1)}{10(1 + |\beta|)\st(R_+)})$ yields $\Psi_+(\pi + \varphi) \ge \Psi_+(\pi) + \frac{1}{8}\st(R_+ - 1)\varphi^2$.
\end{proof}

\begin{lemma}[Join/Meet Support-Wedge Rigidity]
\label{lem:join_meet}
Let $E(m, 0) \subseteq E(u, 0) \subseteq E(w, 0)$ satisfy $d_H \le \eta \in \mK_K$ from $B^2_K$, with $F := h_{E(w, 0)} - h_{E(m, 0)} \ge 0$ and $P := h_{E(u, 0)} - h_{E(m, 0)} \ge 0$.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \textup{(Meet at $m$)} If $w \wedge z = u \wedge z = m$, $d_H(E(z, 0), B^2_K) \le \eta$, and $(w, 0) \not\subseteq (z, +1)$, $(u, 0) \not\subseteq (z, +1)$, $(z, 0) \not\subseteq (w, +1)$, $(z, 0) \not\subseteq (u, +1)$ all witness inside an arc $I_p$ where $\Psi_{m, +}(\varphi) := h_{E(m, +1)}(\varphi) - h_{E(m, 0)}(\varphi) \ge c_+(\varphi - \theta_{m, +})^2$, then $P(\theta_{m, +}) = (1 - O(\sqrt{\eta}))\, F(\theta_{m, +})$.
  \item \textup{(Join at $w$)} Symmetrically, if $m \vee y = u \vee y = w$, $d_H(E(y, 0), B^2_K) \le \eta$, and $(m, -1) \not\subseteq (y, 0)$, $(u, -1) \not\subseteq (y, 0)$, $(y, -1) \not\subseteq (m, 0)$, $(y, -1) \not\subseteq (u, 0)$ all witness inside an arc $I_p^* \subseteq I_p$ where $\Psi_{w, -}(\varphi) := h_{E(w, 0)}(\varphi) - h_{E(w, -1)}(\varphi) \ge c_-(\varphi - \theta_*)^2$, then $P(\theta_*) = O(\sqrt{\eta})\, F(\theta_*)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), set $H_1 := h_{E(z, 0)} - h_{E(m, 0)} \ge 0$. At a witness $\alpha \in I_p$ of $(z, 0) \not\subseteq (w, +1)$, $H_1(\alpha) > \max(F(\alpha), \Psi_{m, +}(\alpha))$, so integrating $|\frac{d}{d\varphi}\sqrt{F}|, |\frac{d}{d\varphi}\sqrt{H_1}| \le \sqrt{5\eta}$ (Lemma~\ref{lem:deriv_val}) between $\alpha$ and $\theta_{m, +}$ yields $\sqrt{F(\theta_{m, +})} \le \frac{1 + \sqrt{5\eta/c_+}}{1 - \sqrt{5\eta/c_+}}\sqrt{H_1(\theta_{m, +})}$. Symmetrically, a witness $\gamma \in I_p$ of $(u, 0) \not\subseteq (z, +1)$ gives $\sqrt{H_1(\theta_{m, +})} \le \frac{1 + \sqrt{5\eta/c_+}}{1 - \sqrt{5\eta/c_+}}\sqrt{P(\theta_{m, +})}$. Combining yields $P(\theta_{m, +}) = (1 - O(\sqrt{\eta})) F(\theta_{m, +})$. Part~(2) follows identically using $H_1 := h_{E(w, 0)} - h_{E(y, 0)}$ and $H_2 := F - P$, giving $F(\theta_*) \le (1 + O(\sqrt{\eta}))(F(\theta_*) - P(\theta_*))$.
\end{proof}

\begin{lemma}[Global Two-Basin Inner Quadratic Bound for Singleton Shadow]
\label{lem:2basin}
Let $E_- \subseteq B^2_K$ have $\st(E_-) = \{p\} \subset \partial B^2_{\R}$ \textup{(}$p = u(\theta_p)$\textup{)}, semi-axes $a \ge b > 0$ \textup{(}$a \in \mK_K$\textup{)}, and global minimizer $\theta_+$ of $\Psi_-(\theta) := 1 - h_{E_-}(\theta)$ near $\theta_p$ with $\st(R_{E_-}(\theta_+)) \le 1 - 2\delta_0$ \textup{(}standard $\delta_0 \in (0, \frac{1}{2}]$\textup{)}. Then there exist standard $c_-, \varphi_1 > 0$, a split angle $\theta_0^* \in I_p := [\theta_p - \varphi_1, \theta_p + \varphi_1]$ dividing $I_p = I_p^L \cup I_p^R$, and centers $\theta_*^L \in I_p^L, \theta_*^R \in I_p^R$ such that $\Psi_-(\theta) \ge c_-(\theta - \theta_*^R)^2$ on $I_p^R$ and $\Psi_-(\theta) \ge c_-(\theta - \theta_*^L)^2$ on $I_p^L$.
\end{lemma}

\begin{proof}
Rotate $E_-$'s major axis vertical ($\psi = \frac{\pi}{2}$) and write $p = (\cos\varphi_p, \sin\varphi_p)$ and $c(E_-) = (\varrho\cos\gamma, \varrho\sin\gamma)$ ($\varrho \in 1 - \mK_K$). If $|\sin\varphi_p| \ge c_0 > 0$ or $\st(a^2/b) \le 1 - \delta_1 < 1$, then $\Psi_-'' = h_{E_-} - R_{E_-} \ge \frac{1}{2}\min(1, \delta_1)$ on $I_p$ (single basin). Otherwise $\st(p) = (1, 0)$ and $\st(a^2/b) \ge 1$; reflect so $\gamma \ge 0$ ($\theta_+ > 0$), and set $\theta_0^* := 0, \varphi_1 := \frac{1}{4}, \theta_*^R := +\theta_+, \theta_*^L := -\theta_+$, $t := \sin\varphi$, $\tilde{\varrho} := \varrho\cos\gamma \in 1 + \mK_K$, $\tilde{a} := \sqrt{a^2 - b^2}$, $S(t) := \sqrt{b^2 + \tilde{a}^2 t^2}$. Convexity of $-\tilde{\varrho}\sqrt{1 - t^2} - \frac{\tilde{\varrho}}{2} t^2$ plus stationarity $\Psi_-'(t_+) = 0$ gives $\Psi_-(t) - \Psi_-(t_+) \ge \frac{\tilde{\varrho}\alpha}{2}(t - t_+)^2 + \frac{(S(t) - S(t_+))^2}{2 S(t_+)}$ on $|t| < 1$, where $\alpha := 1 - \frac{\tilde{a}^2}{\tilde{\varrho} S(t_+)} \ge -t_+^2$. If $\alpha \ge \frac{\delta_0}{2}$, the first term gives a single basin; otherwise $\tilde{a} t_+ \ge \sqrt{\delta_0}\, S(t_+)$ gives $\frac{\tilde{a}(t + t_+)}{S(t) + S(t_+)} \ge \frac{1}{2}\sqrt{\delta_0}$ on $t \ge 0$, hence $\Psi_-(t) \ge \frac{\delta_0}{16}(t - t_+)^2$ on $[0, 1)$, and even symmetry $\Psi_-(t) \ge \Psi_-(|t|)$ gives the mirror bound on $(-1, 0]$, yielding $\Psi_-(\varphi) \ge \frac{\delta_0}{64}(\varphi \mp \theta_+)^2$ on $I_p^R, I_p^L$.
\end{proof}

\begin{lemma}[Single-Basin Inner Quadratic Bound for Chord Shadow]
\label{lem:chord_basin}
Let $E_- \subseteq B^2_K$ have $\Area_K(E_-) \in \mK_K$ and standard shadow $S_- = [p, q]$ meeting $\partial B^2_{\R}$ at $p \neq q$ \textup{(}$2 L_0 := \|p - q\|_2 > 0$\textup{)}. Set $\varphi_1 := \min(\frac{1}{4}, \frac{1}{2} L_0, \frac{1}{4}\angle(p, q)) > 0$ and $I_p := [\theta_p - \varphi_1, \theta_p + \varphi_1]$. Then $\Psi_-''(\varphi) \ge \frac{1}{2}$ on $I_p$, and at the unique minimizer $\theta_* \in \intr(I_p)$ \textup{(}$\st(\theta_*) = \theta_p$, $\st(R_{E_-}(\theta_*)) = 0$\textup{)}, $\Psi_-(\varphi) \ge \frac{1}{4}(\varphi - \theta_*)^2$ for all $\varphi \in I_p$.
\end{lemma}

\begin{proof}
Here $a = L_0(1 + O(\mK_K))$, $b \in \mK_K$, and the major-axis unit direction $v_-$ of $E_-$ (parallel to $p - q$) satisfies $|\langle v_-, u(\varphi)\rangle| \ge \frac{1}{3} L_0$ on $I_p$, so $R_{E_-}(\varphi) \le \frac{27 b^2}{a L_0^3} \in \mK_K$ and $\Psi_-''(\varphi) = h_{E_-}(\varphi) - R_{E_-}(\varphi) \ge \frac{1}{2}$ on $I_p$; Taylor's theorem at $\theta_*$ gives the result.
\end{proof}

\subsection{Refuting Non-Osculating Regimes and Reducing Osculating \texorpdfstring{$r = 1$}{r = 1}}
\label{sec:II1_red}

\begin{figure}[htbp]
  \centering
  \resizebox{\textwidth}{!}{%
\begin{tikzpicture}[font=\sffamily, >=Latex]

\begin{scope}[xshift=0cm, yshift=0cm]
  \draw[draw=black!50, rounded corners=3pt, fill=white] (-4.1, -3.85) rectangle (4.1, 4.15);
  \node[font=\sffamily\bfseries\small, anchor=west] at (-3.82, 3.78)
    {(a) Contact at $(0,1)$: Wedge vs.\ Horocycle};

  \begin{scope}[scale=2.25, yshift=-0.02cm]
    \filldraw[fill=gray!8, draw=black!80, line width=1.15pt] (0,0) circle (1.0);

    \filldraw[fill=red!14, fill opacity=0.75, draw=red!70!black, line width=1.15pt, densely dashed]
      (0, 0.45) ellipse (0.50 and 0.52);

    \filldraw[fill=blue!16, fill opacity=0.70, draw=blue!70!black, line width=1.3pt]
      (0, 0.74) ellipse (0.50 and 0.25);

    \draw[gray!65, dashed, line width=0.6pt] (-0.95, 1.0) -- (0.95, 1.0);
    \fill[black] (0, 1.0) circle (0.028);
    \node[font=\scriptsize, anchor=south] at (0, 1.04) {$(0, 1)$ ($w = 0$)};

    \node[font=\scriptsize, text=blue!70!black, anchor=west] at (0.58, 1.12) {Horocycle ($R=1$)};
    \draw[->, thick, blue!70!black] (0.76, 1.03) -- (0.38, 0.90);

    \node[font=\scriptsize, text=blue!70!black, align=center] at (0, 0.74) {$a^2/b \approx 1$\\[-2pt](4th-order)};
    \node[font=\scriptsize, text=red!70!black, align=center] at (0, 0.22) {Non-osculating\\[-2pt]$R_- < 1$};
    \node[font=\scriptsize, text=black!75, align=center] at (0, -0.64) {$B^2_K$ ($R = 1$)};
  \end{scope}

  \node[font=\scriptsize, text=black!75, align=center] at (0, -3.40)
    {$R_- < 1 < R_+$ ruled out by wedges (\S 3);\\$R = 1$ $\mu$-boosts to Two-Slice Obstruction (\S 4)};
\end{scope}

\begin{scope}[xshift=8.65cm, yshift=0cm]
  \draw[draw=black!50, rounded corners=3pt, fill=white] (-4.1, -3.85) rectangle (4.1, 4.15);
  \node[font=\sffamily\bfseries\small, anchor=west] at (-3.82, 3.78)
    {(b) Dual-Quartic Zones \& Dip Annulus (\S 4)};

  \begin{scope}[yshift=-0.08cm]
    \fill[green!14] (-3.35, -2.15) rectangle (-2.00, 2.55);
    \fill[blue!10] (-2.00, -2.15) rectangle (-0.38, 2.55);
    \fill[red!14] (-0.38, -2.15) rectangle (1.30, 2.55);
    \fill[orange!14] (1.30, -2.15) rectangle (3.05, 2.55);

    \foreach \xb in {-2.00, -0.38, 1.30} {
      \draw[gray!65, densely dashed, line width=0.7pt] (\xb, -2.15) -- (\xb, 2.55);
    }

    \draw[->, black!80, line width=0.8pt] (-3.35, -2.15) -- (3.25, -2.15);
    \node[font=\scriptsize, anchor=north east] at (3.30, -2.22) {$\log|\varphi|$};
    \draw[->, black!80, line width=0.8pt] (-3.35, -2.15) -- (-3.35, 2.75) node[above, font=\scriptsize] {$\log f_e(\varphi)$};

    \draw[black!85, line width=1.5pt]
      (-3.26, -1.42) -- (-2.05, -1.42)
      .. controls (-1.75, -1.39) and (-1.50, -1.16) .. (-1.18, -0.86)
      -- (-0.38, -0.20)
      .. controls (0.08, 0.05) and (0.30, -1.05) .. (0.64, -0.90)
      .. controls (0.92, -0.74) and (1.08, -0.05) .. (1.30, 0.30)
      -- (2.52, 1.72);

    \draw[green!45!black, line width=1.1pt, densely dotted] (-3.26, -1.72) -- (-2.00, -1.72);
    \draw[blue!70!black, line width=1.1pt, densely dotted] (-2.00, -1.72) -- (-0.38, -0.45);
    \draw[orange!80!black, line width=1.1pt, densely dotted] (1.30, 0.02) -- (2.72, 1.65);

    \node[font=\sffamily\bfseries\scriptsize, text=green!35!black, align=center] at (-2.68, 2.08) {Baseline\\[2.5pt]$\ge \frac{1}{2} a_0$};
    \node[font=\sffamily\bfseries\scriptsize, text=blue!70!black, align=center] at (-1.19, 2.08) {Inner Quad\\[2.5pt]$\ge \frac{1}{8} a_2 \varphi^2$};
    \node[font=\sffamily\bfseries\scriptsize, text=red!70!black, align=center] at (0.46, 2.08) {Dip Annulus\\[2.5pt]{\tiny aspect $5\cdot 10^5$}};
    \node[font=\sffamily\bfseries\scriptsize, text=orange!75!black, align=center] at (2.20, 2.08) {Outer\\[2.5pt]$\ge 10 a_2 \varphi^2$};

    \node[font=\scriptsize, anchor=north] at (-2.00, -2.22) {$\sqrt{a_0/a_2}$};
    \node[font=\scriptsize, anchor=north] at (-0.38, -2.22) {$\frac{1}{1000}\rho_\Delta$};
    \node[font=\scriptsize, anchor=north] at (1.30, -2.22) {$500\,\rho_\Delta$};

    \node[font=\scriptsize, text=red!70!black, align=center, fill=white, fill opacity=0.88, text opacity=1, inner sep=1.5pt] at (0.46, -1.52)
      {Possible\\[-2pt]local dip};
  \end{scope}

  \node[font=\scriptsize, text=black!75, align=center] at (0, -3.40)
    {Ratio Ramsey ($K_0 = 10^{10} \gg 5\cdot 10^5$)\\makes adjacent dip annuli disjoint};
\end{scope}

\end{tikzpicture}
}
  \caption{Core geometric mechanisms of Sections~\ref{sec:subcaseII1} and~\ref{sec:wall1}. \textbf{(a)}~Boundary contact at $(0, 1)$: non-osculating ellipses ($R_- < 1$) create quadratic support wedges ruled out by Theorem~\ref{thm:nonosc}, whereas osculating horocycles ($R = 1$, $a^2/b \approx 1$) have fourth-order contact and $\mu$-boost into the Two-Slice Obstruction (Theorem~\ref{thm:II1_red}). \textbf{(b)}~The four exact scaling zones of Lemma~\ref{lem:quad_sandwich}(4): ratio Ramsey ($K_0 = 10^{10} \gg 5\cdot 10^5$) separates adjacent dip annuli.}
  \label{fig:wedges_dip}
\end{figure}

\begin{theorem}[Refutation of Non-Osculating Single-Axis Regimes]
\label{thm:nonosc}
Suppose on $[N]^3 \times \{-1, 0, +1\}$ \textup{(}$N \ge R_{\mathrm{Prod}}^{(3)}(4; 8)$\textup{)} in the single-axis regime \textup{(}$r = 1$\textup{)}, normalized at $E(N, N, N, 0) = B^2_K$, we set $S_- := \st(E(N, N, N, -1)) \subseteq B^2_{\R}$, $P_- := S_- \cap \partial B^2_{\R}$, and $P_+ := \partial\st(E(1, 1, 1, +1) \cap 10 B^2_K) \cap \partial B^2_{\R}$. If every contact point $p \in P_- \cap P_+$ is non-osculating for every $w, m \in [N]^3$ \textup{(}$\st(R_{E(w, -1)}(\theta_+)) < 1$ in the $E(w, 0) = B^2_K$ frame and $\st(R_{E(m, +1)}(\theta_+^{\mathrm{out}})) > 1$ in the $E(m, 0) = B^2_K$ frame\textup{)}, then a contradiction ensues.
\end{theorem}

\begin{proof}
Since $(N, N, N, -1) \not\le (1, 1, 1, +1)$ while $S_-$ is a point or chord in $B^2_{\R}$, we have $|P_- \cap P_+| \in \{1, 2\}$.

\emph{Case~(A1): $P_- \cap P_+ = \{p\}$.} Normalize $E(3, 3, 3, 0) = B^2_K$ on $[4]^3 \times \{-1, 0, +1\}$, set $w := (3, 3, 3)$, and apply Lemma~\ref{lem:2basin} or~\ref{lem:chord_basin} to $E(w, -1) \subseteq B^2_K$, obtaining half-arcs $I_p^L, I_p^R$ covering $I_p$. Choose witness angles $\psi_1, \psi_2, \psi_3 \in I_p$ for $(3,1,1,-1) \not\le (2,4,4,+1)$, $(1,3,1,-1) \not\le (4,2,4,+1)$, and $(1,1,3,-1) \not\le (4,4,2,+1)$. By Pigeonhole, WLOG $\psi_1, \psi_2 \in I_p^*$ (center $\theta_*$). Setting $m := (1,3,3) < u := (2,3,3) < w := (3,3,3)$, $y_3 := (3,2,3)$, and $z_3 := (1,4,3)$, the angles $\psi_1, \psi_2$ witness all four join pairs at $w$ and the bridge pair $(w, -1) \not\subseteq (m, +1)$. Furthermore, each of the four $(0, +1)$ meet pairs at $m$ contains a $(-1, +1)$ non-inclusion (e.g., $(u, -1) \subseteq (u, 0)$ while $(u, -1) \not\subseteq (z_3, +1)$), which must witness in $P_- \cap P_+ = \{p\}$, so all four $(0, +1)$ meet pairs automatically witness inside $I_p$. Lemma~\ref{lem:join_meet} gives $P(\theta_*) = O(\sqrt{\eta}) F(\theta_*)$ and $P(\theta_{m, +}) = (1 - O(\sqrt{\eta})) F(\theta_{m, +})$, while the bridge witness gives $c_*(\psi_1 - \theta_*)^2 + c_*(\psi_1 - \theta_{m, +})^2 < F(\psi_1)$ ($c_* := \min(c_-, c_+)$), whence $|\theta_{m, +} - \theta_*| \le \frac{3}{\sqrt{c_*}}\sqrt{F(\theta_{m, +})}$. Integrating $|\frac{d}{d\varphi}\sqrt{P}| \le \sqrt{5\eta}$ (Lemma~\ref{lem:deriv_val}) gives $1 - O(\eta^{1/4}) < 3\sqrt{5\eta/c_*}$, contradicting $\eta \in \mK_K$.

\emph{Case~(A2): $P_- \cap P_+ = \{p, q\}$ \textup{(}$S_- = [p, q]$ is a chord\textup{)}.} Let $I_p, I_q$ be disjoint compact arcs from Lemmas~\ref{lem:chord_basin} and~\ref{lem:outer_curv}. Color every $2^3$-box $[a_1, b_1] \times [a_2, b_2] \times [a_3, b_3] \in \binom{[N]}{2}^3$ by $(\chi_1, \chi_2, \chi_3) \in \{p, q\}^3$ ($8$ colors) recording an arc $I_{\chi_j}$ witnessing the $j$-th crossed-facet pair $(b_1, a_2, a_3, -1) \not\subseteq (a_1, b_2, b_3, +1)$ ($j = 1$, and analogously $j = 2, 3$). Extract a monochromatic $[4]^3 \subset [N]^3$ with color $(\chi_1^*, \chi_2^*, \chi_3^*)$; by Pigeonhole, WLOG $\chi_1^* = \chi_2^* = p$. Re-normalizing $E(3, 3, 2, 0) = B^2_K$ ($O(\mK_K)$ change preserving $I_p, I_q$), Lemma~\ref{lem:chord_basin} at $w := (3, 3, 2)$ and Lemma~\ref{lem:outer_curv} at $m := (1, 3, 2)$ give single-basin quadratic bounds on all of $I_p$. With $u := (2, 3, 2)$, $y_3 := (3, 2, 2)$, $z_3 := (1, 4, 2) \in [4]^3$, box monotonicity locks all nine required witnesses inside $I_p$:
\begin{itemize}
  \item Join pairs: $(m, -1), (u, -1) \not\subseteq (y_3, 0)$ via $[1,3]\times[2,3]\times[1,4]$ ($j=2$); $(y_3, -1) \not\subseteq (m, 0)$ via $[1,3]\times[2,3]\times[1,4]$ ($j=1$); $(y_3, -1) \not\subseteq (u, 0)$ via $[2,3]\times[2,3]\times[1,4]$ ($j=1$).
  \item Meet pairs: $(w, 0) \not\subseteq (z_3, +1)$ via $[1,3]\times[3,4]\times[1,4]$ ($j=1$); $(u, 0) \not\subseteq (z_3, +1)$ via $[1,2]\times[3,4]\times[1,4]$ ($j=1$); $(z_3, 0) \not\subseteq (w, +1)$ via $[1,3]\times[3,4]\times[1,4]$ ($j=2$); $(z_3, 0) \not\subseteq (u, +1)$ via $[1,2]\times[3,4]\times[1,4]$ ($j=2$).
  \item Bridge pair: $(w, -1) \not\subseteq (m, +1)$ via $[1,3]\times[2,3]\times[1,4]$ ($j=1$).
\end{itemize}
Lemma~\ref{lem:join_meet} and the bridge witness again give $1 - O(\eta^{1/4}) < 3\sqrt{5\eta/c_*}$, contradiction.
\end{proof}

\begin{theorem}[Reduction of Single-Axis Exponential Area to the Minimal Two-Slice Configuration]
\label{thm:II1_red}
In the single-axis regime \textup{(}$r = 1$\textup{)}, for every $M \in \N$, either Theorem~\ref{thm:nonosc} yields an immediate contradiction, or a single $\SO^+(2,1)(K)$ boost maps a two-slice subgrid $[M]^3 \times \{A, B\}$ into a Minimal Two-Slice Configuration \textup{(}Definition~\ref{def:wall1}\textup{)}.
\end{theorem}

\begin{proof}
Replacing $M$ by $\max(M, R_{\mathrm{Prod}}^{(3)}(4; 8))$ if necessary (since Definition~\ref{def:wall1} is hereditary on subgrids), fix $M_4 \ge 4$ inside $[M + 1]^3 \times [R(3, M_4)]$. Color each pair of slices $t_1 < t_2$ as \emph{osculating} if either (i) for some $w \in [M]^3$, in the $E(w, t_2) = B^2_K$ frame, $\st(R_{E(w, t_1)}(\theta_+)) = 1$ at some contact point, or (ii) for some $m \in [M]^3$, in the $E(m, t_1) = B^2_K$ frame, $\st(R_{E(m, t_2)}(\theta_+^{\mathrm{out}})) = 1$; otherwise color $(t_1, t_2)$ \emph{non-osculating}. By 1D Ramsey:

\emph{Case~1: A non-osculating triple $t_1 < t_2 < t_3$ exists.} Renaming to $\{-1, 0, +1\}$, every $w \in [M]^3$ has $\st(R_{E(w, -1)}(\theta_+)) < 1$ and every $m \in [M]^3$ has $\st(R_{E(m, +1)}(\theta_+^{\mathrm{out}})) > 1$, so Theorem~\ref{thm:nonosc} yields a contradiction.

\emph{Case~2: An osculating clique $t_1 < \dots < t_{M_4}$ exists.} Rename to $[M_4]$ inside $[M + 1]^3 \times [M_4]$:
\begin{enumerate}[label=\emph{Step~2\alph*.}]
  \item \emph{Common horocycle shadow.} For each $t \in [M_4 - 1]$, $(t, M_4)$ is osculating at some $v_t \in [M]^3$. By Lemmas~\ref{lem:osc_equiv} and~\ref{lem:A2_identity}(1), in the global frame $E(M, M, M, M_4) = B^2_K$, every $E(z, t)$ ($z \in [M + 1]^3$) has singleton shadow $\{p_t\} \subset \partial B^2_{\R}$ and semi-axes $a(z, t) = a_t(1 + O(\mK_K))$, $b(z, t) = b_t(1 + O(\mK_K))$ with $a_t^2/b_t = 1 + O(\mK_K)$ and $b_1 \ll b_2 \ll \dots \ll b_{M_4 - 1} \in \mK_K$. Inclusion along $t$ forces $p_1 = \dots = p_{M_4 - 1}$; rotate this common point to $(0, 1)$.
  \item \emph{Step-back-by-$1$ control of $\Delta_0(z, t)$ and $R_{E(z, t)}(0, 1)$.} In the $E(v_1, M_4) = B^2_K$ frame rotated so $c(E(v_1, 1)) = (0, c_{1y})$ ($c_{1y} = 1 - b_1 - \delta_1$ with $\delta_1 := 1 - (c_{1y} + b_1) \ge 0$), set $F_2 := E(M, M, M, M_4) \supseteq B^2_K$ ($d_H(F_2, B^2_K) \in \mK_K$). By Lemma~\ref{lem:osc_equiv} (and in inner osculation~(i), via the same stationarity equation of Lemma~\ref{lem:osc_equiv}, since $\st(R_{E(v_1,1)}(\theta_+)) = 1$ forces $u_+ \in \mK_K$ and hence $|t_+|, |\gamma'| \ll a_1$), $E(v_1, 1)$ has horizontal major axis up to tilt $\ll a_1$. By 3D area-pinching on Slice~$1$, $E(M + 1, 1, 1, 1) \subseteq c_1 + (1 + 2\eta_1)(E(v_1, 1) - c_1)$ for some $\eta_1 \in \mK_K$, while $(M + 1, 1, 1, 1) \not\le (M, M, M, M_4)$ yields $p_* = c_1 + (1 + 2\eta_1) v \in E(M + 1, 1, 1, 1) \setminus F_2$ with $q_* = c_1 + v \in E(v_1, 1) \subseteq B^2_K$. Since $\|v\|_2 \le a_1$ and $\langle c_1, v\rangle \le w_{E(v_1, 1)}(0, 1) = b_1(1 + O(\mK_K))$, we have
  \[
    1 \;<\; \|p_*\|_2^2 \;=\; \|q_*\|_2^2 + 4\eta_1\langle c_1, v\rangle + (4\eta_1 + 4\eta_1^2)\|v\|_2^2 \;\le\; \|q_*\|_2^2 + 9\eta_1 b_1 \;\le\; 1 + 9\eta_1 b_1.
  \]
  In particular, $1 - \|q_*\|_2^2 \le 9\eta_1 b_1 \ll b_1$. Parametrizing $q_* = (a_1\sin\phi, c_{1y} + b_1\cos\phi)$ inside $E(v_1, 1)$ (horizontal major axis up to tilt $\ll a_1$) gives $1 - \|q_*\|_2^2 \ge 2\delta_1 + 2 b_1(1 - \cos\phi) - a_1^2\sin^2\phi - O(b_1^2) = 2\delta_1 + b_1(1 - \cos\phi)^2 - O(\mK_K)\, b_1\sin^2\phi - O(b_1^2)$, giving $(1 - \cos\phi)^2 \le 9\eta_1 + O(\mK_K)\sin^2\phi + O(b_1)$, hence $|\phi| \in \mK_K$, $\delta_1 = 1 - (c_{1y} + b_1) \ll b_1$, and $|x(q_*)| = a_1|\sin\phi| \ll a_1$ (so $|\arg(p_*) - \frac{\pi}{2}| \ll a_1 \asymp \sqrt{b_1}$). Any supporting normal $u(\theta_*)$ separating $p_* \notin F_2$ satisfies $1 \le h_{F_2}(\theta_*) < \|p_*\|_2\cos(\theta_* - \arg p_*) \le 1 + 4.5\eta_1 b_1$, forcing $|\theta_* - \arg p_*| \le 4\sqrt{\eta_1 b_1} \ll \sqrt{b_1}$ and $h_{F_2}(\theta_*) - 1 \le 4.5\eta_1 b_1$; integrating Lemma~\ref{lem:deriv_val} on $h_{F_2}(\theta) - 1 \ge 0$ between $\theta_*$ and $\frac{\pi}{2}$ (arc length $\ll \sqrt{b_1}$) then gives $h_{F_2}(\frac{\pi}{2}) - 1 \ll b_1$ and $|h_{F_2}'(\frac{\pi}{2})| \ll a_1$. Applying the unique north-tangent-preserving upper-triangular map $T : F_2 \mapsto B^2_K$ and using 3D area-pinching on Slice~$1$ ($E(v_1, 1) \subseteq c_1 + (1 + 2\eta_1)(E(1, 1, 1, 1) - c_1)$) transfers $\delta_1 \ll b_1$ to $E(1, 1, 1, 1)$, yielding $\Delta_0(z, t) := 1 - h_{E(z, t)}(0, 1) \le \Delta_0(1, 1, 1, 1) \ll b_1$ for all $z \in [M]^3, t \in [M_4 - 1]$. For each $t$, $E(1, 1, 1, 1) \subseteq E(v_t, t) \subseteq E(v_t, M_4) \subseteq B^2_K$ gives $1 - h_{E(v_t, M_4)}(0, 1) \ll b_1 \ll b_t$, so the upper-triangular normalization $E(v_t, M_4) \mapsto B^2_K$ forces $|\theta_+ - \frac{\pi}{2}| \ll a_t$, hence $w_{E(z, t)}(0, 1) = b_t(1 + O(\mK_K))$ and $R_{E(z, t)}(0, 1) = 1 + O(\mK_K)$ across all $z \in [M]^3$ and $t \in [M_4 - 1]$.
  \item \emph{Curvature-aware $\mu$-boost.} Restrict to $[M]^3 \times \{A, B\}$ ($A := 2, B := 3$), set $\varepsilon_t := \max_{z \in [M]^3}|1 - R_{E(z, t)}(0, 1)| \in \mK_K$ ($t \in \{2, 3\}$), and define
  \[
    \mu \;:=\; \max\!\left(\frac{b_1}{b_2},\; \frac{b_2}{b_3},\; \varepsilon_2,\; \varepsilon_3\right) \in \mK_K, \qquad \rho \;:=\; \mu^{1/4} b_2^{1/2} \quad (\rho^2 = \sqrt{\mu}\, b_2).
  \]
  Under $g_\rho \in \SO^+(2,1)(K)$ (Lemma~\ref{lem:exactQ}(4)) at $(0, 1)$, every $z \in [M]^3$ and $t \in \{2, 3\}$ satisfy $\gamma_\rho(E(z, t)) = b_t(1 + O(\mK_K))$, $\tilde{A}_0(z, t) = \frac{2\Delta_0(z, t)}{\rho^2}(1 + o(1)) \ll \sqrt{\mu}$, $\tilde{A}_4(z, 2) = 4\sqrt{\mu}(1 + o(1)) =: C_A \in \mK_K$, and $\tilde{A}_4(z, 3) = 4\sqrt{\mu}\frac{b_2}{b_3}(1 + o(1)) \le 4\mu^{3/2} \ll C_A$. By Lemma~\ref{lem:A2_identity}(2) (using $|\Sigma_{xy}| \lesssim \sqrt{\varepsilon_t + |a^2/b - 1|}\, a_t b_t$ and $|x_*| \le \sqrt{2\Delta_0} \ll \sqrt{b_1}$), $|\tilde{A}_2(z, t)| \ll \sqrt{\mu} \asymp C_A$, and by Lemma~\ref{lem:exactQ}(3), $|\tilde{A}_1(z, t)|, |\tilde{A}_3(z, t)| \ll C_A$. Combining all five bounds $\tilde{A}_k(z, 3) \ll \sqrt{\mu} \asymp C_A$ ($0 \le k \le 4$) via Lemma~\ref{lem:exactQ}(1) gives $\max_{z \in [M]^3} d_H(g_\rho(E(z, 3)), B^2_K) \ll \sqrt{\mu} \asymp C_A$, so re-normalizing $g_\rho(E(M, M, M, 3)) \mapsto B^2_K$ preserves $C_A = 4\sqrt{\mu}(1 + o(1)) \gg s_B$ and $r_A \in \mK_K$, placing $[M]^3 \times \{A, B\}$ inside Definition~\ref{def:wall1}. \qedhere
\end{enumerate}
\end{proof}

\section{The Minimal Two-Slice Obstruction}
\label{sec:wall1}

\begin{definition}[Minimal Two-Slice Configuration]
\label{def:wall1}
Let $K$ be a non-Archimedean real closed field and $M \in \N$. A two-slice $K$-ellipse order $E : [M]^3 \times \{A, B\} \to \Ell(B^2_K)$ ($A < B$), normalized at $E(M, M, M, B) = B^2_K$, forms a \emph{Minimal Two-Slice Configuration} if:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item every Slice-$B$ ellipse lies in Case~I with $d_H(E(z, B), B^2_K) \le s_B \in \mK_K$ for all $z \in [M]^3$;
  \item the top Slice-$A$ corner $E_A := E(M, M, M, A)$ lies in Case~I, and its exact dual quartic $Q_A(w) := Q_{E_A}(w) = \sum_{k=0}^4 A_k(E_A) w^k \in K[w]_{\le 4}^+$ (Lemma~\ref{lem:exactQ}) has leading coefficient $C_A := A_4(E_A) \gg s_B$. Writing its centroid as $c_A := -A_3(E_A)/(4 C_A) \in \mK_K$ and applying the south-pole-fixing parabolic shear $\tau_{c_A} \in \SO^+(2,1)(K)$ to obtain $Q_{\tau_{c_A}(E_A)}(w) = \widetilde{C}_A(w^4 + \alpha_2 w^2 + \alpha_1 w + \alpha_0)$, its \emph{spread radius} satisfies $r_A := \max(|\alpha_2|^{1/2}, |\alpha_1|^{1/3}, \alpha_0^{1/4}) \in \mK_K$.
\end{enumerate}
Lower Slice-$A$ ellipses $E(z, A)$ ($z < (M, M, M)$) are arbitrary subject only to $E(z, A) \subseteq E_A \cap E(z, B)$.
\end{definition}

\begin{remark}[Necessity of All Three Slice-$B$ Axes]
\label{rem:2d_wall1}
No 2D slice argument can rule out Definition~\ref{def:wall1}: taking any embedding $(a, b) \mapsto A(a, b) X^2 + B(a, b) X + C(a, b)$ of $[M]^2$ into positive-definite quadratics (e.g., via closed intervals on $\R$, since every 2D poset is an interval containment order) and setting $\delta = \varepsilon^{100 M}$, $\rho = \varepsilon^{1000 M}$, the quartics $q_{(a, b, t)}(w) := \varepsilon^{M - t} w^4 + \delta(A(a, b) w^2 + B(a, b)\rho w + C(a, b)\rho^2)$ embed $[M]^2 \times [M]$ into $\R[w]_{\le 4}^+$ for every $M \in \N$. Thus all three Slice-$B$ coordinates $(x_1, x_2, x_3)$ must be used.
\end{remark}

\subsection{Exact Non-Linearized Foundations and Support Nonconstancy}
\label{sec:wall1_found}

\begin{lemma}[North-Pole Witness Localization]
\label{lem:w1_loc}
In Definition~\ref{def:wall1}, after shifting $E_A$'s centroid $c_A \in \mK_K$ to $0$ via $\tau_{c_A} \in \SO^+(2,1)(K)$ \textup{(}Lemma~\ref{lem:exactQ}(4), preserving $C_A \gg s_B$ and $r_A \in \mK_K$\textup{)}, every witness $w_*$ of $E(y, A) \not\subseteq E(z, B)$ obeys $w_* \in \mK_K$.
\end{lemma}

\begin{proof}
Write $Q_A(w) = C_A(w^4 + \alpha_2 w^2 + \alpha_1 w + \alpha_0) \ge 0$. Since $E(y, A) \subseteq E_A$, Lemma~\ref{lem:exactQ}(1)--(2) gives $Q_{E(z, B)}(w_*) > (1 - 3 s_B) Q_A(w_*)$. For all $|w| \ge 10 r_A$, $|\alpha_2 w^2| + |\alpha_1 w| + |\alpha_0| < \frac{1}{2} w^4$, so $Q_A(w) \ge \frac{1}{2} C_A w^4$. If $|w_*| \ge c > 0$ (standard real), then $Q_A(w_*)/(1 + w_*^2)^2 \ge \frac{1}{2} C_A c^4/(1 + c^2)^2 \gg 4 s_B \ge Q_{E(z, B)}(w_*)/(1 + w_*^2)^2$, contradicting $Q_{E(z, B)}(w_*) > (1 - 3 s_B) Q_A(w_*)$.
\end{proof}

\begin{lemma}[Unconditional Support Nonconstancy via $\Sym_2(K)$ Obstruction]
\label{lem:sym2}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item There exists a finite integer $M_{\mathrm{sym}} \in \N$ such that over every real closed field $K$, there is no order-embedding $A : [M_{\mathrm{sym}}]^3 \to (\Sym_2(K), \preceq)$, where $\preceq$ denotes the Loewner positive semidefinite order \textup{(}$A \preceq B \iff B - A$ is positive semidefinite; equivalently, into quadratic polynomials $(a X^2 + 2 b X + c, \le_{\mathrm{pt}})$\textup{)}.
  \item Consequently, for every real closed field $K$, every 3D ellipse order $E : [M_{\mathrm{sym}}]^3 \to \Ell(K^2)$, and every direction $u_0 \in S^1_K$, the coordinatewise non-decreasing function $z \mapsto h_{E(z)}(u_0)$ is never constant on $[M_{\mathrm{sym}}]^3$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Deduction of \textup{(2)} from \textup{(1)}.} If $h_{E(z)}(u_0) \equiv h_0$ on $[M_{\mathrm{sym}}]^3$, normalize $E(M_{\mathrm{sym}}\one) \mapsto B^2_K$ via an affine map $T$ sending the supporting line $\{\langle x, u_0\rangle = h_0\}$ to $\{y' = 1\}$. Every $T(E(z)) \subseteq B^2_K$ is then tangent to $B^2_K$ at $(0, +1)$, so north-pole stereographic inversion $\Phi(x', y') := (\frac{x'}{1-y'}, \frac{1+y'}{1-y'})$ maps $T(E(z)) \setminus \{(0, +1)\}$ to a quadratic epigraph $\{Y \ge a(z) X^2 + 2 b(z) X + c(z)\}$, yielding an embedding $z \mapsto -A(z)$ of $[M_{\mathrm{sym}}]^3$ into $(\Sym_2(K), \preceq)$, contradicting (1).

\emph{Proof of \textup{(1)}.} By Tarski--Seidenberg, it suffices to refute $A^{(N)} : [N]^3 \to (\Sym_2(\R), \preceq)$ for all $N \in \N$. Write $q_z(X) := a(z) X^2 + 2 b(z) X + c(z)$, so $z \le w \iff a(w) \ge a(z),\; c(w) \ge c(z),\; (a(w) - a(z))(c(w) - c(z)) \ge (b(w) - b(z))^2$. First observe that on any $[2]^3$, neither $a(z)$ nor $q_z(X_*)$ ($X_* \in \R$) can be constant: if $a \equiv a_0$ then $(b(z) - b(\one))^2 \le 0$ forces $b \equiv b(\one)$, reducing $q_z$ to a chain in $c(z)$ (impossible on $[2]^3$), and order-automorphisms $X \mapsto X + X_*$ and $q_z(X) \mapsto X^2 q_z(1/X)$ carry $q_z(X_*)$ to $a(z)$.

\emph{Step~1.} For each $n \ge 2$, set $M_n := (10 n)^n + 2$ and $N_n := R_{\mathrm{lex}}^{(3)}(M_n, n)$, and apply Lemma~\ref{lem:lex_ramsey} ($C' = n$) to $a(z)$ on $[N_n]^3$ to extract $T^{(n)} \cong [M_n]^3$ (non-constant, relabeling top axis $k_a = 1$, with unit $x_1$-steps $\alpha_t(y) := a(t + 1, y) - a(t, y) > 0$). If $a$ is $[1, 6]$-comparable, thin $x_1$ to $t_j := (10 n)^{j-1}$ ($1 \le j \le n$), converting every retained step ratio to $\ge \frac{3}{2} n > n$ (factor-$n$ growing). Passing to $K^* := \R^{\N}/\mathcal{U}$ gives $A : \N^3 \to (\Sym_2(K^*), \preceq)$ where $a$ has strict top lex axis $k_a = 1$ and is either strictly infinitesimally growing ($\alpha_{t+1}(y') \gg \alpha_t(y)$) or strictly infinitesimally shrinking ($\alpha_{t+1}(y') \ll \alpha_t(y)$).

\emph{Step~2.} Fix $M_4 := 605$, $M_3 := R_{\mathrm{lex}}^{(3)}(M_4, 100) + 3$, and $N_3 := R_{\mathrm{lex}}^{(3)}(M_3, 10) + 1$. For each $x$ in $D_0 := \{2, \dots, N_3\} \times [N_3]^2$ (growing $a$) or $[N_3 - 1] \times [N_3]^2$ (shrinking $a$), define the canonical unit $x_1$-edge $e(x) := (x - e_1 \to x)$ (growing) or $(x \to x + e_1)$ (shrinking) and its unique minimizer $X_{\min}(x) := -\Delta b(e(x))/\Delta a(e(x)) \in K^*$. Apply Lemma~\ref{lem:lex_ramsey} ($C' = 10$) to $X_{\min}$ on $D_0$ to extract $S_3 \cong [M_3]^3$. Pick the extremal corner $w_* \in S_3$ with $(w_*)_{k_X} = M_3 - 1$ if shrinking and $1$ otherwise, and with every secondary active coordinate $k \neq k_X$ placed at its $\sigma_k$-extremal endpoint ($M_3$ if shrinking with $\sigma_k = \sigma_{k_X}$ or growing/comparable with $\sigma_k = -\sigma_{k_X}$; $1$ otherwise). Set $X_* := X_{\min}(w_*)$ and drop $\{1, M_3 - 1, M_3\}$ along $k_X$ to get $S_3^\circ \cong [M_3 - 3]^3$. Whenever $X_{\min}$ is non-constant, any $w_1, w_2 \in S_3^\circ$ separated by $\ge 2$ steps along $k_X$ obey
\begin{equation}
  \label{eq:sym2_ratio}
  \frac{\max(|X_{\min}(w_1) - X_*|,\, |X_{\min}(w_2) - X_*|)}{\min(|X_{\min}(w_1) - X_*|,\, |X_{\min}(w_2) - X_*|)} \;>\; \min\!\left(\frac{900}{19},\; 1 + \frac{1}{6 M_3}\right) \;>\; 1.
\end{equation}
Translate $\widetilde{X} := X - X_*$, leaving $a(x)$ unchanged, setting $\tilde{c}(x) := q_x(X_*)$, and shifting $\widetilde{X}_{\min}(x) = X_{\min}(x) - X_*$.

\emph{Step~3.} Apply Lemma~\ref{lem:lex_ramsey} ($C' = 100$) to $\tilde{c}$ on $S_3^\circ$ to extract $S_4 \cong [605]^3$ (non-constant, top axis $k_{\tilde{c}} \in \{1, 2, 3\}$). Every comparable edge $e$ satisfies $(\sqrt{\Delta a}|\widetilde{X}| - \sqrt{\Delta\tilde{c}})^2 \le \tilde{q}_e(\widetilde{X}) \le 2(\Delta a\widetilde{X}^2 + \Delta\tilde{c})$, and every $S_4$-unit backward/forward $x_1$-edge $E$ dominates $e(w) \subseteq E$ with $\Delta a(e(w)) = (1 - o(1))\Delta a(E)$.

In \emph{Case~I \textup{(}infinitesimally growing $a$\textup{)}}:
\begin{itemize}
  \item If $k_{\tilde{c}} = 2 \neq 1$ and $\tilde{c}$ is growing or comparable $[1, 6]$, on $m=(1,1,1), p=(1,1,2), u=(3,1,1), v=(1,602,1), s=(3,602,1)$ ($p \not\le s$), setting $A := \Delta a(u - m)$ and $C := \Delta\tilde{c}(v - m)$, the quadratic $\tilde{q}_s - \tilde{q}_p \ge \frac{1}{2}(\tilde{q}_u - \tilde{q}_m) + \frac{1}{2}(\tilde{q}_v - \tilde{q}_m) - (\tilde{q}_p - \tilde{q}_m)$ has $\widetilde{X}^2$-coefficient $\ge (\frac{1}{2} - o(1)) A$, constant term $\ge 0.49 C$, and $|2\widetilde{X}|$-coefficient $\le (\frac{1}{20} + o(1))\sqrt{A C} < 0.49\sqrt{A C}$, forcing $\tilde{q}_s \ge \tilde{q}_p$, contradiction.
  \item If $k_{\tilde{c}} = 2 \neq 1$ and $\tilde{c}$ is shrinking, on $p=(1,1,2) \le u=(1,4,2) \ge q=(1,4,1) \le s=(3,4,1)$ ($p \not\le s$), the bridge identity $\tilde{q}_s - \tilde{q}_p = (\tilde{q}_s - \tilde{q}_q) + (\tilde{q}_u - \tilde{q}_p) - (\tilde{q}_u - \tilde{q}_q)$ has $\Delta a(u-p), \Delta a(u-q) \ll \Delta a(s-q)$ and $\Delta\tilde{c}(u-q), \Delta\tilde{c}(s-q) \le 10^{-6}\Delta\tilde{c}(u-p)$, forcing $\tilde{q}_s \ge \tilde{q}_p$, contradiction.
  \item If $k_{\tilde{c}} = 1$ and $\tilde{c}$ is shrinking ($L := 3$) or comparable $[1, 6]$ ($L := 601$), the same four-point bridge $\tilde{q}_s - \tilde{q}_p = (\tilde{q}_s - \tilde{q}_q) + (\tilde{q}_u - \tilde{q}_p) - (\tilde{q}_u - \tilde{q}_q)$ on $p=(1,1,2) \le u=(L,1,2) \ge q=(L,1,1) \le s=(L+2,1,1)$ forces $\tilde{q}_s \ge \tilde{q}_p$, contradiction.
  \item If $k_{\tilde{c}} = 1$ and $\tilde{c}$ is factor-$100$ growing (relabeling $\{2, 3\}$ so $k_X \in \{1, 2\}$): in \emph{Pass~1}, on $m_0=(1,1,1), p_0=(1,1,2), s_1=(5,1,1), s_2=(6,1,1)$ ($p_0 \not\le s_2$), any witness $\widetilde{X}_*$ of $\tilde{q}_{m_0 \to s_1} + \tilde{q}_{s_1 \to s_2} < \tilde{q}_{p_0} - \tilde{q}_{m_0}$ pins $|\widetilde{X}_*| \in [\frac{4}{5}, \frac{6}{5}] r(m_0 \to s_1) \cap [\frac{4}{5}, \frac{6}{5}] r(s_1 \to s_2)$ ($r(E) := \sqrt{\Delta\tilde{c}(E)/\Delta a(E)}$), forcing $\Delta\tilde{c}(5 \to 6)/\Delta\tilde{c}(1 \to 5) \in K^* \setminus \OK_{K^*}$. In \emph{Pass~2}, on $m_1=(4,1,1), p_1=(4,1,2), w_1=(6,1,1), w_2=(8,3,1)=s$ ($p_1 \not\le s$), setting $E_1 = ((5,1,1) \to w_1)$ and $E_2 = ((7,3,1) \to w_2)$, Pass~1 locks $\Delta a(p_1-m_1) \ll \Delta a(E_1) \ll \Delta a(E_2)$ and $\Delta\tilde{c}(p_1-m_1) \ll \Delta\tilde{c}(E_1) < \Delta\tilde{c}(E_2)$; squeezing $e(w_i) \subseteq E_i$ at any witness $\widetilde{X}_* \neq 0$ locks $X_{\min}(w_i) - X_* = \widetilde{X}_*(1 + O(\mK_{K^*}))$ for $i = 1, 2$, contradicting constant $X_{\min}$ or~\eqref{eq:sym2_ratio}.
\end{itemize}
\emph{Case~II \textup{(}infinitesimally shrinking $a$\textup{)}} is the exact order-dual of Case~I; its complete explicit vertex verification is recorded in Appendix~\ref{app:sym2}.
\end{proof}

\begin{lemma}[Exact Non-Linearized Scale, Quadratic-Basin Minimizer, and Two-Zone Dip Bound]
\label{lem:quad_sandwich}
Let $E_1 \subseteq E_2 \subseteq B^2_K$ satisfy $d_H(E_i, B^2_K) \le s_B \in \mK_K$, and set $f_e(\varphi) := h_{E_2}(u_{\mathrm{np}}(\varphi)) - h_{E_1}(u_{\mathrm{np}}(\varphi)) \ge 0$, $\Delta_e := \|f_e\|_\infty$, $a_0(e) := f_e(0)$, $a_1(e) := f_e'(0)$, $a_2(e) := \frac{1}{2} f_e''(0) = \frac{1}{2}(R_{E_2}(0, 1) - R_{E_1}(0, 1) - f_e(0))$ \textup{(}where $R_{E_i}(0, 1)$ is the boundary radius of curvature at outward normal $(0, +1)$\textup{)}, and $a_4(e) := f_e(\pi)$ \textup{(}the south-pole support gap\textup{)}. Then:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \textup{(Additivity \& Scale Bound)} For any chain $E_1 \subseteq E_2 \subseteq E_3$, $a_k(E_1 \to E_3) = a_k(E_1 \to E_2) + a_k(E_2 \to E_3)$ for $k \in \{0, 1, 2, 4\}$, and
  \begin{equation}
    \label{eq:scale1}
    \Delta_e \;=\; \|f_e\|_\infty \;\le\; 20\big(a_0(e) + a_2^+(e) + a_4(e)\big).
  \end{equation}
  \item \textup{(Exact $\Delta_e$-Scaled Derivative Bounds)} $\|f_e^{(4)}\|_\infty \le 400\,\Delta_e$, $|a_1(e)| \le 25\sqrt{a_0(e)(a_2^+(e) + \sqrt{a_0(e)\Delta_e})}$, and $|f_e'''(0)| \le 400\sqrt{\Delta_e(a_2^+(e) + \sqrt{a_0(e)\Delta_e})}$.
  \item \textup{(Quadratic-Basin Convexity, Unique Minimizer $c_{\mathrm{quad}}(e)$, \& Rotation Covariance)} Whenever $a_2(e) > 0$ and $a_0(e)\Delta_e \le 10^{-10} a_2(e)^2$, set $\rho_\Delta(e) := \sqrt{a_2(e)/\Delta_e}$ and $r_e := \frac{1}{1000}\rho_\Delta(e)$. Then:
  \begin{itemize}
    \item[\textup{(3a)}] $a_2(e) < f_e''(\varphi) < 3 a_2(e)$ for all $\varphi \in [-r_e, r_e]$;
    \item[\textup{(3b)}] $|a_1(e)| \le 6\sqrt{a_0(e) a_2(e)}$, and $f_e$ has a unique critical point $c_{\mathrm{quad}}(e) \in (-r_e, r_e)$ with $|c_{\mathrm{quad}}(e)| \le 6\sqrt{a_0(e)/a_2(e)} \le 0.06\, r_e$ and $f_e(c_{\mathrm{quad}}(e)) + \frac{1}{2} a_2(e)(\varphi - c_{\mathrm{quad}}(e))^2 \le f_e(\varphi) \le f_e(c_{\mathrm{quad}}(e)) + \frac{3}{2} a_2(e)(\varphi - c_{\mathrm{quad}}(e))^2$ on $[-r_e, r_e]$;
    \item[\textup{(3c)}] whenever $a_0(e)\Delta_e \le 10^{-12} a_2(e)^2$ and $|c_*| \le 10^{-6}\rho_\Delta(e)$, the pure rotation $R_{c_*}(e)$ satisfies $a_2(R_{c_*}(e)) \in (0.999, 1.001)\, a_2(e)$, $\rho_\Delta(R_{c_*}(e)) \in (0.999, 1.001)\,\rho_\Delta(e)$, $a_0(R_{c_*}(e))\Delta_e < 10^{-10} a_2(R_{c_*}(e))^2$, and $c_{\mathrm{quad}}(R_{c_*}(e)) = c_{\mathrm{quad}}(e) - c_*$ identically.
  \end{itemize}
  \item \textup{(Exact Two-Zone Dip Bound on $|\varphi| \le \frac{1}{5}$)} Whenever $a_2(e) > 0$ and $a_0(e)\Delta_e \le 10^{-10} a_2(e)^2$:
  \begin{itemize}
    \item \emph{Inner Quadratic Zone:} $f_e(\varphi) \ge \frac{1}{8} a_2(e)\varphi^2$ for all $|\varphi| \in \big[60\sqrt{a_0(e)/a_2(e)},\; \frac{1}{1000}\rho_\Delta(e)\big]$;
    \item \emph{Outer Quartic Zone:} $f_e(\varphi) \ge 10\, a_2(e)\varphi^2$ for all $|\varphi| \in \big[500\,\rho_\Delta(e),\; \frac{1}{5}\big]$ \textup{(}valid even if $a_0(e) = 0$\textup{)};
    \item \emph{Small-Angle Baseline:} if $a_0(e) > 0$, then $f_e(\varphi) \ge \frac{1}{2} a_0(e)$ for all $|\varphi| \le \frac{1}{100}\sqrt{a_0(e)/a_2(e)}$.
  \end{itemize}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $T_{\mathrm{np}}(z) := A_{\mathrm{np}}(z - c(E_2))$ be the unique north-pole-preserving affine normalization mapping $E_2 \mapsto B^2_K$ whose linear part $A_{\mathrm{np}} = R_\theta \Sigma(E_2)^{-1/2}$ ($R_\theta \in \SO(2)$, $|\theta| = O(s_B)$) is upper triangular: $A_{\mathrm{np}} = \begin{pmatrix} \alpha & \beta \\ 0 & \gamma \end{pmatrix}$ with $\alpha, \gamma = 1 + O(s_B)$ and $\beta = O(s_B)$, so $A_{\mathrm{np}}^T(0, 1) = \gamma(0, 1)$ and $w_{\mathrm{orig}}(w) = \frac{\alpha}{\gamma} w(1 + O(s_B|w|) + O(w^2))$ has zero additive offset at $w = 0$. Then $Q_e^{\mathrm{np}}(w) := Q_{T_{\mathrm{np}}(E_1)}(w) = \sum_{k=0}^4 A_k w^k \ge 0$ satisfies $A_0 = 2(1 + O(s_B)) a_0(e)$, $A_4 = 2(1 + O(s_B)) a_4(e)$, and
\begin{equation}
  \label{eq:NP2}
  A_2 \;=\; 8\frac{\alpha^2}{\gamma} a_2(e)(1 + O(s_B)) + O\!\left(A_0 + s_B\sqrt{A_0(|a_2(e)| + \sqrt{A_0 a_4(e)})}\right).
\end{equation}
Lemma~\ref{lem:exactQ}(3) and AM--GM give $Q_e^{\mathrm{np}}(w)/(1 + w^2)^2 \le 7 A_0 + 8 A_4 + 3 A_2^+$, and pulling back by $T_{\mathrm{np}}^{-1} = I_2 + O(s_B)$ gives~\eqref{eq:scale1}.

(2) Lemma~\ref{lem:lin}(2) gives $\|f_e^{(4)}\|_\infty \le 400\Delta_e$, so $0 \le f_e(\pm R) \le a_0 \pm a_1 R + a_2 R^2 \pm \frac{1}{6} f_e'''(0) R^3 + 20\Delta_e R^4$; the two-radius subtraction of Lemma~\ref{lem:exactQ}(3) with $\Gamma := a_2^+ + 2\sqrt{20 a_0\Delta_e}$ (using the sharper constant $\frac{33}{8}$ proved inside Lemma~\ref{lem:exactQ}(3) for the cubic term) yields both bounds.

(3a)--(3c) Under $a_0\Delta_e \le 10^{-10} a_2^2$, (2) gives $|f_e'''(0)| \le 401\sqrt{\Delta_e a_2}$, so Taylor's theorem on $|\varphi| \le r_e$ gives $|f_e''(\varphi) - 2 a_2| < a_2$, proving (3a). Applying the general $C^2$ clause of Lemma~\ref{lem:deriv_val} on $[-r_e, r_e]$ with $M = 3 a_2$ (since $\sqrt{2 a_0/(3 a_2)} < 0.01 r_e < r_e$) then yields $|a_1| \le \sqrt{6 a_0 a_2} < 6\sqrt{a_0 a_2} \le 0.06\, a_2 r_e$, so $f_e'$ changes sign across $[-r_e, r_e]$, giving unique $c_{\mathrm{quad}}(e)$ with $|c_{\mathrm{quad}}(e)| \le 6\sqrt{a_0/a_2}$ and (3b). For (3c), $|c_*| \le 10^{-6}\rho_\Delta(e)$ gives $|f_e''(c_*) - 2 a_2| < 10^{-3} a_2$ and $f_e(c_*)\Delta_e < 7.5\cdot 10^{-11} a_2^2$, whence uniqueness forces $c_{\mathrm{quad}}(R_{c_*}(e)) = c_{\mathrm{quad}}(e) - c_*$.

(4) The inner zone follows from (3b) since $|\varphi - c_{\mathrm{quad}}(e)| \ge \frac{9}{10}|\varphi|$. For the outer zone, if $500\rho_\Delta(e) \le \frac{1}{5}$ then $\Delta_e \ge 6\cdot 10^6 a_2(e)$, so~\eqref{eq:scale1} forces $a_4(e) \ge \frac{1}{21}\Delta_e$; passing to $Q_e^{\mathrm{np}}(w_{\mathrm{np}}) \ge 0$, $|\varphi| \ge 500\rho_\Delta(e)$ gives $|w_{\mathrm{np}}| > 20\sqrt{A_2/A_4}$, whence Lemma~\ref{lem:exactQ}(3) yields $Q_e^{\mathrm{np}}(w_{\mathrm{np}}) > \frac{1}{2} A_4 w_{\mathrm{np}}^4 \ge 200 A_2 w_{\mathrm{np}}^2$, i.e., $f_e(\varphi) \ge 10 a_2(e)\varphi^2$. The small-angle baseline follows by Taylor's theorem on $|\varphi| \le \frac{1}{100}\sqrt{a_0/a_2}$.
\end{proof}

\subsection{Box Dual-Quartic Scales, Single-Grid Dominance, and Antipodal Witnesses}
\label{sec:wall1_hquad}

We record here the exact box-scale notation used throughout Sections~\ref{sec:wall1_hquad}--\ref{sec:wall1_master}:
\begin{itemize}
  \item \emph{Global curvature function and slice width:} On Slice~$B$, set $\alpha_2(z) := \frac{1}{2} h_{E(z, B)}''(0) \in K$, so $a_2(z_1 \to z_2) = \alpha_2(z_2) - \alpha_2(z_1)$ identically. For any function $f$ regularized by Lemma~\ref{lem:lex_ramsey} along top axis $k_1$, its \emph{slice-$s$ width} is $W_s := \max_y f(y, s) - \min_y f(y, s)$ (where $y$ ranges over all non-$k_1$ coordinates).
  \item \emph{Interior box scales:} Given a product sub-box $B = I_1 \times I_2 \times I_3 \subseteq S$ of side $m + 2$, let $B^\circ \cong [m]^3$ denote its strict interior obtained by removing $\min(I_j)$ and $\max(I_j)$ from each factor, with top corner $z_{\max}(B^\circ)$. Let $T_{\mathrm{np}} : E(z_{\max}(B^\circ), B) \mapsto B^2_K$ be the north-pole-preserving normalization of Lemma~\ref{lem:quad_sandwich}(1), and for $z \in B^\circ$ write $Q_{T_{\mathrm{np}}(E(z, B))}(w) = \sum_{k=0}^4 A_k^{\mathrm{box}}(z, B)\, w^k \ge 0$. Define the three interior box scales
  \[
    A_0^\circ(B) := \max_{z \in B^\circ} A_0^{\mathrm{box}}(z, B), \quad
    M_2^\circ(B) := \max_{z \in B^\circ} \max\!\big(0, A_2^{\mathrm{box}}(z, B)\big), \quad
    a_4^\circ(B) := \max_{z \in B^\circ} A_4^{\mathrm{box}}(z, B),
  \]
  and, when $a_4^\circ(B) > 0$, the transition scale $\rho_{\mathrm{tr}}(B^\circ) := \sqrt{M_2^\circ(B)/a_4^\circ(B)}$.
  \item \emph{Normalized limit polynomial and zero set:} For any ellipse $F \subseteq B^2_K$ with exact dual quartic $Q_F(w) = \sum_{k=0}^4 A_k(F) w^k \ge 0$, define its scale $\Lambda(F) := \max_{0 \le k \le 4} |A_k(F)|$ and normalized standard-part polynomial $P_F^*(w) := \st(Q_F(w)/\Lambda(F)) \in \R[w]_{\le 4}^+$. Its \emph{projective zero set} $Z(F) \subset S^1_{\R}$ consists of all $u(w_0)$ with $P_F^*(w_0) = 0$, together with the south pole $(0, -1)$ if and only if the $w^4$-coefficient of $P_F^*$ vanishes (since $Q_F \ge 0$ is not identically zero, $|Z(F)| \in \{0, 1, 2\}$). When $F = E(z_{\max}(H), A)$ is the top Slice-$A$ ceiling of a grid $H$ (possibly after a boost), we write $\tilde{\Lambda}_{\mathrm{top}} := \Lambda(F)$ and $P_{\mathrm{top}}^* := P_F^*$.
  \item \emph{Product Ramsey notation:} For integers $d, c, m, k \ge 1$, we write $R_{\mathrm{Prod}}^{(d)}(m;\, c)$ for $c$-coloring $2^d$-boxes in $\binom{[N]}{2}^d$ (as in Lemma~\ref{lem:ratio_ramsey}), and $R_{c\text{-col}}^{(d)}(m;\, k)$ for $c$-coloring $k^d$-boxes in $\binom{[N]}{k}^d$ (so $R_{c\text{-col}}^{(d)}(m;\, 2) = R_{\mathrm{Prod}}^{(d)}(m;\, c)$, while $k = 1$ denotes vertex coloring).
  \item \emph{Two-way separating-line boost identities:} For any $E_1, E_2 \subseteq B^2_K$ and $\rho \in (0, 1)$, if a supporting line $\hat{\ell} = \{U\hat{x} + V\hat{y} = k\}$ ($k \le 1$, $(U, V) = u(\hat{w}_*)$) separates $g_\rho(E_1) \not\subseteq g_\rho(E_2)$, its pullback $\ell = g_\rho^{-1}(\hat{\ell})$ has normal $n(k) = (U, \alpha_\rho V + \beta_\rho k)$ satisfying
  \begin{equation}
    \label{eq:bpull}
    \rho(1 + \hat{w}_*^2)\, n(k) \;=\; \left(2\rho\hat{w}_*,\; 1 - \rho^2\hat{w}_*^2 - \frac{1-\rho^2}{2}(1+\hat{w}_*^2)(1-k)\right).
  \end{equation}
  Conversely, on a Case-I box $B^\circ$ with $a_4^\circ(B) > M_2^\circ(B) \gg A_0^\circ(B) + \sqrt{a_4^\circ(B) A_0^\circ(B)}$ and $\rho_{\mathrm{tr}} := \rho_{\mathrm{tr}}(B^\circ) \in \mK_K$, pushing forward a supporting line of $E_2$ at normal $u(w_*)$ ($w_* \in \mK_K$, height $k_0 = 1 - \epsilon'$, $0 \le \epsilon' \le 10(A_0^\circ + M_2^\circ w_*^2 + a_4^\circ w_*^4)$) by $g_{\rho_{\mathrm{tr}}}$ gives normal $\hat{n}$ with
  \begin{equation}
    \label{eq:fpush}
    \rho_{\mathrm{tr}}^{-1}(1 + w_*^2)\,\hat{n} \;=\; \left(2\rho_{\mathrm{tr}}^{-1} w_*,\; 1 - \rho_{\mathrm{tr}}^{-2} w_*^2 + \frac{\rho_{\mathrm{tr}}^{-2}-1}{2}(1+w_*^2)\epsilon'\right),
  \end{equation}
  which implies that $\hat{w}_* \in \mK_K \implies |w_*| \ll \rho_{\mathrm{tr}}(B^\circ)$.
\end{itemize}

Fix the standard core size $m_{\mathrm{core}} := \max(25, M_{\mathrm{sym}})$, the finite Ramsey factor $C' := 10^8$ ($C_1 := C' - 1$), and the dip-immunity threshold $K_0 := 10^{10}$ (exceeding the dip-annulus aspect ratio $5\cdot 10^5$ of Lemma~\ref{lem:quad_sandwich}(4); see Figure~\ref{fig:wedges_dip}(b)). A finite two-slice grid $S \cong [M']^3 \times \{A, B\}$ over $K$ (Slice~$B$ in Case~I at scale $s_B \in \mK_K$) satisfies \textbf{Hypothesis~\texttt{(H-Quad)}} at box size $m_{\mathrm{box}} \ge m_{\mathrm{core}}$ if for every $(m_{\mathrm{box}} + 2)^3$-box $B \subseteq S$:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item $M_2^\circ(B) \gg A_0^\circ(B) + \sqrt{a_4^\circ(B)\, A_0^\circ(B)}$ (\emph{quadratic-dominated}); and
  \item $B^\circ$ contains a contiguous-in-$B^\circ$ sub-box $B^\star \cong [m_{\mathrm{core}}]^3$ such that for every incomparable pair $(y, z)$ in $S$ with $y \le z_{\max}(B^\star)$ and $z \ge z'$ for some $z' \in B^\star$, every witness $w_*$ of $E(y, A) \not\subseteq E(z, B)$ obeys $w_* \in \mK_K$ and $a_4^\circ(B) w_*^4 \ll M_2^\circ(B) w_*^2$ (i.e., $|\varphi_*| \ll \rho_{\mathrm{tr}}(B^\circ)$).
\end{enumerate}
Observe that \texttt{(H-Quad)} is hereditary on every product subgrid $S' \subseteq S$ at the same box size $m_{\mathrm{box}}$.

\begin{theorem}[Single-Grid Quadratic-Dominance Closure]
\label{thm:hquad}
For every fixed integer $m_{\mathrm{box}} \ge m_{\mathrm{core}} = \max(25, M_{\mathrm{sym}})$, define the explicit finite forward budget
\begin{align*}
  L_{\mathrm{fin}} &:= 4 m_{\mathrm{box}} + 40, & L_{\mathrm{P2}} &:= R_{\mathrm{lex}}^{(3)}((10 C')^{L_{\mathrm{fin}}} + 2,\, C'), \\
  L_3 &:= L_{\mathrm{P2}} + 4 m_{\mathrm{box}} + 60, & L_c^\circ &:= R_{\mathrm{Prod}}^{(3)}(L_3 + 1;\, 27), \\
  L_c &:= 100^{L_c^\circ + 6} + 2, & L_2 &:= R_{\mathrm{lex}}^{(3)}(L_c,\, 10) + 2 m_{\mathrm{box}} + 4, \\
  L_1 &:= R_{\mathrm{lex}}^{(3)}((10 C')^{L_2} + 2,\, C'), & M_{\mathrm{HQ}}(m_{\mathrm{box}}) &:= R_{\mathrm{lex}}^{(3)}((10 C')^{L_1} + 2,\, C').
\end{align*}
Then no non-Archimedean real closed field $K$ admits a two-slice grid $S \cong [M_{\mathrm{HQ}}(m_{\mathrm{box}})]^3 \times \{A, B\}$ satisfying \texttt{(H-Quad)} at box size $m_{\mathrm{box}}$.
\end{theorem}

\begin{proof}
Write $m := m_{\mathrm{box}}$.

\emph{Step~1 \textup{(}Hereditary Comparable-Elimination\textup{)}.} Apply Lemma~\ref{lem:lex_ramsey} ($C' = 10^8$) to $h_0(z) := h_{E(z, B)}(0, +1)$ on $S$ (non-constant by Lemma~\ref{lem:sym2}(2); all signs $+1$; relabel top axis $k_0 = 1$). If $h_0$ is $[1, 6]$-comparable along $x_1$, thin $x_1$ to $t_j := (10 C')^{j-1}$ ($1 \le j \le L_1$), converting it permanently to factor-$> C'$ growing. Call this grid $S_1 \cong [L_1]^3$. On every product subgrid $S' \subseteq S_1$, uniform cross-slice decay forces every retained unit $x_1$-step ratio to stay $\le C_1^{-1}$ (shrinking) or $\ge C_1$ (growing), with strict lex order preserved. Next apply Lemma~\ref{lem:lex_ramsey} ($C' = 10^8$) to $\alpha_2(z)$ inside $S_1$ (top axis $k_2 \in \{1, 2, 3\}$, top sign $+1$ forced by $A_2 \ge -2\sqrt{A_0 a_4}$ and quadratic dominance) and thin comparable steps by $(10 C')^{j-1}$ to obtain $S_2 \cong [L_2]^3 \subseteq S_1$ on which both $h_0$ (along $k_0 = 1$) and $\alpha_2$ (along $k_2$) are permanently, hereditarily factor-$C_1$ shrinking or growing.

On $S_2^{\mathrm{int}} := [m + 3, L_2 - m - 2]^3$, fix once the canonical $S_2$-unit $x_{k_2}$-edge $e_{\mathrm{orig}}(x) := (x \to x + e_{k_2}^{S_2})$ (if $\alpha_2$ shrinks) or $(x - e_{k_2}^{S_2} \to x)$ (if $\alpha_2$ grows). Choose an $(m + 2)^3$-box $B_x \subseteq S_2$ as follows: if $\alpha_2$ shrinks, place $x$ at the $\sigma^{(2)}$-minimal corner on the bottom $x_{k_2}$-face of $B_x^\circ$ (so $x$ is the global $\alpha_2$-minimum of $B_x^\circ$ and $W_{s+1}$ bounds all slices $\ge x_{k_2} + 1$); if $\alpha_2$ grows, place $x$ at the coordinatewise top corner $z_{\max}(B_x^\circ) = x$ (i.e., $B_x^\circ = \prod_{j=1}^3 [x_j - m + 1, x_j] \subset S_2$). In the growing case, for any $z \in B_x^\circ$ on slice $x_{k_2}$, either $\alpha_2(z) \ge \alpha_2(x)$ (contributing $0$ to $\max(0, \alpha_2(x) - \alpha_2(z))$) or $\alpha_2(x - e_{k_2}) < \alpha_2(z) < \alpha_2(x)$ by strict lex order (contributing $< a_2(e_{\mathrm{orig}}(x))$), whereas for $z$ on slices $\le x_{k_2} - 1$, adjacent-slice widths give $\alpha_2(x) - \alpha_2(z) = (1 \pm 3 C_1^{-1}) a_2(e_{\mathrm{orig}}(x))$, with exact value $a_2(e_{\mathrm{orig}}(x))$ attained at $z = x - e_{k_2} \in B_x^\circ$. Together with~\eqref{eq:NP2} and quadratic dominance, this yields, unconditionally for all secondary signs $\sigma_2^{(2)}, \sigma_3^{(2)} \in \{+1, -1\}$,
\begin{equation}
  \label{eq:box8}
  M_2^\circ(B_x) \;\in\; \big[7\, a_2(e_{\mathrm{orig}}(x)),\; 9\, a_2(e_{\mathrm{orig}}(x))\big].
\end{equation}
Hence $a_0(e_{\mathrm{orig}}(x))\Delta_{e_{\mathrm{orig}}(x)} \ll a_2(e_{\mathrm{orig}}(x))^2$ by~\eqref{eq:scale1}, so Lemma~\ref{lem:quad_sandwich}(3) gives unique $c_{\mathrm{quad}}(e_{\mathrm{orig}}(x))$ and $\rho_\Delta(e_{\mathrm{orig}}(x))$ on $S_2^{\mathrm{int}}$; moreover, on any product subgrid $S' \subseteq S_2^{\mathrm{int}}$, every retained $S'$-unit $x_{k_2}$-edge $E(v)$ satisfies $a_2(E(v)) \in [1, 1 + 2 C_1^{-1}] a_2(e_{\mathrm{orig}}(v))$.

\emph{Step~2 \textup{(}Cases~1--3: $k_2 \neq 1$, or $k_2 = 1$ with Opposite Growth Directions\textup{)}.} Apply Lemma~\ref{lem:ratio_ramsey} ($K_0 = 10^{10}$) to $x \mapsto \rho_\Delta(e_{\mathrm{orig}}(x))$ over $S_2^{\mathrm{int}}$ to extract $S_3 \cong [L_{\mathrm{fin}}]^3$ with constant sign triple $(c_1^*, c_2^*, c_3^*) \in \{-1, 0, +1\}^3$ (relabeling $k_2 = 3$ when $k_2 \neq 1$). For any box $B_{\mathrm{sup}} \subseteq S_3$, write the ordered coordinate lists of its contiguous core $B_{\mathrm{sup}}^\star \cong [m_{\mathrm{core}}]^3$ as $B_{\mathrm{sup}}^\star = \prod_{j=1}^3\{i_j^{(1)} < i_j^{(2)} < \dots < i_j^{(m_{\mathrm{core}})}\}$. In all six sub-cases, Appendix~\ref{app:hquad} exhibits explicit $y \not\le z$ and $(m + 2)^3$-boxes $B_{\mathrm{sup}}, B_1 \subseteq S_3$ with $h(z, B) - h(y, B) \ge \frac{1}{2}(S_1 + P_{\mathrm{wide}}) - N$, where $N \subset B_{\mathrm{sup}}^\star$ (so $|\varphi_*| \ll \rho_{\mathrm{tr}}(B_{\mathrm{sup}}^\circ)$ and $N(\varphi_*) \le 2 N(0) + 2 M_2^\circ(B_{\mathrm{sup}})\varphi_*^2$), $S_1 \subset B_1^\circ$ is a single $S_3$-unit $x_1$-edge with $A_0^\circ(B_1) \le 3 S_1(0)$, $P_{\mathrm{wide}}$ dominates $e_{\mathrm{orig}}(v)$ for all $v$ in a $3 \times 3 \times 3$ block $V_{\mathrm{pos}} \subset S_3$, and with $q_{\mathrm{pos}} := \min_{v \in V_{\mathrm{pos}}} a_2(e_{\mathrm{orig}}(v))$ and $d_{\mathrm{mid}} := \max(N(0), \max_{v \in V_{\mathrm{pos}}} a_0(e_{\mathrm{orig}}(v)))$:
\begin{equation}
  \label{eq:sep14}
  d_{\mathrm{mid}} \;\le\; 10^{-14}\, S_1(0) \qquad \text{and} \qquad \max\big(M_2^\circ(B_1),\; M_2^\circ(B_{\mathrm{sup}})\big) \;\le\; 10^{-14}\, q_{\mathrm{pos}}.
\end{equation}
Setting $\varphi_{\mathrm{split}} := 60\sqrt{d_{\mathrm{mid}}/q_{\mathrm{pos}}}$,~\eqref{eq:sep14} yields an immediate two-zone contradiction: for $|\varphi_*| \le \varphi_{\mathrm{split}}$, quadratic dominance on $B_1$ and Lemma~\ref{lem:quad_sandwich}(2) give $\frac{1}{2} S_1(\varphi_*) \ge 0.49 S_1(0) > N(\varphi_*)$; for $|\varphi_*| > \varphi_{\mathrm{split}}$, if some $c_{k_\rho}^* \neq 0$ then two adjacent $v_1, v_2 \in V_{\mathrm{pos}}$ along $k_\rho$ have disjoint dip annuli ($K_0 = 10^{10} \gg 5\cdot 10^5$), giving $P_{\mathrm{wide}}(\varphi_*) \ge \frac{1}{16} q_{\mathrm{pos}}\varphi_*^2$ by Lemma~\ref{lem:quad_sandwich}(4), while if $(c_1^*, c_2^*, c_3^*) = (0, 0, 0)$ then Lemma~\ref{lem:ratio_ramsey}(2),~\eqref{eq:box8}, and $|\varphi_*| \ll \rho_{\mathrm{tr}}(B_{\mathrm{sup}}^\circ)$ force $|\varphi_*| < \frac{1}{1000}\rho_\Delta(e_{\mathrm{orig}}(v))$, giving $P_{\mathrm{wide}}(\varphi_*) \ge \frac{1}{8} q_{\mathrm{pos}}\varphi_*^2$; in both cases $\frac{1}{2} P_{\mathrm{wide}}(\varphi_*) > N(\varphi_*)$, contradiction.

\emph{Step~3 \textup{(}Case~4: $k_2 = k_0 = 1$, Both Shrinking or Both Growing\textup{)}.} Regularize $x \mapsto c_{\mathrm{quad}}(e_{\mathrm{orig}}(x))$ on $S_2^{\mathrm{int}}$ via Lemma~\ref{lem:lex_ramsey} ($C' = 10$, thinning $[1, 6]$-comparable steps along $k_c$ by $100^{j-1}$ to get factor-$> 16$ growth), pick its extremal corner $c_* := c_{\mathrm{quad}}(e_{\mathrm{orig}}(w_*))$, and drop three slices at each end of $k_c$ to get $S_c^\circ \cong [L_c^\circ]^3$ on which either $c_{\mathrm{quad}} \equiv c_*$ or any $v_1, v_2$ separated by $\ge 2$ steps along $k_c$ obey
\begin{equation}
  \label{eq:hs15}
  \frac{|c_{\mathrm{quad}}(e_{\mathrm{orig}}(v_2)) - c_{\mathrm{quad}}(e_{\mathrm{orig}}(v_1))|}{\min(|c_{\mathrm{quad}}(e_{\mathrm{orig}}(v_1)) - c_*|,\; |c_{\mathrm{quad}}(e_{\mathrm{orig}}(v_2)) - c_*|)} \;>\; 15.
\end{equation}
Apply Lemma~\ref{lem:ratio_ramsey} ($K_0 = 10^{10}$) to $\rho_\Delta(e_{\mathrm{orig}}(x))$ on $S_c^\circ$ to extract $S_3 \cong [L_3]^3$ with sign triple $(c_1^*, c_2^*, c_3^*)$.

\emph{Retained-Edge Pinning Claim:} Let $S' \subseteq S_3$ (either $S' = S_3$ with $c_{\mathrm{off}} = 0$, or rotated $S' \subseteq R_{c_*}(S_{\mathrm{Pass2}})$ with $c_{\mathrm{off}} = c_*$) obey \texttt{(H-Quad)} with $M_2^{\mathrm{cur}} \in [\frac{1}{2}, 2] M_2^{\mathrm{orig}}$, Lemma~\ref{lem:quad_sandwich}(3) covariance on $e_{\mathrm{cur}}(u) = R_{c_{\mathrm{off}}}(e_{\mathrm{orig}}(u))$, and factor-$C_1$ shrinking/growing $h_0^{\mathrm{cur}}$ along $x_1$. Given any $(m + 2)^3$-box $B_{\mathrm{sup}} \subseteq S'$ with core $B_{\mathrm{sup}}^\star = \prod_{j=1}^3\{i_j^{(1)} < \dots < i_j^{(m_{\mathrm{core}})}\}$ ($m_{\mathrm{core}} \ge 25$) and an $x_1$-index $s_0$ separated from $B_{\mathrm{sup}}^\circ$ on the dominant side, define a $6 \times 6 \times 6$ retained block $V_{\mathrm{pos}} \subset S'$ (with $(m + 2)$-slice ambient margins for boxes $B_u$) and incomparable pair $y \not\le z$ as follows:
\begin{itemize}
  \item \emph{Shrink \textup{(}$s_{\mathrm{bot}}(B_{\mathrm{sup}}^\circ) \ge s_0 + 8$\textup{)}:} $V_{\mathrm{pos}} := \{s_0, \dots, s_0 + 5\} \times \{i_2^{(2)}, \dots, i_2^{(7)}\} \times \{i_3^{(2)}, \dots, i_3^{(7)}\}$, $y := (s_0, i_2^{(2)}, i_3^{(2)}) \not\le (i_1^{(1)}, i_2^{(1)}, i_3^{(1)}) =: z \in B_{\mathrm{sup}}^\star$, join $w := (i_1^{(1)}, i_2^{(7)}, i_3^{(7)}) \in B_{\mathrm{sup}}^\star$, $N := h(w) - h(z)$, $P_{\mathrm{wide}} := h(w) - h(y)$.
  \item \emph{Grow \textup{(}$s_{\mathrm{top}}(B_{\mathrm{sup}}^\circ) \le s_0 - 4$\textup{)}:} $V_{\mathrm{pos}} := \{s_0, \dots, s_0 + 5\} \times \{i_2^{(1)}, \dots, i_2^{(6)}\} \times \{i_3^{(1)}, \dots, i_3^{(6)}\}$, $m_0 := (i_1^{(1)}, i_2^{(1)}, i_3^{(1)})$, $y := (i_1^{(1)}, i_2^{(7)}, i_3^{(7)}) \in B_{\mathrm{sup}}^\star$, $z' := (i_1^{(m_{\mathrm{core}})}, i_2^{(6)}, i_3^{(6)}) \in B_{\mathrm{sup}}^\star$, $z := (s_0 + 5, i_2^{(6)}, i_3^{(6)}) > z'$, $N := h(y) - h(m_0)$, $P_{\mathrm{wide}} := h(z) - h(m_0)$.
\end{itemize}
Choose four separated vertices $V_4 = \{v_0, v_0 + 2 e_1, v_0 + 2 e_2, v_0 + 2 e_3\} \subset V_{\mathrm{pos}}$ (in the ordered $6 \times 6 \times 6$ local coordinates of $V_{\mathrm{pos}}$, with $v_0$ at local index $(2, 2, 2)$ so every $v \in V_4$ has both ordered-list neighbors inside $V_{\mathrm{pos}}$ along every axis). Then every witness $\psi_* \in \mK_K$ of $E(y, A) \not\subseteq E(z, B)$ obeys $\psi_* \neq 0$, $|\psi_*| \ll \rho_{\mathrm{tr}}^{\mathrm{cur}}(B_{\mathrm{sup}}^\circ)$, and for all $v \in V_4$:
\begin{equation}
  \label{eq:pin4}
  |\psi_*| \;<\; 10^{-6}\rho_\Delta^{\mathrm{cur}}(e_{\mathrm{cur}}(v)) \qquad \text{and} \qquad \big|(c_{\mathrm{quad}}(e_{\mathrm{orig}}(v)) - c_{\mathrm{off}}) - \psi_*\big| \;<\; 10^{-4}|\psi_*|.
\end{equation}
\emph{Proof of~\eqref{eq:pin4}:} For each $u \in V_{\mathrm{pos}}$, write the retained $S'$-unit edge $E(u) = e_{\mathrm{orig}}(u) + E_{\mathrm{tail}}$ inside its box $B_u$: when $c_{\mathrm{off}} = 0$, the hereditary $C_1^{-1}$-decay of $\alpha_2$ directly yields $a_2(E_{\mathrm{tail}}) \le 2 C_1^{-1} a_2(e_{\mathrm{orig}}(u))$ and hence $a_2(E(u)) = (1 \pm 10^{-5}) a_2(e_{\mathrm{orig}}(u))$; when $c_{\mathrm{off}} = c_*$ (invoked only after Pass~1 establishes $|c_*| \ll \rho_{\mathrm{tr}}(B^\circ)$ and~\eqref{eq:inv2}), the rotation-invariance bound~\eqref{eq:inv2} on $E_{\mathrm{tail}}$ likewise yields $a_2^{\mathrm{cur}}(E(u)) = (1 \pm 10^{-5}) a_2^{\mathrm{cur}}(e_{\mathrm{cur}}(u))$. Thus quadratic dominance on $B_u$ gives Lemma~\ref{lem:quad_sandwich}(3) and small-angle baseline for $E(u)$ itself, while $\ge 3$-slice separation gives $N(0) < 10^{-23} a_0^{\mathrm{cur}}(E(u))$ and $M_2^{\mathrm{cur}}(B_{\mathrm{sup}}^\circ) < 10^{-21} a_2^{\mathrm{cur}}(E(u))$. The small-angle baseline on $E(u)$ forces $|\psi_*| > \frac{1}{100}\sqrt{a_0^{\mathrm{cur}}(E(u))/a_2^{\mathrm{cur}}(E(u))} > 0$, whence $N(\psi_*) < 10^{-18} a_2^{\mathrm{cur}}(E(u))\psi_*^2$. If $(c_1^*, c_2^*, c_3^*) = (0, 0, 0)$, Lemma~\ref{lem:ratio_ramsey}(2) and $|\psi_*| \ll \rho_{\mathrm{tr}}^{\mathrm{cur}}(B_{\mathrm{sup}}^\circ)$ force $|\psi_*| \ll \rho_\Delta^{\mathrm{cur}}(e_{\mathrm{cur}}(v))$; if some $c_{k_\rho}^* \neq 0$, applying Lemma~\ref{lem:quad_sandwich}(4)'s outer quartic zone to the decreasing-$\rho_\Delta$ ordered-list neighbor $v_{\mathrm{low}} \in V_{\mathrm{pos}}$ along $k_\rho$ forces $|\psi_*| < 500\rho_\Delta^{\mathrm{cur}}(e_{\mathrm{cur}}(v_{\mathrm{low}})) < 10^{-6}\rho_\Delta^{\mathrm{cur}}(e_{\mathrm{cur}}(v))$. Finally, Lemma~\ref{lem:quad_sandwich}(3b) on $e_{\mathrm{cur}}(v) \subseteq E(v)$ yields $\frac{1}{2} a_2^{\mathrm{cur}}(e_{\mathrm{cur}}(v))(\psi_* - (c_{\mathrm{quad}}(e_{\mathrm{orig}}(v)) - c_{\mathrm{off}}))^2 < 2\cdot 10^{-18} a_2^{\mathrm{cur}}(e_{\mathrm{cur}}(v))\psi_*^2$, proving~\eqref{eq:pin4}.

\emph{Pass~1 and Pass~2.} Set $S_{\mathrm{Pass2}} := [2m + 31, L_3 - 2m - 30]^3 \cong [L_{\mathrm{P2}}]^3 \subset S_3$. Applying~\eqref{eq:pin4} with $c_{\mathrm{off}} = 0$ to every $(m + 2)^3$-box $B_{\mathrm{sup}} \subseteq S_{\mathrm{Pass2}}$ and comparing two $v \in V_4$ separated by $2$ steps along $k_c$ against~\eqref{eq:hs15} forces $|c_* - \psi_*| < 10^{-3}|\psi_*|$, locking $|c_*| \ll \rho_{\mathrm{tr}}(B_{\mathrm{sup}}^\circ)$ on every box $B_{\mathrm{sup}} \subseteq S_{\mathrm{Pass2}}$. If $(c_1^*, c_2^*, c_3^*) = (0, 0, 0)$, then $|c_*| \ll \rho_{\mathrm{tr}}(B_{\mathrm{sup}}^\circ)$,~\eqref{eq:box8}, and Lemma~\ref{lem:ratio_ramsey}(2) directly yield $|c_*| \ll \rho_\Delta(e_{\mathrm{orig}}(u))$ uniformly on $S_{\mathrm{Pass2}}$; if instead some $c_j^* \neq 0$, applying~\eqref{eq:pin4} once at the single $\rho_\Delta$-minimal corner box $B_{\mathrm{corner}} \subset S_3$ (whose explicit coordinates for all nonzero sign triples $(c_1^*, c_2^*, c_3^*)$ are recorded in Appendix~\ref{app:hquad}) gives $\rho_\Delta(e_{\mathrm{orig}}(u)) > K_0^{10}\rho_\Delta(e_{\mathrm{orig}}(v)) = 10^{100}\rho_\Delta(e_{\mathrm{orig}}(v))$ for every $u \in S_{\mathrm{Pass2}}$, locking $|c_*| < 10^{-6}\rho_\Delta(e_{\mathrm{orig}}(u))$ uniformly on $S_{\mathrm{Pass2}}$.

Now apply the pure Euclidean rotation $R_{c_*}$ to $S_{\mathrm{Pass2}}$. For every product box $B \subseteq S_{\mathrm{Pass2}}$, $|c_*| \ll \rho_{\mathrm{tr}}(B^\circ)$ implies $a_4^\circ(B) c_*^2 \ll M_2^\circ(B)$ and $c_* \in \mK_K$:
\begin{itemize}
  \item \emph{Invariance of \texttt{(H-Quad)}:} By Taylor's theorem at $\varphi = 0, \pi$, $A_0^{\mathrm{rot}}(B^\circ) \lesssim A_0^\circ(B) + M_2^\circ(B) c_*^2$ and $a_4^{\mathrm{rot}}(B^\circ) \lesssim a_4^\circ(B) + M_2^\circ(B) c_*^2$, so $A_0^{\mathrm{rot}}(B^\circ) a_4^{\mathrm{rot}}(B^\circ) \ll M_2^\circ(B)^2$ (including when $a_4^\circ(B) = 0$). Moreover, $\rho_{\mathrm{tr}}^{\mathrm{rot}}(B^\circ) \gtrsim \min(\rho_{\mathrm{tr}}(B^\circ), |c_*|^{-1})$, so rotated witnesses $\psi_* = \varphi_* - c_*$ obey $|\psi_*| \ll \rho_{\mathrm{tr}}^{\mathrm{rot}}(B^\circ)$.
  \item \emph{Invariance of box curvature:} For any edge $e = (E_1 \to E_2)$ sandwiched between $E(z_{\min}(B^\circ), B)$ and $E(z_{\max}(B^\circ), B)$ (including any tail edge $E_{\mathrm{tail}}$ across dropped slices), additivity and Lemma~\ref{lem:exactQ}(3) give $a_2(e) < \frac{1}{4} M_2^\circ(B)$, while
  \begin{equation}
    \label{eq:inv2}
    |f_e''(c_*) - f_e''(0)| \;\le\; |f_e'''(0)||c_*| + 200\Delta_e c_*^2 \;\ll\; M_2^\circ(B)
  \end{equation}
  (directly from $c_* \in \mK_K$ if $\Delta_e \le 200 M_2^\circ(B)$, and via $a_4^\circ(B) \ge a_4(e) \ge \frac{1}{21}\Delta_e$ from~\eqref{eq:scale1} plus $|c_*| \ll \rho_{\mathrm{tr}}(B^\circ)$ if $\Delta_e > 200 M_2^\circ(B)$). Hence $M_2^{\mathrm{rot}}(B^\circ) \in [\frac{1}{2}, 2] M_2^\circ(B)$.
  \item \emph{Line-wise covariance:} By $|c_*| < 10^{-6}\rho_\Delta(e_{\mathrm{orig}}(u))$ and Lemma~\ref{lem:quad_sandwich}(3c), $c_{\mathrm{quad}}(R_{c_*}(e_{\mathrm{orig}}(u))) = c_{\mathrm{quad}}(e_{\mathrm{orig}}(u)) - c_*$ identically on $S_{\mathrm{Pass2}}$.
\end{itemize}
Re-extract $h_0^{\mathrm{rot}}$ on $R_{c_*}(S_{\mathrm{Pass2}})$ via Lemma~\ref{lem:lex_ramsey} ($C' = 10^8$, thinning comparable steps) to get $S_{\mathrm{rot}} \cong [L_{\mathrm{fin}}]^3$ with top axis $k_0'$. If $k_0' \neq 1$, or $k_0' = 1$ with direction opposite to $\alpha_2$, Step~2 rules out $S_{\mathrm{rot}}$ immediately. Otherwise $k_0' = 1$ with the same direction as $\alpha_2$, and one application of~\eqref{eq:pin4} on $S_{\mathrm{rot}}$ ($c_{\mathrm{off}} = c_*$) yields $\psi_* \neq 0$ with $|(c_{\mathrm{quad}}(e_{\mathrm{orig}}(v)) - c_*) - \psi_*| < 10^{-4}|\psi_*|$ for all $v \in V_4$, directly contradicting either $c_{\mathrm{quad}} \equiv c_*$ or~\eqref{eq:hs15}.
\end{proof}

\begin{lemma}[Contiguous 7-Vertex Antipodal-Witness Lemma]
\label{lem:7vertex}
Fix $m_{\mathrm{core}} \ge 25$ and set $M_{\mathrm{antip}}(m_{\mathrm{core}}) := R_{\mathrm{Prod}}^{(3)}(R_{\mathrm{Prod}}^{(3)}(\max(5, m_{\mathrm{core}} + 2); 2); 8)$. Let $H \cong [M']^3$ \textup{(}$M' \ge M_{\mathrm{antip}}(m_{\mathrm{core}})$\textup{)} be a two-slice grid normalized at $E(z_{\max}(H), B) = B^2_K$ with Slice~$B$ in Case~I at scale $\tilde{\eta} \in \mK_K$ and top Slice-$A$ ceiling $F := E(z_{\max}(H), A) \subseteq B^2_K$ having scale $\tilde{\Lambda}_{\mathrm{top}} \gg \tilde{\eta}$ and two distinct zeros $Z(F) = \{p_1, p_2\} \subset S^1_{\R}$ of $P_{\mathrm{top}}^*$. Then either a contradiction ensues, or \textup{(}swapping $p_1 \leftrightarrow p_2$ if needed\textup{)} there exists a contiguous interior sub-box $H^\star \cong [m_{\mathrm{core}}]^3 \subseteq H$ such that for every $y \le z_{\max}(H^\star)$ and every $z \ge z' \in H^\star$, $E(y, A) \not\subseteq E(z, B)$ has no witness near $p_2$ \textup{(}all witnesses satisfy $\st(u_*) = p_1$\textup{)}.
\end{lemma}

\begin{proof}
Color every $2^3$-box in $\binom{H}{2}^3$ by $\chi \in \{1, 2\}^3$ ($8$ colors), recording whether the $j$-th crossed-facet pair witnesses near $p_1$ or $p_2$, extracting monochromatic $H_1$ with WLOG $\chi_1 = \chi_2 = 1$. If $\chi_3 = 1$ also, run a 2-color 3D Product Ramsey on $\binom{H_1}{2}^3$ coloring each box $[a_1, b_1]\times[a_2, b_2]\times[a_3, b_3]$ \emph{antipodal-witnessing} if its main diagonal $E(b, A) \not\subseteq E(a, B)$ witnesses near $p_2$, else \emph{antipodal-free}, extracting monochromatic $H_2 = T_1 \times T_2 \times T_3 \cong [\max(5, m_{\mathrm{core}} + 2)]^3$. If $H_2$ is antipodal-free, set $a_j := \min(T_j), b_j := \max(T_j)$ and $H^\star := \prod_{j=1}^3\{a_j + 1, \dots, a_j + m_{\mathrm{core}}\}$: for all $y \le z_{\max}(H^\star)$, $z \ge z' \in H^\star$, and $u$ near $p_2$, monotonicity through the outer antipodal-free box gives $h_{E(y, A)}(u) \le h_{E(b, A)}(u) \le h_{E(a, B)}(u) \le h_{E(z, B)}(u)$, ruling out witnesses near $p_2$.

In the remaining case ($\chi_1 = \chi_2 = 1, \chi_3 = 2$ on $H_1$, or antipodal-witnessing on $H_2$), apply a standard $M \in \SO^+(2,1)(\R)$ mapping $p_1 \mapsto (0, +1)$ ($\varphi = 0$) and $p_2 \mapsto (0, -1)$ ($\varphi = \pi$). Since $P_{\mathrm{top}}^*(\pm 1) > 0$, Lemma~\ref{lem:exactQ}(1) gives $1 - h_F(\pm 1, 0) \ge c_0 \tilde{\Lambda}_{\mathrm{top}}$ for standard $c_0 > 0$. Restrict to the interior slice $S = \{2, 3, 4\}^2 \times \{2\}$ (renamed $[3]^2$, writing $A(x) := E(x, 2, A)$, $B(x) := E(x, 2, B)$, $h_x := h_{B(x)}$). Every $x = (x_1, x_2) \in [3]^2$ (corresponding to $(x_1 + 1, x_2 + 1, 2) \in S$) lies above a crossed-facet pair in $H_1$ witnessing near $(0, +1)$ (so $h_{A(x)}(\theta_1) > h_{E(z_1, B)}(\theta_1) \ge 1 - \tilde{\eta}$ for some $\theta_1 \in \mK_K$) and either a $\chi_3 = 2$ crossed-facet pair or an antipodal-witnessing diagonal box $[1, x_1 + 1] \times [1, x_2 + 1] \times [1, 2]$ in $H_2$ witnessing near $(0, -1)$ (so $h_{A(x)}(\pi + \theta_3') > h_{E(z_2, B)}(\pi + \theta_3') \ge 1 - \tilde{\eta}$ for some $\theta_3' \in \mK_K$).

From $A(x) \subseteq F$, we get $w_A(1, 0) + |c_{A, x}| \le 1 - c_0\tilde{\Lambda}_{\mathrm{top}}$, so $\Delta := 1 - \Sigma_{A, xx} \ge c_0\tilde{\Lambda}_{\mathrm{top}} + |c_{A, x}|$. Since $A(x) \subseteq B^2_K$ ($I_2 - \Sigma_A \succeq 0$), combining $h_A(\theta_1) + h_A(\pi + \theta_3') \ge 2 - 2\tilde{\eta}$ with $w_A(\varphi) \le 1 - \frac{1}{2}(1 - \Sigma_{A, yy})\cos^2\varphi - \frac{1}{2}\Delta\sin^2\varphi + |\Sigma_{A, xy}||\sin\varphi|$ yields $1 - \Sigma_{A, yy}, |c_{A, y}|, |\Sigma_{A, xy}| = o(\Delta)$ and $\det\Sigma_A \le 1 - \Delta$. Hence on all $|\varphi| \le \frac{1}{4}$, $w_A(\varphi)^2 = 1 - \Delta\sin^2\varphi - o(\Delta) > \frac{1}{2}$ and $\det\Sigma_A - w_A(\varphi)^4 \le -\frac{7}{8}\Delta + o(\Delta)$, giving $h_{A(x)}''(\varphi) \le -\frac{5}{8}\Delta + o(\Delta) \le -\frac{c_0}{2}\tilde{\Lambda}_{\mathrm{top}}$. Since $|h_x''| \le 10\tilde{\eta} \ll \tilde{\Lambda}_{\mathrm{top}}$, $g_x := h_x - h_{A(x)} \ge 0$ satisfies $g_x'' \ge 2 L := \frac{c_0}{4}\tilde{\Lambda}_{\mathrm{top}}$ on $[-\frac{1}{4}, \frac{1}{4}]$, yielding a unique minimizer $\theta_x \in \mK_K$ with $g_x(\varphi) \ge g_x(\theta_x) + L(\varphi - \theta_x)^2$.

With $\varepsilon := \frac{100\tilde{\eta}}{L} \in \mK_K$, Lemma~\ref{lem:deriv_val} immediately yields three inequalities:
\begin{itemize}
  \item \emph{(P1) Inclusion proximity} ($x \le u$): $L(\theta_x - \theta_u)^2 \le (h_u(\theta_x) - h_x(\theta_x)) + g_x(\theta_x)$.
  \item \emph{(P2) Meet lock \textup{(M)} and join lock \textup{(T)}} ($y \not\le z$, meet $m = y \wedge z$, upper bound $u \ge y, z$): $g_y(\theta_y) + (h_z - h_m)(\theta_y) < (1 + 3\varepsilon)(h_y - h_m)(\theta_y)$ and $(h_u - h_y)(\theta_u) < (1 + O(\sqrt{\varepsilon}))(h_u - h_z)(\theta_u)$.
  \item \emph{(P3) Transfer \textup{(Tr)}}: if $L(\theta_1 - \theta_2)^2 \le C M$, then $|F(\theta_2) - F(\theta_1)| \le \sqrt{C\varepsilon}(F(\theta_1) + M)$ for any $F = h_{w_2} - h_{w_1} \ge 0$.
\end{itemize}
Take the seven vertices $a=(1,2), b=(2,1), c=(1,3), d=(2,2), e=(3,1), q=(3,2), r=(2,3)$ of $[3]^2$, and set $D_1 := h_d(\theta_d) - h_a(\theta_d)$, $D_2 := h_q(\theta_q) - h_a(\theta_q)$, $D_2' := h_r(\theta_r) - h_b(\theta_r)$ (each strictly positive: e.g., $D_1 = 0$ implies $(h_d - h_b)(\theta_d) = 0$ by (T) at $d$, forcing $L s^2 < (h_d - h_b)(\theta_d + s) \le 5\tilde{\eta} s^2$, impossible).
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \emph{Angle lock ($L(\theta_e - \theta_d)^2 \le 18 D_2$):} (T) at $d$ ($a \parallel b$) gives $(h_d - h_b)(\theta_d) = (1 + o(1)) D_1$. (M) on $d \not\le e$ (meet $b$) gives $g_d(\theta_d) < (2 + o(1)) D_1$; since $a \le d \le q$, (P1) gives $L(\theta_d - \theta_q)^2 \le 4(h_q - h_a)(\theta_d)$, so (Tr) on $F_q := h_q - h_a$ gives $F_q(\theta_d) = (1 + o(1)) D_2$ and $L(\theta_d - \theta_q)^2 \le 5 D_2$. Hence $(h_q - h_b)(\theta_d) = (1 + o(1)) D_2$ and by (Tr) $(h_q - h_b)(\theta_q) = (1 + o(1)) D_2$. (M) on $e \not\le d$ (meet $b$) gives $g_e(\theta_e) < 2(h_e - h_b)(\theta_e)$, so (P1) on $e \le q$ and (Tr) on $h_q - h_b$ give $L(\theta_e - \theta_q)^2 \le 4 D_2$; the triangle inequality yields $L(\theta_e - \theta_d)^2 \le 18 D_2$.
  \item \emph{Scale separation ($D_1 = o(D_2)$):} (T) at $q$ ($a \parallel e$) gives $(h_q - h_e)(\theta_q) = (1 + o(1)) D_2$; subtracting from $(h_q - h_b)(\theta_q) = (1 + o(1)) D_2$ gives $(h_e - h_b)(\theta_q) = o(D_2)$, hence $(h_e - h_b)(\theta_e) = o(D_2)$ by (Tr). By (M) on $e \not\le d$, $(h_d - h_b)(\theta_e) < 2(h_e - h_b)(\theta_e) = o(D_2)$, so $D_1 = (1 + o(1))(h_d - h_b)(\theta_d) = o(D_2)$ by (Tr).
  \item \emph{Forced angle separation ($|\theta_c - \theta_d| \ge \frac{1}{20}\sqrt{D_2/\tilde{\eta}}$):} Set $F_c := h_c - h_a \ge 0$. At $\theta_d$, $F_q(\theta_d) = (1 + o(1)) D_2$ while (M) on $d \not\le c$ (meet $a$) gives $F_c(\theta_d) < 2 D_1 = o(D_2)$. At $\theta_c$, (M) on $c \not\le q$ (meet $a$) gives $F_q(\theta_c) < 2 F_c(\theta_c)$. Either $F_c(\theta_c) \le \frac{1}{4} D_2$ (so $F_q$ drops by $\ge \frac{1}{3} D_2$ between $\theta_d$ and $\theta_c$) or $F_c(\theta_c) > \frac{1}{4} D_2$ (so $F_c$ rises from $o(D_2)$ to $> \frac{1}{4} D_2$); in both cases, Lemma~\ref{lem:deriv_val} ($|F'| \le \sqrt{20\tilde{\eta} F}$, $|F''| \le 10\tilde{\eta}$) forces $|\theta_c - \theta_d| \ge \frac{1}{20}\sqrt{D_2/\tilde{\eta}}$.
\end{enumerate}
By $x_1 \leftrightarrow x_2$ symmetry (swapping $a \leftrightarrow b, c \leftrightarrow e, q \leftrightarrow r, D_2 \leftrightarrow D_2'$), the reflected angle lock gives $|\theta_c - \theta_d| \le \sqrt{18 D_2'/L}$, whence $D_2 \le \frac{7200\tilde{\eta}}{L} D_2' \ll D_2'$, and symmetrically $D_2' \ll D_2$, contradiction.
\end{proof}

\subsection{Universal Boost-Scale Floor and Master Two-Slice Obstruction Theorem}
\label{sec:wall1_master}

\begin{lemma}[Universal Boost-Scale Floor]
\label{lem:boost_floor}
Let $B^\circ$ be a two-slice box top-normalized at $E(z_{\max}(B^\circ), B) = B^2_K$ with Slice~$B$ in Case~I at scale $\tilde{\eta} \in \mK_K$ and top Slice-$A$ ceiling $F_B := E(z_{\max}(B^\circ), A) \subseteq B^2_K$ having scale $\Lambda(F_B) \gg \tilde{\eta}$. Suppose $a_4^\circ(B) > 0$ and $B^\circ$ is boosted by $g_\rho \in \SO^+(2,1)(K)$ with $\rho \in \mK_K$ satisfying $\rho^{-2} A_0^\circ(B),\, M_2^\circ(B) \le \Lambda_B = \rho^2 a_4^\circ(B) \lesssim \tilde{\eta}$ \textup{(}in particular, either $\rho = \rho_{\mathrm{tr}}(B^\circ) = \sqrt{M_2^\circ(B)/a_4^\circ(B)}$ with $\Lambda_B = M_2^\circ(B)$, or $\rho = (A_0^\circ(B)/a_4^\circ(B))^{1/4}$ with $\Lambda_B = \sqrt{A_0^\circ(B) a_4^\circ(B)}$\textup{)}. Then the boosted ceiling $\widetilde{F}_B := g_\rho(F_B) \subseteq B^2_K$ satisfies $\Lambda(\widetilde{F}_B) \gg \Lambda_B$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:exactQ}(4), $\gamma_\rho(F_B) \le \frac{1}{4}\rho^{-2} A_0(F_B) + 1 + \frac{1}{4}\rho^2 A_4(F_B)$ with $A_4(F_B) \le 4$ and $\rho \in \mK_K$. If $\rho^{-2} A_0(F_B) \ge 1$, then $\gamma_\rho(F_B) \le \frac{9}{4}\rho^{-2} A_0(F_B)$, so $A_0(\widetilde{F}_B) = \rho^{-2} A_0(F_B)/\gamma_\rho(F_B) \ge \frac{4}{9} \gg \Lambda_B$. Otherwise $\rho^{-2} A_0(F_B) < 1$, giving $\gamma_\rho(F_B) \le 2$. By Lemma~\ref{lem:exactQ}(3), $\max(A_0(F_B), A_2^+(F_B), A_4(F_B)) \gtrsim \Lambda(F_B) \gg \tilde{\eta} \gtrsim \Lambda_B$. Checking all three possibilities: if $A_0(F_B) \gtrsim \Lambda(F_B)$ then $A_0(\widetilde{F}_B) \ge \frac{1}{2}\rho^{-2} A_0(F_B) \gg \Lambda(F_B) \gg \Lambda_B$; if $A_2^+(F_B) \gtrsim \Lambda(F_B)$ then $A_2^+(\widetilde{F}_B) \ge \frac{1}{2} A_2^+(F_B) \gtrsim \Lambda(F_B) \gg \Lambda_B$; if $A_4(F_B) \gtrsim \Lambda(F_B)$ then, since $d_H(E(z, B), B^2_K) \le \tilde{\eta}$ and $D_E \le 2$ yield $a_4^\circ(B) \le 5\tilde{\eta} \ll \Lambda(F_B)$, we obtain $A_4(\widetilde{F}_B) \ge \frac{1}{2}\rho^2 A_4(F_B) \gtrsim \frac{\Lambda(F_B)}{a_4^\circ(B)}\,\rho^2 a_4^\circ(B) = \frac{\Lambda(F_B)}{a_4^\circ(B)}\,\Lambda_B \gg \Lambda_B$ unconditionally. In every case, $\Lambda(\widetilde{F}_B) \gg \Lambda_B$.
\end{proof}

\begin{theorem}[Master Two-Slice Obstruction Theorem]
\label{thm:wall1}
There exists a finite integer $M_{\mathrm{2s}} \in \N$ such that no non-Archimedean real closed field $K$ admits a Minimal Two-Slice Configuration $H \cong [M_{\mathrm{2s}}]^3 \times \{A, B\}$ \textup{(}Definition~\ref{def:wall1}\textup{)}.
\end{theorem}

\begin{proof}
Fix the pre-budgeted standard integers $m_{\mathrm{core}} := \max(25, M_{\mathrm{sym}})$, $M_s := M_{\mathrm{antip}}(m_{\mathrm{core}})$, $m_{\mathrm{A}}(m_{\mathrm{box}}) := \max(R_{\mathrm{lex}}^{(3)}(2 m_{\mathrm{box}} + 2, 10) + 2, M_{\mathrm{sym}})$, $M_{\mathrm{rot}} := R_{\mathrm{3\text{-}col}}^{(3)}(\max(m_{\mathrm{A}}(M_s), M_{\mathrm{HQ}}(M_s));\, M_s + 2)$, $M_{\mathrm{huge}} := M_{\mathrm{antip}}(M_{\mathrm{rot}})$, $M_{\mathrm{S1}}^{\mathrm{inner}} := R_{\mathrm{3\text{-}col}}^{(3)}(R_{\mathrm{3\text{-}col}}^{(3)}(\max(M_{\mathrm{HQ}}(M_s), M_{\mathrm{HQ}}(M_{\mathrm{huge}}), M_{\mathrm{huge}} + 2);\, M_{\mathrm{huge}} + 2);\, M_s + 2)$, and $M_{\mathrm{S1}} := R_{\mathrm{2\text{-}col}}^{(3)}(R_{\mathrm{2\text{-}col}}^{(3)}(M_{\mathrm{S1}}^{\mathrm{inner}};\, M_{\mathrm{huge}} + 2);\, M_s + 2)$.

\medskip\noindent\textbf{Stage~1 (Balanced-Box Extraction Theorem).}
For any request function $L_{\mathrm{req}} : \N \times \{M_s, M_{\mathrm{huge}}\} \to \N$, we claim there exist finite integers $M_{\mathrm{W1}}(L_{\mathrm{req}}), C_{\max}(L_{\mathrm{req}}) \in \N$ such that every two-slice grid $H \cong [M_{\mathrm{W1}}]^3 \times \{A, B\}$ over any non-Archimedean real closed field $K$---top-normalized at $E(z_{\max}(H), B) = B^2_K$ with Slice~$B$ Case~I at scale $\tilde{\eta} \in \mK_K$, ceiling $F := E(z_{\max}(H), A)$ having $\Lambda(F) \gg \tilde{\eta}$, and all witnesses of $(y, A) \not\subseteq (z, B)$ in $\mK_K$---yields $C_0 \in [100, C_{\max}]$, $m_1 \in \{M_s, M_{\mathrm{huge}}\}$, and a subgrid $S_0 \cong [L_{\mathrm{req}}(C_0, m_1)]^3$ on which every $(m_1 + 2)^3$-box $B \subseteq S_0$ is \emph{$C_0$-balanced}:
\begin{equation}
  \label{eq:good_box}
  M_2^\circ(B) \;\le\; C_0\Big(A_0^\circ(B) + \sqrt{a_4^\circ(B)\, A_0^\circ(B)}\Big).
\end{equation}

\emph{Proof of Stage~1.} Suppose no finite $(M_{\mathrm{W1}}, C_{\max})$ works. For each integer $n \ge 100$, set $L_n := \max(M_{\mathrm{S1}}, L_{\mathrm{req}}(n, M_s), L_{\mathrm{req}}(n, M_{\mathrm{huge}}))$ and take a counterexample $H^{(n)}$ of side $R_{3\text{-col}}^{(3)}(R_{3\text{-col}}^{(3)}(L_n;\, M_{\mathrm{huge}} + 2);\, M_s + 2)$ over a non-Archimedean real closed field $K_n$. Three-color every box $B$ of size $M_s + 2$ (and then $M_{\mathrm{huge}} + 2$) into: \emph{balanced($n$)} if~\eqref{eq:good_box} holds with $C_0 = n$; \emph{type-0($n$)} if~\eqref{eq:good_box} fails with $C_0 = n$ and $a_4^\circ(B) \le M_2^\circ(B)$; or \emph{type-1($n$)} if~\eqref{eq:good_box} fails with $C_0 = n$ and $a_4^\circ(B) > M_2^\circ(B)$. Since no $L_n$-subgrid is monochromatic balanced($n$) at either size, Ramsey extracts $S^{(n)} \cong [M_{\mathrm{S1}}]^3$ monochromatic in $\{\text{type-0}(n), \text{type-1}(n)\}$ at both sizes. Passing to the ultraproduct $K^* := \prod_n K_n/\mathcal{U}$ yields one grid $S_0 \cong [M_{\mathrm{S1}}]^3$ over $K^*$ on which every box of size $M_s$ or $M_{\mathrm{huge}}$ is strictly quadratic-dominated ($M_2^\circ(B) \gg A_0^\circ(B) + \sqrt{a_4^\circ(B) A_0^\circ(B)}$) and monochromatic in $\{\text{type-0}, \text{type-1}\}$ at each size.

\begin{itemize}
  \item If either size $M_s$ or $M_{\mathrm{huge}}$ is type-0 ($a_4^\circ(B) \le M_2^\circ(B)$), then all witnesses $w_* \in \mK_{K^*}$ satisfy $a_4^\circ(B) w_*^4 \ll M_2^\circ(B) w_*^2$, so \texttt{(H-Quad)} holds on $S_0$, contradicting Theorem~\ref{thm:hquad}.
  \item Otherwise both sizes are type-1 ($a_4^\circ(B) > M_2^\circ(B)$). Run two 2-color Product Ramsey passes on $S_0$ separating \emph{finite-scale} ($\rho_{\mathrm{tr}}(B^\circ) \notin \mK_{K^*}$) from \emph{infinitesimal-scale} ($\rho_{\mathrm{tr}}(B^\circ) \in \mK_{K^*}$). If either size is finite-scale, then $|w_*| \ll \rho_{\mathrm{tr}}(B^\circ)$ holds immediately, giving \texttt{(H-Quad)} and contradicting Theorem~\ref{thm:hquad}. Otherwise we extract $S_1' \cong [M_{\mathrm{S1}}^{\mathrm{inner}}]^3$ that is infinitesimal-scale at both sizes.
  \item On every box $B^\circ \subseteq S_1'$, boosting by $g_{\rho_{\mathrm{tr}}(B^\circ)} \circ T_{\mathrm{np}}$ keeps Slice~$B$ in Case~I at scale $M_2^\circ(B)$ while Lemma~\ref{lem:boost_floor} guarantees $\tilde{\Lambda}_{\mathrm{top}}(B^\circ) \gg M_2^\circ(B)$, so $P_{\mathrm{top}}^*(B)$ has zero set $Z(B)$ of size $1$ or $2$ (if $Z(B) = \emptyset$, immediate contradiction). Applying Lemma~\ref{lem:7vertex} whenever $|Z(B)| = 2$ yields a contiguous $B^\star \subseteq B^\circ$ (side $m_{\mathrm{core}}$ for $B'$, side $M_{\mathrm{rot}}$ for $B_0$) locking all witnesses to a single point $p_1(B) \in \{\text{north } (0, +1),\; \text{south } (0, -1),\; \text{finite } u(\tilde{w}_0)\}$. Coloring size-$M_s$ boxes $B'$ and then size-$M_{\mathrm{huge}}$ boxes $B_0$ by $p_1$ extracts $S_3 \subseteq S_1'$ of side $\ge \max(M_{\mathrm{HQ}}(M_s), M_{\mathrm{HQ}}(M_{\mathrm{huge}}), M_{\mathrm{huge}} + 2)$. All nine pairs $(p_1(B_0), p_1(B'))$ are ruled out:
  \begin{enumerate}[label=(\alph*)]
    \item \emph{If $p_1(B') = (0, +1)$ or $p_1(B_0) = (0, +1)$ \textup{(}5 pairs\textup{)}:} By~\eqref{eq:fpush}, every witness obeys $|w_*| \ll \rho_{\mathrm{tr}}(B^\circ)$, giving \texttt{(H-Quad)} on $S_3$ and contradicting Theorem~\ref{thm:hquad}.
    \item \emph{Auxiliary Type-A($k$) Refutation \textup{(}any $m_{\mathrm{box}} \in \{M_s, M_{\mathrm{huge}}\}$ and $k \in \N$\textup{)}:} Suppose on a rotated boosted grid $G_{\mathrm{rot}}$ of side $m_{\mathrm{A}}(m_{\mathrm{box}})$ with witnesses in $\mK_{K^*}$, every $(m_{\mathrm{box}} + 2)^3$ sub-box $B'$ satisfies $A_0^{\mathrm{rot}}(B'^\circ) \ge \frac{1}{k}\max(M_2^{\mathrm{rot}}(B'^\circ), a_4^{\mathrm{rot}}(B'^\circ))$. Regularize $h_0^{\mathrm{rot}}$ (non-constant by Lemma~\ref{lem:sym2}(2)) via Lemma~\ref{lem:lex_ramsey} ($C' = 10$, relabel top axis $x_1$, steps $d_t > 0$):
    \begin{itemize}
      \item comparable $d_t \in [\Delta, 6\Delta]$ is contradicted at $y = (2, 3, 2) \not\le (20, 2, 2) = z$ via join $(20, 3, 2)$ (with $P := h(20, 3, 2) - h(y)$ obeying $P(0) \ge 18\Delta$ and $N := h(20, 3, 2) - h(z)$ inside one $x_1$-slice obeying $N(0) < 6\Delta$, so Type-A($k$) with finite $k m_{\mathrm{box}}$ and $w_{\mathrm{rot}, *} \in \mK_{K^*}$ give $P(w_{\mathrm{rot}, *}) = P(0)(1 + o(1)) > 17\Delta > 7\Delta > N(w_{\mathrm{rot}, *})$);
      \item shrinking $d_t$ is contradicted at $y = (2, 3, 3) \not\le (4, 2, 2) = z$ via join $(4, 3, 3)$ (applying Lemma~\ref{lem:deriv_val} to $P := h(4,3,3) - h(y)$ inside the Type-A box $B_y$ with bottom interior corner $y$ gives $P(w_{\mathrm{rot}, *}) = P(0)(1 + o(1))$, while on $N := h(4,3,3) - h(z)$ inside $B_N$ at interior slice $x_1 = 4$, $N(0) < d_4 \le \frac{1}{100} P(0)$ and $A_0^{\mathrm{rot}}(B_N^\circ) < \frac{1}{20} P(0)$ give $N(w_{\mathrm{rot}, *}) = N(0) + o(P(0)) < \frac{1}{30} P(0)$);
      \item growing $d_t$ is contradicted symmetrically at $y = (m_{\mathrm{box}} + 2, m_{\mathrm{box}} + 2, m_{\mathrm{box}} + 2) \not\le (2 m_{\mathrm{box}} + 1, m_{\mathrm{box}} + 1, m_{\mathrm{box}} + 1) = z$ via meet $(m_{\mathrm{box}} + 2, m_{\mathrm{box}} + 1, m_{\mathrm{box}} + 1)$ (using Type-A box $B_P$ on $x_1 \in [m_{\mathrm{box}} + 2, 2 m_{\mathrm{box}} + 1]$ with top interior corner $z$ and $B_N$ on $x_1 \in [3, m_{\mathrm{box}} + 2]$ with top interior slice $m_{\mathrm{box}} + 2$).
    \end{itemize}
    \item \emph{If $p_1(B_0) = u(\tilde{w}_0)$ \textup{(}finite $\tilde{w}_0 \neq 0$, 2 pairs\textup{)}:} On one huge box $B_0 \subseteq S_3$ in its $g_{\rho_{\mathrm{tr}}(B_0^\circ)} \circ T_{\mathrm{np}}$ frame, rotate $u(\tilde{w}_0) \mapsto (0, +1)$ on $B_0^\star \cong [M_{\mathrm{rot}}]^3$. Boost-invariance of $M_2/\sqrt{a_4 A_0}$ and quadratic dominance of each size-$M_s$ sub-box $B' \subseteq B_0^\star$ rule out $P_{B'}^*(\tilde{w}) = c(\tilde{w} - \tilde{w}_0)^4$ (which has $\tilde{A}_2 = 6\sqrt{\tilde{a}_4\tilde{A}_0}$), so $\max(A_0^{\mathrm{rot}}(B'), M_2^{\mathrm{rot}}(B')) \gtrsim a_4^{\mathrm{rot}}(B')$. For each $k \ge 100$, 2-coloring size-$M_s$ sub-boxes $B' \subseteq B_0^\star$ into \emph{Type~A($k$)} ($A_0^{\mathrm{rot}} \ge \frac{1}{k} M_2^{\mathrm{rot}}$) vs.\ \emph{Type~B($k$)} ($A_0^{\mathrm{rot}} < \frac{1}{k} M_2^{\mathrm{rot}}$) cannot yield a Type-A($k$) subgrid of side $m_{\mathrm{A}}(M_s)$ (by (b)), so it yields a Type-B($k$) subgrid $G_k \cong [M_{\mathrm{HQ}}(M_s)]^3 \subseteq B_0^\star$. Since $B_0^\star$ has only finitely many subgrids of side $M_{\mathrm{HQ}}(M_s)$, Finite Pigeonhole gives a single subgrid $G_* \cong [M_{\mathrm{HQ}}(M_s)]^3$ that is Type-B($k$) for infinitely many $k$, hence $A_0^{\mathrm{rot}}(B') \ll M_2^{\mathrm{rot}}(B')$ and $a_4^{\mathrm{rot}}(B') \lesssim M_2^{\mathrm{rot}}(B')$ directly in $K^*$, contradicting Theorem~\ref{thm:hquad}.
    \item \emph{If $p_1(B_0) = (0, -1)$ and $p_1(B') \neq (0, +1)$ \textup{(}final 2 pairs\textup{)}:} Apply $R_\pi$ on $B_0^\star \cong [M_{\mathrm{rot}}]^3$ ($\rho_0 := \rho_{\mathrm{tr}}(B_0^\circ)$), mapping $A_0^{\mathrm{rot}}(B') = \rho_0^2 a_4(B')$, $M_2^{\mathrm{rot}}(B') = M_2(B')$, $a_4^{\mathrm{rot}}(B') = \rho_0^{-2} A_0(B')$. For each $k \ge 100$, 3-coloring size-$M_s$ sub-boxes $B' \subseteq B_0^\star$ into \emph{Type~A($k$)} ($A_0^{\mathrm{rot}} \ge \frac{1}{k}\max(M_2^{\mathrm{rot}}, a_4^{\mathrm{rot}})$), \emph{Type~B($k$)} ($M_2^{\mathrm{rot}} \ge \max(k A_0^{\mathrm{rot}}, a_4^{\mathrm{rot}})$), or \emph{Type~C($k$)} ($a_4^{\mathrm{rot}} > \max(k A_0^{\mathrm{rot}}, M_2^{\mathrm{rot}})$) cannot yield Type-A($k$) (by (b)); Finite Pigeonhole extracts a single subgrid $G_* \cong [M_{\mathrm{HQ}}(M_s)]^3$ monochromatic Type-B($k$) (immediately contradicting Theorem~\ref{thm:hquad}) or Type-C($k$) for infinitely many $k$. In Type~C, every $B' \subseteq G_*$ has $\rho_{\mathrm{tr}}^{\mathrm{rot}}(B') = \rho_0\sqrt{M_2(B')/A_0(B')}$. For any separating supporting line $\hat{\ell}$ at normal $u(w_{\mathrm{rot}, *})$ ($w_{\mathrm{rot}, *} = -1/\hat{w}_* \in \mK_{K^*}$), the Case-I height deficit in the $g_{\rho_0}$-frame satisfies $1 - k \le 20 M_2^\circ(B_0)$. If $|w_{\mathrm{rot}, *}| \ge c\,\rho_{\mathrm{tr}}^{\mathrm{rot}}(B')$ (standard $c > 0$), then
    \[
      \frac{1 - k}{w_{\mathrm{rot}, *}^2} \;\le\; \frac{20}{c^2}\, a_4^\circ(B_0)\frac{A_0(B')}{M_2(B')} \;\in\; \mK_{K^*}^2, \qquad
      \frac{\rho_0^2}{w_{\mathrm{rot}, *}^2} \;\le\; \frac{A_0(B')}{c^2 M_2(B')} \;\in\; \mK_{K^*},
    \]
    so substituting $\hat{w}_* = -1/w_{\mathrm{rot}, *}$ into~\eqref{eq:bpull} yields exact pullback normal
    \[
      |w_{\mathrm{pull}}| \;=\; \frac{\rho_0}{|w_{\mathrm{rot}, *}|}(1 + o(1)) \;\le\; \frac{2}{c}\frac{\sqrt{a_4(B') A_0(B')}}{M_2(B')}\,\rho_{\mathrm{tr}}(B'^\circ) \;\ll\; \rho_{\mathrm{tr}}(B'^\circ).
    \]
    By~\eqref{eq:fpush}, this forces a witness at $(0, +1)$ in $B'$'s boosted frame, contradicting $p_1(B') \neq (0, +1)$. Hence $|w_{\mathrm{rot}, *}| \ll \rho_{\mathrm{tr}}^{\mathrm{rot}}(B')$, so \texttt{(H-Quad)} holds on $G_*$, contradicting Theorem~\ref{thm:hquad}.
  \end{enumerate}
\end{itemize}

\medskip\noindent\textbf{Stage~2 (Forward Three-Layer Quantifier Chain and Two-Pass Rotation Closure).}
Define three nested Stage-1 thresholds strictly bottom-up:
\begin{enumerate}[label=\textbf{Layer~\arabic*.}]
  \item Set $L_{\mathrm{req}}^{\mathrm{rot}}(C_0^*, m_1^*) := R_{\mathrm{2\text{-}col}}^{(3)}(m_{\mathrm{A}}(m_1^*);\, m_1^* + 2) + 2$ and fix $m_2 := M_{\mathrm{W1}}(L_{\mathrm{req}}^{\mathrm{rot}})$.
  \item For Pass-2 parameters $(C_0', m_1')$, set $C_2' := 2\cdot 10^{12}(1 + C_0')^2$, $K_R' := 1000(1 + C_0')$, $N_1' := \max(M_{\mathrm{antip}}(\max(2 m_2 + 3, 2 m_1' + 4)), M_{\mathrm{sym}})$, $G_{\mathrm{size}}' := N_1' + 2 m_1' + 2$ (reserving an $(m_1' + 1)$-slice margin on all six faces), $N_{\mathrm{D}}' := R_{\mathrm{Prod}}^{(3)}(G_{\mathrm{size}}' + 1;\, 27) + 1$, $N_{\mathrm{h0}}' := R_{\mathrm{lex}}^{(3)}((10 C_2')^{N_{\mathrm{D}}'} + 2,\, C_2')$, $L_{\mathrm{req}}^{\mathrm{Pass2}}(C_0', m_1') := R_{\mathrm{lex}}^{(3)}((10 C_2')^{N_{\mathrm{h0}}'} + 2,\, C_2') + 2$, and fix $M_{\mathrm{Pass2}} := M_{\mathrm{W1}}(L_{\mathrm{req}}^{\mathrm{Pass2}})$.
  \item For Pass-1 parameters $(C_0, m_1)$, set $C_2 := 2\cdot 10^{12}(1 + C_0)^2$ ($C_h := C_2 - 1$), $K_R := 1000(1 + C_0)$, $N_1 := \max(M_{\mathrm{Pass2}}, M_{\mathrm{antip}}(\max(2 m_2 + 3, 2 m_1 + 4)), M_{\mathrm{sym}})$, $G_{\mathrm{size}} := N_1 + 2 m_1 + 2$, $N_2 := R_{\mathrm{Prod}}^{(3)}(G_{\mathrm{size}} + 1;\, 27) + 1$, $N_3 := R_{\mathrm{lex}}^{(3)}((10 C_2)^{N_2} + 2,\, C_2) + 3$, $N_4 := R_{\mathrm{lex}}^{(3)}(N_3, 10) + 1$, $L_{\mathrm{req}}^{\mathrm{Pass1}}(C_0, m_1) := R_{\mathrm{lex}}^{(3)}((10 C_2)^{N_4} + 2,\, C_2) + 2$, and set $M_{\mathrm{2s}} := M_{\mathrm{W1}}(L_{\mathrm{req}}^{\mathrm{Pass1}})$.
\end{enumerate}

Applying Stage~1 to $H$ (with all witnesses localized in $\mK_K$ by Lemma~\ref{lem:w1_loc}) returns $(C_0, m_1)$ and a $C_0$-balanced subgrid $S_0 \cong [L_{\mathrm{req}}^{\mathrm{Pass1}}]^3$ (working inside $S_0^\circ$ so every $m_1^3$-box has a 1-slice outer shell obeying~\eqref{eq:good_box}). Regularize $h_4(z) := h_{E(z, B)}(0, -1)$ first via Lemma~\ref{lem:lex_ramsey} ($C_2$, non-constant by Lemma~\ref{lem:sym2}(2), relabel top axis $k_4 = 1$, thinning comparable steps by $(10 C_2)^{j-1}$) to extract $G_0 \cong [N_4]^3$ on which $h_4$ is hereditarily factor-$C_h$ shrinking or growing. Define the canonical $G_0$-unit $x_1$-edge $e_{\mathrm{unit}}(x) := (x \to x + e_1)$ (shrinking) or $(x - e_1 \to x)$ (growing), let $\varphi_{\min}(e) \in [-\frac{\pi}{2}, \frac{\pi}{2}]$ be the leftmost global minimizer of $f_e(\varphi) = h_{E_2}(u_{\mathrm{np}}(\varphi)) - h_{E_1}(u_{\mathrm{np}}(\varphi))$, and regularize $x \mapsto \varphi_{\min}(e_{\mathrm{unit}}(x))$ via Lemma~\ref{lem:lex_ramsey} ($C_\varphi' = 10$, top axis $k_c$, extremal corner value $\varphi_*$, selected exactly as in Lemma~\ref{lem:sym2} Step~2 so any two vertices separated by $\ge 2$ steps along $k_c$ obey the ratio separation~\eqref{eq:sym2_ratio} around $\varphi_*$), dropping $\{1, N_3 - 1, N_3\}$ along $k_c$ to obtain $[N_3 - 3]^3$.

\emph{Pass~1.} Inside $[N_3 - 3]^3$, regularize $h_0(z) := h_{E(z, B)}(0, +1)$ via Lemma~\ref{lem:lex_ramsey} ($C_2$, thinning comparable steps) to get $S \cong [N_2]^3$ (top axis $k^*$) on which both $h_4$ and $h_0$ are hereditarily factor-$C_h$ shrinking or growing:
\begin{itemize}
  \item \emph{Case~1 \textup{(}$k^* \neq 1$, or $k^* = 1$ with opposite $(h_0, h_4)$ directions\textup{)}:} Appendix~\ref{app:wall1} specifies exact $m_1^3$ $C_0$-balanced boxes $B_1, B_2, B_3 \subseteq [2 m_1 + 2]^3 \subseteq S$ and nonnegative support differences $Q_1, Q_2, Q_3$ for all six sub-cases satisfying the two-zone separation condition~\eqref{eq:sep2z}, forcing $h(z, B) - h(y, B) \ge \frac{1}{2}(Q_1 + Q_2) - Q_3 > 0$ on every witness $w_* \in \mK_K$, contradiction.
  \item \emph{Case~2 \textup{(}$k^* = k_4 = 1$, both growing or both shrinking\textup{)}:} Set $R(x) := \big(f_{\one \to x}(0, +1)/f_{\one \to x}(0, -1)\big)^{1/4}$ in the growing regime, or $R_{\mathrm{rev}}(x) := \big(f_{x \to N_2\one}(0, +1)/f_{x \to N_2\one}(0, -1)\big)^{1/4}$ in the shrinking regime, and apply Lemma~\ref{lem:ratio_ramsey} ($K_R = 1000(1 + C_0)$) to extract $G \cong [G_{\mathrm{size}}]^3$ with sign triple $(c_1^*, c_2^*, c_3^*)$.
  \begin{itemize}
    \item \emph{Subcase~2a \textup{(}some $c_j^* \neq 0$\textup{)}:} The explicit comparison pair $y \not\le z$ and $C_0$-balanced boxes $B_1, B_2, B_3 \subseteq [2 m_1 + 3]^3 \subseteq G$ in Appendix~\ref{app:wall1} yield a two-zone contradiction splitting at $c_1\max(R(u), R(z))$ ($c_1 := \frac{1}{100(1 + C_0)}$).
    \item \emph{Subcase~2b \textup{(}$(c_1^*, c_2^*, c_3^*) = (0, 0, 0)$\textup{)}:} Set the universal scale $r_G := (A_0(G)/a_4(G))^{1/4}$ and reserve the interior $G_{\mathrm{int}} := [m_1 + 2, N_1 + m_1 + 1]^3 \subseteq G$ (leaving an $(m_1 + 1)$-slice margin on all six faces). By Lemma~\ref{lem:ratio_ramsey}(2), every sub-box $B_{\mathrm{box}} \subseteq G$ of side $\ge 2$ satisfies $r(B_{\mathrm{box}}) := (A_0(B_{\mathrm{box}})/a_4(B_{\mathrm{box}}))^{1/4} \in [\frac{1}{2} K_R^{-3}, 2 K_R^3] r_G$. If $r_G \gtrsim 1$, the unboosted comparison pair $y \not\le z$ and enclosing $C_0$-balanced boxes $B_1, B_3 \subset [2 m_1 + 3]^3 \subseteq G_{\mathrm{int}}$ in Appendix~\ref{app:wall1} yield $P_1(w_*) + P_2(w_*) - P_3(w_*) > 0$ on every witness $w_* \in \mK_K$ (bounding $P_3$ via its enclosing box $B_3$, even when $P_3(0) = 0$), contradiction.

    Otherwise $r_G \in \mK_K$. Boost $G$ by $g_{r_G} \circ T_{\mathrm{np}}$ (with upper-triangular coefficients $\alpha, \gamma = 1 + O(s_B)$ from Lemma~\ref{lem:quad_sandwich}(1)), putting $\tilde{A}_0(G) = \tilde{a}_4(G) =: \Lambda_G \in \mK_K$ and $|\tilde{A}_2| \le (C_0 + o(1))\Lambda_G$, while Lemma~\ref{lem:boost_floor} gives $\tilde{\Lambda}_{\mathrm{top}} \gg \Lambda_G$. Applying Lemma~\ref{lem:7vertex} on $G_{\mathrm{int}}$ when $|Z| = 2$ extracts $G^\star \cong [\max(2 m_2 + 3, 2 m_1 + 4)]^3 \subseteq G_{\mathrm{int}}$ locking all witnesses to a single point $p_1 \in Z$. Both $p_1 = (0, +1)$ and $p_1 = (0, -1)$ are ruled out immediately by the balanced comparison pair and boxes $B_1, B_3 \subset G^\star$ in Appendix~\ref{app:wall1}.

    Thus $p_1 = u(\tilde{w}_0)$ for finite $\tilde{w}_0 \neq 0$. Choose two $m_2^3$ sub-boxes $G_{\mathrm{bot}}, G_{\mathrm{top}} \subseteq G^\star$ separated by $\ge 2$ steps along $k_c$. On each $G' \in \{G_{\mathrm{bot}}, G_{\mathrm{top}}\}$, rotate $u(\tilde{w}_0) \mapsto (0, +1)$ (the \emph{rotated frame}) and apply Stage~1 to obtain a $C_0^*$-balanced subgrid $G_0'$ of box size $m_1^* \in \{M_s, M_{\mathrm{huge}}\}$. For every $(m_1^* + 2)^3$-box $B'' \subseteq G_0'$ with strict interior $G'' := B''^\circ$ (corners $a'' < b''$, balanced scale $\Lambda_{G''} := \max(\tilde{A}_0(G''), \tilde{a}_4(G''))$), if $m_1^* \le m_1$ then the $(m_1 + 1)$-slice margin of $G_{\mathrm{int}} \subseteq G$ lets us extend $G''$ toward its nondominant end (fixing $b''$ in growing, $a''$ in shrinking) to an old-size $m_1^3$ $C_0$-balanced box $B_{\mathrm{ext}}^\circ \subseteq G$ obeying $A_0(B_{\mathrm{ext}}^\circ) \le 2 A_0(G'')$ and $a_4(B_{\mathrm{ext}}^\circ) \le 2 a_4(G'')$; if instead $m_1^* > m_1$, for each $z \in G''$ we embed $\{z, b''\}$ into an $m_1^3$ product sub-box $B_{\mathrm{sub}}^\circ \subseteq G''$ with top corner $b''$, which directly obeys $A_0(B_{\mathrm{sub}}^\circ) \le A_0(G'')$ and $a_4(B_{\mathrm{sub}}^\circ) \le a_4(G'')$. In either case,~\eqref{eq:good_box} yields $\max(M_2^*(G''), a_4^*(G'')) \lesssim_{\tilde{w}_0, C_0, K_R} \Lambda_{G''}$ unconditionally. For each $k \in \N$, 2-coloring $(m_1^* + 2)^3$-boxes $B'' \subseteq G_0'$ by $A_0^*(G'') \ge \frac{1}{k}\Lambda_{G''}$ versus $A_0^*(G'') < \frac{1}{k}\Lambda_{G''}$ cannot yield a monochromatic first-color subgrid of side $m_{\mathrm{A}}(m_1^*)$ (by Stage~1(b)), so Finite Pigeonhole over $k \in \N$ extracts one $C_0^*$-balanced box $B'' \subseteq G_0'$ with $A_0^*(G'') \ll \Lambda_{G''}$, forcing $M_2^*(G'') \ll \Lambda_{G''}$ by~\eqref{eq:good_box} and hence normalized main-diagonal polynomial $P_{e_{\mathrm{diag}}(G'')}^*(\tilde{w}) = c(\tilde{w} - \tilde{w}_0)^4$ ($e_{\mathrm{diag}}(G'') := (a'' \to b'')$, $c \asymp 1$). For the canonical edge $e^*(G'') := e_{\mathrm{unit}}(x(G''))$ ($x(G'') = a''$ in shrinking, $b''$ in growing), the interior-slice telescope on $G_0$ yields $f_{e^*(G'')}(0, -1) > \frac{1}{2} f_{e_{\mathrm{diag}}(G'')}(0, -1)$, forcing $P_{e^*(G'')}^*(\tilde{w}) = c_*(\tilde{w} - \tilde{w}_0)^4$. Pulling back via Lemma~\ref{lem:exactQ}(5) produces $x_1 \in G_{\mathrm{bot}}'', x_2 \in G_{\mathrm{top}}''$ separated by $\ge 2$ steps along $k_c$ with $\varphi_{\min}(e_{\mathrm{unit}}(x_i)) = 2\frac{\alpha}{\gamma}\tilde{w}_0 r_G + o(r_G)$, contradicting Lemma~\ref{lem:lex_ramsey} on $[N_3]^3$ unless $\varphi_* = 2\frac{\alpha}{\gamma}\tilde{w}_0 r_G + o(r_G) \in \mK_K$.
  \end{itemize}
\end{itemize}

\emph{Pass~2 \textup{(}One-Shot Rotation $R_{\varphi_*}$\textup{)}.} Apply the pure rotation $R_{\varphi_*}$ to $G_{\mathrm{int}}$ ($N_1 \ge M_{\mathrm{Pass2}}$), run Stage~1 once more to obtain Pass~2's own $(C_0', m_1')$ and $S_0'$, re-extract zero-comparable $(h_4', h_0')$ on $S'$, and repeat Pass~1 using Pass~2's constants $(C_2', K_R')$ and reserved $(m_1' + 1)$-slice margin $G_{\mathrm{int}}' \subseteq G'$. Every subcase is ruled out except $p_1' = u(\tilde{w}_0')$ ($\tilde{w}_0' \neq 0$), yielding two boxes $G''_1, G''_2 \subseteq G'^\star$ separated by $\ge 2$ steps along original coordinate $k_c$ with $P_{R_{\varphi_*}(e_{\mathrm{diag}}(G''_i))}^*(\tilde{w}) = c(\tilde{w} - \tilde{w}_0')^4$. Enclosing $(a''_i, b''_i)$ of each $G''_i \subseteq G_{\mathrm{int}}$ inside a size-$m_1$ $C_0$-balanced box $B_{\mathrm{big}}^\circ \subseteq G$ (extending $G''_i$ toward its nondominant end if $m_1^{*'} \le m_1$, or taking an $m_1^3$ product sub-box of $G''_i$ containing $a''_i$ and $b''_i$ if $m_1^{*'} > m_1$) gives $\Delta_{B_{\mathrm{big}}^\circ} \lesssim f_{e_{\mathrm{diag}}(G''_i)}(0, -1)$ by Lemma~\ref{lem:quad_sandwich}(1) and~\eqref{eq:good_box}, hence $\|f_e''\|_\infty \lesssim \Delta_{B_{\mathrm{big}}^\circ} \lesssim f_{e_{\mathrm{diag}}(G''_i)}(0, -1)$ by Lemma~\ref{lem:lin}(2) and $\|f_e'\|_\infty \lesssim f_{e_{\mathrm{diag}}(G''_i)}(0, -1)$ by the general $C^2$ clause of Lemma~\ref{lem:deriv_val} for $e \in \{e_{\mathrm{diag}}(G''_i), e^*(G''_i)\}$; thus rotating by $|\varphi_*| \in \mK_K$ preserves $f_{R_{\varphi_*}(e^*(G''_i))}(0, -1) \ge \frac{1}{2} f_{R_{\varphi_*}(e_{\mathrm{diag}}(G''_i))}(0, -1)$ even if $k_4' \neq 1$. Pulling back $e^*(G''_1), e^*(G''_2)$ via Lemma~\ref{lem:exactQ}(5) yields $x_1' \in G''_1, x_2' \in G''_2$ separated by $\ge 2$ steps along $k_c$ with $\varphi_{\min}(e_{\mathrm{unit}}(x_i')) = \varphi_* + 2\frac{\alpha'}{\gamma'}\tilde{w}_0' r_{G'} + o(r_{G'})$, directly contradicting Lemma~\ref{lem:lex_ramsey} ($C_\varphi' = 10$) or constant $\varphi_{\min} \equiv \varphi_*$ on $[N_3]^3$.
\end{proof}

\section{Multi-Axis Exponential Area Growth (\texorpdfstring{$r \in \{2, 3, 4\}$}{r in {2, 3, 4}})}
\label{sec:wall2}

We now refute the \textbf{multi-axis regime}, in which the maximal number of simultaneous uniform exponential-area axes is $r \in \{2, 3, 4\}$.

\subsection{Hierarchical Area Dominance and the Maximal-Width Ratio \texorpdfstring{$\mu_{\max}$}{mu\_max}}
\label{sec:wall2_prelim}

\begin{theorem}[Hierarchical Area Dominance]
\label{thm:hier_area}
In the multi-axis regime, passing to $K = \R^{\N}/\mathcal{U}$ yields an exact $K$-ellipse order $E : \Z^4 \to \Ell(K^2)$ and $r \in \{2, 3, 4\}$ \textup{(}relabeling coordinates so the exponential axes are $\{5 - r, \dots, 4\}$\textup{)} such that:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item $\Area_K(E(y', t')) \gg \Area_K(E(y, t))$ for all $y, y' \in \Z^3$ and $t < t'$;
  \item $\Area_K(E(x_1', x_2', s', t)) \gg \Area_K(E(x_1, x_2, s, t))$ for all $x_1, x_2, x_1', x_2', t \in \Z$ and $s < s'$;
  \item if $r = 2$, $(x_1, x_2)$ is 2D area-pinched on every $(x_3, x_4)$-slice; if $r = 3$, $x_4 \succ_{\Area} x_3 \succ_{\Area} x_2$ and $x_1$ is 1D area-pinched; if $r = 4$, $x_4 \succ_{\Area} x_3 \succ_{\Area} x_2 \succ_{\Area} x_1$.
\end{enumerate}
\end{theorem}

\begin{proof}
At stage $n$, by maximality of $r$, extract the $4 - r$ non-exponential axes with edge ratio $\le 1 + \frac{1}{10 n^2}$ and apply Lemma~\ref{lem:lex_ramsey}(1) to $\Area(E(x))$ on the $r$ exponential axes; thinning each exponential axis by stride $n$ and passing to $K$ gives (1)--(3).
\end{proof}

For any nested ellipses $E_1 \subseteq E_2$ over a real closed field $K$, define the \emph{affine-invariant maximal-width ratio}
\[
  \mu_{\max}(E_1 \subset E_2) \;:=\; \max_{u \in S^1_K} \frac{w_{E_1}(u)}{w_{E_2}(u)} \;=\; a_{\max}\big(T_{E_2}(E_1)\big) \;\in\; (0, 1],
\]
where $T_{E_2} : E_2 \mapsto B^2_K$ is any affine normalization. Directly from $w_{E_0} \le w_{E_1} \le w_{E_2} \le w_{E_3}$, $\mu_{\max}$ satisfies both \emph{box monotonicity} ($\mu_{\max}(E_1 \subset E_2) \ge \mu_{\max}(E_0 \subset E_3)$) and \emph{submultiplicativity} ($\mu_{\max}(E_1 \subset E_3) \le \mu_{\max}(E_1 \subset E_2)\,\mu_{\max}(E_2 \subset E_3)$).

\begin{lemma}[Strict Interior Clearance for Common-Diameter Ellipses]
\label{lem:clearance}
Let $K^*$ be any non-Archimedean real closed field with valuation ring $\OK_{K^*}$ and residue field $\R$, and let $E_0 \subseteq U, V \subseteq B^2_{K^*}$ satisfy $\st_{K^*}(E_0) = \st_{K^*}(U) = \st_{K^*}(V) = [-1, +1] \times \{0\}$ and $\Area_{K^*}(U) \ll \Area_{K^*}(V) \in \mK_{K^*}$. Then every spatial witness $z_* \in U \setminus V$ obeys $\st_{K^*}(z_*) \in \{(-1, 0), (+1, 0)\}$.
\end{lemma}

\begin{proof}
Align $E_0$'s major axis on $\{Y = 0\}$ so $[-a_0, +a_0] \times \{0\} \subseteq E_0 \subseteq U, V$ ($a_0 \in 1 - \mK_{K^*}$). The center-slice vertical half-widths satisfy $b_U \ll b_V \in \mK_{K^*}$, and every $(X, Y) \in U$ obeys $|Y| \le 3 b_U$. Writing $a_{V, x} := w_V(1, 0)$, $u(X) := (X - c_{V, x})/a_{V, x}$, and $V$'s upper boundary as $Y_{+, V}(X) = c_{V, y} + \beta_V(X - c_{V, x}) + b_V\sqrt{1 - u(X)^2}$, concavity of $u \mapsto Y_{+, V} + \frac{1}{2} b_V u^2$ on $[u(-a_0), u(+a_0)]$ with $Y_{+, V}(\pm a_0) \ge 0$ yields $Y_{+, V}(X) \ge \frac{1}{2}(1 - \st(X)^2)(1 - o(1)) b_V \gg 3 b_U \ge |Y|$ (and symmetrically for $Y_{-, V}(X)$) whenever $\st_{K^*}(X) \in (-1, +1)$, putting $z_* \in \intr(V)$.
\end{proof}

\begin{lemma}[Submultiplicative Forcing into the Full-Diameter Regime]
\label{lem:submult}
Let $\widehat{E} : \Z^4 \to \Ell(B^2_{\widehat{K}})$ be a 4D ellipse order over a real closed field $\widehat{K}$ such that the fixed segment $I_0 := [0, \frac{1}{6}] \times \{0\}$ lies in $\widehat{E}(y)$ for all $y \in \Z^4$. Then $\widehat{E}$ satisfies the \emph{Near-$1$ Maximal-Width Property}: for every $n, N \in \N$, there exists a subgrid $G \cong [N]^4 \subset \Z^4$ on which every $2^4$-box $B \in \binom{G}{2}^4$ satisfies $\mu_{\max}(\widehat{E}(x^{\mathrm{lo}}(B)) \subset \widehat{E}(x^{\mathrm{hi}}(B))) > 1 - \frac{1}{n}$.
\end{lemma}

\begin{proof}
Since $I_0 \subseteq \widehat{E}(x) \subseteq \widehat{E}(y) \subseteq B^2_{\widehat{K}}$, we have $\mu_{\max}(\widehat{E}(x) \subset \widehat{E}(y)) \ge w_{\widehat{E}(x)}(1, 0)/w_{\widehat{E}(y)}(1, 0) \ge \frac{1}{12}$ for all $x \le y$. If the property fails at $(n_0, N_0)$, put $\gamma_0 := 1 - \frac{1}{n_0}$, choose $k$ with $\gamma_0^k < \frac{1}{12}$, and 2-color $2^4$-boxes in $[R_{\mathrm{Prod}}^{(4)}(\max(k + 1, N_0);\, 2)]^4$ by $\mu_{\max} \le \gamma_0$ vs.\ $> \gamma_0$. The monochromatic subgrid $S \cong [\max(k + 1, N_0)]^4$ must have color $\le \gamma_0$, so submultiplicativity along the $k$-step diagonal chain $z^{(j)} := (j + 1)\one$ gives $\mu_{\max}(\widehat{E}(z^{(0)}) \subset \widehat{E}(z^{(k)})) \le \gamma_0^k < \frac{1}{12}$, contradiction.
\end{proof}

\subsection{Closure of the Full-Diameter Regime for All \texorpdfstring{$r \in \{2, 3, 4\}$}{r in {2, 3, 4}}}
\label{sec:branchM1}

\begin{theorem}[Closure of the 3D Full-Diameter Regime via Slope-Lock and Shear]
\label{thm:w2a}
Let $K^*$ be any non-Archimedean real closed field with valuation ring $\OK_{K^*}$ and residue field $\R$, and fix the finite tower
\begin{align*}
  M_{H'} &:= 63, & M_{G^\circ} &:= R_{\mathrm{lex}}^{(3)}(M_{H'}, 10), & M_1 &:= M_{G^\circ} + 3, \\
  M_{G'} &:= R_{\mathrm{lex}}^{(3)}(M_1, 10), & M_2 &:= \max(63, M_{G'} + 16), & M &:= R_{\mathrm{lex}}^{(3)}(M_2, 10) + 1.
\end{align*}
Then no 3D ellipse order $E' : [M]^3 \to \Ell(B^2_{K^*})$ \textup{(}$E'(M\one) = B^2_{K^*}$\textup{)} satisfies:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item $x_3 \succ_{\Area} x_2$, and $x_1$ is either exponential \textup{(}$x_2 \succ_{\Area} x_1$\textup{)} or area-pinched;
  \item $\st_{K^*}(E'(x)) = [-1, +1] \times \{0\}$ for all $x \in [M - 1]^3$;
  \item every single-lower-axis-vs-$x_3$ non-inclusion $u \not\le v$ in $[M - 1]^3$ \textup{(}$u_3 < v_3$, failing only in $x_1$ or $x_2$\textup{)} has a witness $z_* \in E'(u) \setminus E'(v)$ with $\st_{K^*}(z_*) = (+1, 0)$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step~0 \textup{(}Major-Axis Alignment \& Support-Quadratic Principle\textup{)}.} Align $E'(\one)$'s major axis on $\{Y = 0\}$ centered at $(0, 0)$, so $a_x(x) := w_{E'(x)}(1, 0) \in 1 + \mK_{K^*}$. Write $(V(x), Y_*(x))$ for $E'(x)$'s rightmost boundary point, $b_y(x) := \Area_{K^*}(E'(x))/(\pi a_x(x))$ for its center-slice vertical half-width, $R(x) := b_y(x)^2/a_x(x)$, and $\kappa(x) := \frac{1}{2 R(x)} = \frac{\pi^2 a_x(x)^3}{2\Area_{K^*}(E'(x))^2}$, so $\kappa(x) \gg \kappa(x')$ whenever $x'_3 > x_3$ or ($x'_3 = x_3$ and $x'_2 > x_2$), and $\kappa(x) \ge \frac{1}{2} \kappa(x')$ whenever $x \le x'$. Testing $(0, 0), (-\frac{1}{2}, 0) \in E'(x)$ bounds the centerline slope by $|\beta(x)| \le 4\sqrt{2}/\sqrt{\kappa(x)}$. Differentiating $g_x(s) := h_{E'(x)}(1, -s)$ twice gives $g_x''(s) = \frac{1}{2\kappa(x)}(1 + O(\mK_{K^*}))$ identically on $|s| \ll \sqrt{\kappa(x)}$. For any shifted family $\widehat{g}_x(\hat{s}) := g_x(\hat{s} + \sigma_0)$ ($\widehat{V}(x) := \widehat{g}_x(0)$, $\widehat{Y}_*(x) := -\widehat{g}_x'(0)$) with $\widehat{V}(y) - \widehat{V}(x) \in \mK_{K^*}$:
\begin{align}
  |\widehat{Y}_*(y) - \widehat{Y}_*(x)| &\;\le\; \sqrt{\frac{\widehat{V}(y) - \widehat{V}(x)}{\kappa(y)}}(1 + O(\mK_{K^*})) \qquad (x \le y), \label{eq:w2_up} \\
  |\widehat{Y}_*(v) - \widehat{Y}_*(p)| &\;>\; \sqrt{\frac{\widehat{V}(v) - \widehat{V}(p)}{\kappa(v)}}(1 - O(\mK_{K^*})) \qquad \big(\widehat{g}_p(\hat{s}_*) > \widehat{g}_v(\hat{s}_*),\; \kappa(p) \gg \kappa(v),\; \widehat{V}(v) > \widehat{V}(p)\big). \label{eq:w2_lo}
\end{align}

\emph{Step~1 \textup{(}Eliminating Constant, Comparable, and Shrinking $V$\textup{)}.} Apply Lemma~\ref{lem:lex_ramsey} ($C' = 10$) to $V(x)$ on $[M - 1]^3$ to extract $S_V \cong [M_2]^3$ ($M_2 \ge 63$). Every single-lower-axis-vs-$x_3$ pair $p \not\le v$ with $V(v) \ge V(p)$ has a separating normal $(1, -s_*)$ with $|s_*| \ll \sqrt{\kappa(v)}$ and $g_p(s_*) > g_v(s_*)$. Constant $V \equiv V_0$ is ruled out at $p = (2, 1, 1) \not\le (1, 1, 2) = v$ since $Y_*(p) = Y_*(v) = Y_*(\one)$ forces $g_v(s_*) - g_p(s_*) \ge 0$. If $V$ is $[1, 6]$-comparable ($L := 62$) or factor-$10$ shrinking ($L := 3$) along top axis $j_V$, combining~\eqref{eq:w2_up}--\eqref{eq:w2_lo} on $(p, q, r, v)$ chosen as $((1,3,1), (L,2,1), (L,3,1), (L,2,2))$ ($j_V = 1$), $((3,1,1), (2,L,1), (3,L,1), (2,L,2))$ ($j_V = 2$), or $((3,1,1), (2,1,L), (3,1,L), (2,2,L))$ ($j_V = 3$) yields $(1 - \eta)\sqrt{V(v) - V(p)} < (1 + \eta)\sqrt{V(v) - V(q)} + \sqrt{\kappa(v)/\kappa(r)}(\sqrt{V(r) - V(p)} + \sqrt{V(r) - V(q)})$, contradicting $V(v) - V(q) < \frac{1}{10}(V(v) - V(p))$.

\emph{Step~2 \textup{(}Slope-Lock \& Two-Pass Self-Bootstrap\textup{)}.} Thus $V$ is factor-$10$ growing along $j_V \in \{1, 2, 3\}$. For any shifted family $\widehat{g}_x$ and $p, p', u, w$ ($m_0 := p \wedge p'$, $\widehat{V}_0 := \widehat{V}(m_0)$) with $p \le u \le w$, $p' \not\le w$, $\min(\kappa(p), \kappa(p')) \gg \kappa(u) \gg \kappa(w)$, and $\varepsilon_0 := \max(\widehat{V}(p) - \widehat{V}_0, \widehat{V}(p') - \widehat{V}_0)/(\widehat{V}(u) - \widehat{V}_0) \le 10^{-8}$, define $\widehat{L}_{\mathrm{ex}}(x) := \min\{\widehat{Y} : (\widehat{V}_0, \widehat{Y}) \in \widehat{E}(x)\}$ and $\hat{s}_x := 2\sqrt{(\widehat{V}(x) - \widehat{V}_0)\kappa(x)}(1 + O(\mK_{K^*})) > 0$ (reflecting $\widehat{Y} \mapsto -\widehat{Y}$ if the separating slope $\hat{s}_*$ is negative). Expanding $\widehat{g}_x(\hat{s}) = \widehat{V}(x) - \widehat{Y}_*(x)\hat{s} + \frac{\hat{s}^2}{4\kappa(x)}(1 + O(\mK_{K^*}))$ gives four immediate inequalities:
\begin{enumerate}[label=\textup{(\roman*)}, itemsep=0.5pt]
  \item $u \le w$ evaluated at $\hat{s}_w$ gives $\widehat{L}_{\mathrm{ex}}(u) - \widehat{L}_{\mathrm{ex}}(w) \ge \frac{(\hat{s}_w - \hat{s}_u)^2}{4\kappa(u)\hat{s}_w}(1 - o(1))$;
  \item $p \le u$ evaluated at $\hat{s}_u$ gives $\widehat{L}_{\mathrm{ex}}(u) < \widehat{Y}_*(p)$;
  \item $p' \not\le w$ at $\hat{s}_* = \hat{s}_w(1 + O(\sqrt{\varepsilon_0}) + O(\mK_{K^*}))$ gives $\widehat{L}_{\mathrm{ex}}(w) > \widehat{Y}_*(p') - \frac{\widehat{V}(p') - \widehat{V}_0}{\hat{s}_*}(1 + o(1)) - \frac{\hat{s}_*}{4\kappa(p')}(1 + o(1))$;
  \item combining \textup{(i)}--\textup{(iii)} with $|\widehat{Y}_*(p) - \widehat{Y}_*(p')| \ll \hat{s}_u/\kappa(u)$ \textup{(}via~\eqref{eq:w2_up} and $\min(\kappa(p), \kappa(p')) \gg \kappa(u)$\textup{)} yields $(\hat{s}_w - \hat{s}_u)^2/\max(\hat{s}_u^2, \hat{s}_w^2) < 2\varepsilon_0 + o(1)$, establishing the \emph{Quantitative Slope Lock}:
\end{enumerate}
\begin{equation}
  \label{eq:slopelock}
  \hat{s}_w \;=\; \hat{s}_u\big(1 + O(\sqrt{\varepsilon_0}) + O(\mK_{K^*})\big).
\end{equation}
If $j_V \in \{1, 2\}$ ($b := 3 - j_V$), set $p = m_0 := (1, 1, 1) + e_{j_V}$, $p' := m_0 + (M_2 - 2) e_b$, and $u := (2, 2, 2) + 10 e_{j_V}$ (so $u_{j_V} = 12$ and $\varepsilon_0 < g_2^{(j_V)}/g_{11}^{(j_V)} \le 10^{-8}$); applying~\eqref{eq:slopelock} to $w_1 = 13 e_{j_V} + 3 e_b + 4 e_3$ and $w_2 = 14 e_{j_V} + 3 e_b + 3 e_3$ gives $V(w_1) - V_0 \gg V(w_2) - V_0$ (since $\kappa(w_1) \ll \kappa(w_2)$), contradicting $(w_2)_{j_V} > (w_1)_{j_V}$. Hence $j_V = 3$. Running~\eqref{eq:slopelock} once with $m_0^{(0)} = p^{(0)} = (1,1,1)$, $p'^{(0)} = (M_2, 1, 1)$, $u^{(0)} = (1,1,10)$ (Pass~1: $O(10^{-3})$ lock on $V(z) - V(m_0^{(0)}) = \frac{(s_{u^{(0)}}^{(0)})^2}{4\kappa(z)}(1 + O(10^{-3}))$) and a second time with $p = m_0 = (1,1,11)$, $p' = (M_2 - 1, 1, 11)$, $u = (2,2,12)$, and $w_{\max} = (M_2 - 2, M_2 - 2, M_2 - 1)$ gives $\varepsilon_0 \le 2\kappa(u)/\kappa(p') \in \mK_{K^*}$ by Pass~1. Reflecting $Y \mapsto -Y$ once so $E'(p')$ protrudes on the left side ($\hat{s}_* > 0$) of $E'(w_{\max})$ forces $L_{\mathrm{ex}}(w_{\max}) > Y_*(p') - o(s_u/\kappa(u))$, which locks the same left branch for every $w \in G' := \{2, \dots, M_2 - 2\}^2 \times \{13, \dots, M_2 - 2\}$ (if $E'(p')$ protruded on the right of $w$, monotonicity would give $L_{\mathrm{ex}}(w_{\max}) \le L_{\mathrm{ex}}(w) < Y_*(p') - \frac{s_u}{2\kappa(w)}$, contradicting $\kappa(w) \ll \kappa(u)$). Thus~\eqref{eq:slopelock} locks $s_w = s_u(1 + O(\mK_{K^*})) > 0$ and $Y_*(p') - o(s_u/\kappa(u)) < L_{\mathrm{ex}}(w) \le L_{\mathrm{ex}}(u) < Y_*(p)$ for every $w \in G'$.

\emph{Step~3 \textup{(}Basepoint-Free Local Slope $\tau(x)$ \& Unit-Jacobian Shear\textup{)}.} On $G'_- := \{2, \dots, M_2 - 2\}^2 \times \{13, \dots, M_2 - 3\}$ (side $\ge M_{G'}$), for each $x \in G'_-$ with $x' := x + e_3 \in G'$, $g_{x'}'(s) = g_x'(s)$ has a unique root $\tau(x) = s_u(1 + O(\mK_{K^*})) > 0$ in $|s| \ll \sqrt{\kappa(x')}$ which is exactly shear-covariant ($\tilde{\tau}(x) = \tau(x) - m_*$). Apply Lemma~\ref{lem:lex_ramsey} ($C' = 10$) to $\tau$ on $G'_-$ to extract $G_1 \cong [M_1]^3$, pick the extremal corner $w_* \in G_1$ ($(w_*)_{k_\tau} = M_1 - 1$ if shrinking, $1$ otherwise, with secondary active coordinates at extremal endpoints), set $m_* := \tau(w_*)$, and drop $\{1, M_1 - 1, M_1\}$ along $k_\tau$ to get $G^\circ \cong [M_{G^\circ}]^3$. Whenever $\tau$ is non-constant, any $w_4 < w_5$ in $G^\circ$ separated by $\ge 2$ steps along $k_\tau$ satisfy $|\tau(w_5) - m_*|/|\tau(w_4) - m_*| \notin [\frac{19}{900}, \frac{900}{19}]$ (shrinking/growing) or $> 1 + \frac{1}{6 M_1}$ (comparable $[1, 6]$).

Apply the single unit-Jacobian shear $\widetilde{X} := X - m_* Y$, $\widetilde{Y} := Y$ ($\widetilde{g}_z(\tilde{s}) = g_z(\tilde{s} + m_*)$). For any single-lower-axis-vs-$x_3$ pair $q_1 \not\le q_2$ in $G'$ ($(q_1)_3 < (q_2)_3$), any separating slope $s_*$ has $|s_*| = m_*(1 + o(1))$ and cannot lie on the right branch $s = -m_*(1 + o(1))$: Taylor expansion around $s_{q_i} = m_*(1 + o(1))$ together with $|L_{\mathrm{ex}}(q_2) - L_{\mathrm{ex}}(q_1)| \ll m_*/\kappa(q_2)$ and $\kappa(q_1) \gg \kappa(q_2)$ yields $g_{q_2}(s) - g_{q_1}(s) = \frac{m_*^2}{\kappa(q_2)}(1 + o(1)) > 0$, contradicting $g_{q_1}(s_*) > g_{q_2}(s_*)$. Hence $\tilde{s}_* := s_* - m_* = o(m_*) \ll \sqrt{\kappa(q_2)}$, so all hypotheses of Steps~1--2 persist on $G'$. Running Lemma~\ref{lem:lex_ramsey} ($C' = 10$) on $\widetilde{V}$ over $G^\circ$ extracts $H' \cong [63]^3$ where $\widetilde{V}$ is factor-$10$ growing along $\widetilde{j}_V = 3$. Applying the two-pass bootstrap of~\eqref{eq:slopelock} inside $H'$ at $m_H = (1,1,11), p'_H = (8,1,11), u_H = (3,3,12)$ and evaluating at $w_4 = (4,4,13) < w_5 = (6,6,15)$ together with their original $G'$-successors $w_4', w_5'$ locks a single constant $C_H > 0$ such that $2\kappa(z)|\widetilde{Y}_*(z) - \widetilde{Y}_*(m_H)| = C_H(1 + O(\mK_{K^*}))$ for all four vertices. Since $\kappa(w') \ll \kappa(w)$, Taylor-expanding $\widetilde{g}_{w'}'(\tau(w) - m_*) = \widetilde{g}_w'(\tau(w) - m_*)$ yields
\[
  |\tau(w) - m_*| \;=\; 2\kappa(w')|\widetilde{Y}_*(w') - \widetilde{Y}_*(w)|(1 + O(\mK_{K^*})) \;=\; C_H(1 + O(\mK_{K^*})) \qquad (w \in \{w_4, w_5\}),
\]
which contradicts $\tau \equiv m_*$ (if constant) and contradicts the fixed ratio separation between $w_4$ and $w_5$ (if non-constant).
\end{proof}

\begin{theorem}[Closure of the Full-Diameter Regime for All $r \in \{2, 3, 4\}$]
\label{thm:branchM1}
No Theorem~\ref{thm:hier_area} $K$-ellipse order $E : \Z^4 \to \Ell(K^2)$ \textup{(}$r \in \{2, 3, 4\}$\textup{)} satisfies the Near-$1$ Maximal-Width Property of Lemma~\ref{lem:submult}.
\end{theorem}

\begin{proof}
Passing to $K^* = K^{\N}/\mathcal{U}$ yields $E^* : \N^4 \to \Ell(K^{*2})$ preserving Theorem~\ref{thm:hier_area}(1)--(3) with $\mu_{\max}(E^*(x^{\mathrm{lo}}(B)) \subset E^*(x^{\mathrm{hi}}(B))) \in 1 - \mK_{K^*}$ on every $2^4$-box. Let $M_{\mathrm{th}}$ be the threshold of Theorem~\ref{thm:w2a}, and set $M_0' := \max(M_{\mathrm{th}} + 1, 6)$ and $N := R_{\mathrm{Prod}}^{(4)}(M_0' + 1; 8) + 1$. Normalize once at $E^*(N\one) = B^2_{K^*}$ with $E^*(\one)$'s major axis horizontal; then $\st_{K^*}(E^*(x)) = [-1, +1] \times \{0\}$ for all $x \in [N - 1]^4$. By Lemma~\ref{lem:clearance}, every single-lower-axis-vs-$x_4$ non-inclusion in $[N - 1]^4$ witnesses at standard part $p = (+1, 0)$ or $q = (-1, 0)$. Coloring $2^4$-boxes in $[N - 1]^4$ by $(\chi_1, \chi_2, \chi_3) \in \{p, q\}^3$ ($8$ colors) extracts $[M_0' + 1]^4$ on which every such non-inclusion in $\{2, \dots, M_0'\}^4$ failing in coordinate $j \in \{1, 2, 3\}$ witnesses at $\st_{K^*}(z_*) = \chi_j^*$.

For any $y_{\mathrm{top}} \in \{2, \dots, M_0'\}^4$, the canonical orientation-preserving affine map $T_{y_{\mathrm{top}}} : E^*(y_{\mathrm{top}}) \mapsto B^2_{K^*}$ has first coordinate $(T_{y_{\mathrm{top}}}(X, Y))_1 = X + O(\mK_{K^*})$ on $E^*(y_{\mathrm{top}})$, preserving both the full-diameter shadow $[-1, +1] \times \{0\}$ and the exact witness standard part $\st_{K^*}(T_{y_{\mathrm{top}}}(z_*)) = (\pm 1, 0)$ whenever $\|T_{y_{\mathrm{top}}}(z_*)\|_2 \le 1 + \eta$ ($\eta \in \mK_{K^*}$).
\begin{itemize}
  \item If $r \in \{3, 4\}$, Pigeonhole picks $a < b$ in $\{1, 2, 3\}$ with $\chi_a^* = \chi_b^*$ (WLOG $p$); fixing the unused coordinate at $2$ and applying $T_{y_{\mathrm{top}}}$ on $(x_a, x_b, x_4)$ contradicts Theorem~\ref{thm:w2a}.
  \item If $r = 2$ and $\chi_1^* = \chi_2^* = p$, reindex $(i, j, t) \in [4]^2 \times \{-1, 0, +1\} \mapsto (i + 1, j + 1, t + 3, t + 3) \in \{2, 3, 4, 5\}^2 \times \{(2, 2), (3, 3), (4, 4)\}$ and apply $T_{y_{\mathrm{top}}}$ at $y_{\mathrm{top}} = (4, 4, 3, 3)$ (which corresponds to $w = (3, 3)$ on slice $t = 0$). Slice~$0$ lies in Case~I with full-diameter inner shadow $[-1, +1] \times \{0\}$ and all nine witnesses of Lemma~\ref{lem:join_meet} in $I_p = [-\frac{1}{4}, \frac{1}{4}]$, giving the exact Theorem~\ref{thm:nonosc} contradiction via Lemmas~\ref{lem:osc_equiv}, \ref{lem:outer_curv}, \ref{lem:join_meet}, and~\ref{lem:chord_basin}.
  \item If $r = 2$ and $\chi_1^* \neq \chi_2^*$ (WLOG $\chi_1^* = \chi_3^* = p$), fixing $x_2 = 2$ and applying $T_{y_{\mathrm{top}}}$ on $(x_1, x_3, x_4)$ contradicts Theorem~\ref{thm:w2a}. \qedhere
\end{itemize}
\end{proof}

\subsection{Unified Two-Case Closure of Multi-Axis Exponential Area Growth}
\label{sec:wall2_closure}

For $x < y$ in $\Z^4$, define the central dilation factor $\Lambda(E(x) \subset E(y)) := \sup\{\lambda > 0 : c(E(x)) + \lambda(E(x) - c(E(x))) \subseteq E(y)\}$. We split Theorem~\ref{thm:hier_area}'s order $E : \Z^4 \to \Ell(K^2)$ by the exact logical dichotomy:
\begin{itemize}
  \item \textbf{Case~1 \textup{(Arbitrarily Large $\Lambda < 6$ Boxes)}:} $\forall M \in \N$, $\exists x_M \in \Z^4$ with $\Lambda(E(x_M) \subset E(x_M + (M - 1)\one)) < 6$.
  \item \textbf{Case~2 \textup{(Uniform Diagonal Dilation $\Lambda \ge 6$)}:} $\exists M_1 \in \N$ such that $\Lambda(E(x) \subset E(x + (M_1 - 1)\one)) \ge 6$ for all $x \in \Z^4$.
\end{itemize}

\subsubsection*{Closure of Case~1}

For each $M \in \N$, choose a Case-1 box $B_M := x_M + \{0, \dots, M - 1\}^4$ ($E_M(u) := E(x_M + u)$) with $\Lambda(E_M(\mathbf{0}) \subset E_M((M - 1)\one)) < 6$. For $u < v$ in $B_M$, define the affine-invariant \emph{polar contraction ratio}
\[
  \rho_{\mathrm{pol}}(u, v) \;:=\; \sup_{p_0 \in \intr(E_M(u))} \frac{\Area_K\big((E_M(v) - p_0)^\circ\big)}{\Area_K\big((E_M(u) - p_0)^\circ\big)} \;\in\; (0, 1].
\]

\begin{lemma}[Single-Pair Exact Polar Contraction Characterization]
\label{lem:proj_contract}
Let $K^*$ be any non-Archimedean real closed field with valuation ring $\OK_{K^*}$ and residue field $\R$, and let $B^2_{K^*} \subsetneq E_1$ satisfy $\Area_{K^*}(E_1)/\pi \in K^* \setminus \OK_{K^*}$. If $\rho_{\mathrm{pol}}(B^2_{K^*}, E_1) \in 1 - \mK_{K^*}$, then:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item $\st_{\R}(E_1)$ is an exact osculating horocycle parabola $\{y^2 \le 2(1 - x)\}$ \textup{(}up to rotation\textup{)} tangent to $\partial B^2_{\R}$ at a unique standard point;
  \item under any inverse affine normalization $T : E_1 \mapsto B^2_{K^*}$, there is an exact $K^*$-contact unit vector $q' \in \partial B^2_{K^*}$ such that, in the exact orthonormal frame $(q', q'^\perp)$ of $K^{*2}$, $E' := T(B^2_{K^*}) \subsetneq B^2_{K^*}$ satisfies $a := w_{E'}(q') = (\Area_{K^*}(E')/\pi)^{2/3}(1 + O(\mK_{K^*})) \in \mK_{K^*}$, $w_{E'}(q'^\perp) = \sqrt{a}(1 + O(\mK_{K^*}))$, $|\langle q', \Sigma(E') q'^\perp\rangle| \ll a^{3/2}$, $|\langle c(E'), q'^\perp\rangle| \ll \sqrt{a}$, and $\Delta_0 := 1 - h_{E'}(q') \ll a$.
\end{enumerate}
\end{lemma}

\begin{proof}
Pick $p_0 \in \intr(B^2_{K^*})$ achieving ratio $\ge 1 - \varepsilon$ ($\varepsilon \in \mK_{K^*}$), rotate so $p_0 = (r, 0)$, and set $E_1^{(t)} := p_0 + t(E_1 - p_0) \supseteq B^2_{K^*}$ with minimal $t \in (0, 1]$ touching $\partial B^2_{K^*}$ at $q \in \partial B^2_{K^*}$. Let $L_{p_0}$ be the affine map of Lemma~\ref{lem:curv_inv} and set $F^{(t)} := L_{p_0}((E_1^{(t)} - p_0)^\circ) \subseteq B^2_{K^*}$. Since scaling $E_1 - p_0$ by $t$ rescales its polar dual by $t^{-1}$ (multiplying polar area by $t^{-2}$), we have $1 - \varepsilon \le t^2 \Area_{K^*}(F^{(t)})/\pi \le t^2$, so $1 - t \in \mK_{K^*}$. By Lemma~\ref{lem:curv_inv} ($R(F^{(t)}; q^*) = 1/R(E_1^{(t)}; q)$) and Cavalieri's shear-invariant area formula with $a_x(F^{(t)}) \le 1$, $1 - \varepsilon \le R(E_1^{(t)}; q)^{-1/2} \le 1$, so $R_q := R(E_1^{(t)}; q) \in 1 + \mK_{K^*}$. Rotating $q \mapsto (1, 0)$ and writing $E_1^{(t)} = \{(y + \beta s)^2 \le 2 R_q s - \frac{R_q}{a_x} s^2\}$ ($s = 1 - x$, $a_x \in K^* \setminus \OK_{K^*}$), testing $B^2_{K^*} \subseteq E_1^{(t)}$ as $s \to 0^+$ forces $\beta \in \mK_{K^*}$, proving (1).

For (2), set $\hat{q} := p_0 + t^{-1}(q - p_0) \in \partial E_1$ and $q' := T(\hat{q}) \in \partial B^2_{K^*}$. Factoring $T(z) = O \circ T_0(p_0 + t(z - p_0))$ ($O \in \mathrm{O}(2)(K^*)$ sending $(1, 0) \mapsto q'$, $T_0(x, y) := (1 - \frac{1-x}{a_x}, \frac{y + \beta(1-x)}{\sqrt{R_q a_x}})$) yields $\Sigma(E') = t^2 O \Sigma_0 O^T$ and $c(E') = O(T_0((1 - t) p_0))$ directly; since $a = t a_x^{-1}$ and $|\beta|, 1 - t \in \mK_{K^*}$, all five bounds follow verbatim.
\end{proof}

\begin{theorem}[Refutation of Case~1 for All $r \in \{2, 3, 4\}$]
\label{thm:case1}
Case~1 yields a contradiction.
\end{theorem}

\begin{proof}
Split by the exact logical dichotomy on the Case-1 box family $\{B_M\}_{M \ge 1}$:

\emph{Branch~1A \textup{(}Uniform Polar Contraction\textup{)}.} Suppose there exists a fixed rational $\gamma_0 \in \Q \cap (1, \infty)$ such that for every $N \in \N$, some $B_M$ contains a product subgrid $S_1 \times \dots \times S_4 \cong [N]^4$ on which every $2^4$-box $Q$ has $\rho_{\mathrm{pol}}(u^{\mathrm{lo}}(Q), u^{\mathrm{hi}}(Q)) \le \gamma_0^{-1}$. Normalizing $E_M(\mathbf{0}) = B^2_K$ (so $(0, 0) \in \intr(E_M(u))$ for all $u \in B_M$), rotating so $h_{E_M((M - 1)\one)}(1, 0) < 6$, polar-dualizing around $(0, 0)$, and reversing coordinates gives $\widetilde{E}_N : [N]^4 \to \Ell(B^2_K)$ such that $I_0 := [0, \frac{1}{6}] \times \{0\} \subseteq \widetilde{E}_N(y) \subseteq B^2_K$ for all $y \in [N]^4$ and $\Area_K(\widetilde{E}_N(y + \one)) \ge \gamma_0\Area_K(\widetilde{E}_N(y))$. By Tarski--Seidenberg (fixed rational parameters $\frac{1}{6}$ and $\gamma_0$), real embeddings $\widetilde{E}_N^{\R}$ with the same properties exist for all $N$. Applying Lemma~\ref{lem:area_dichotomy} with $\varepsilon := \frac{\gamma_0 - 1}{2} > 0$ rules out area-pinching (as $1 + \varepsilon < \gamma_0$), so iterating Lemma~\ref{lem:area_dichotomy} / Theorem~\ref{thm:hier_area} and passing to $\widehat{K} = \R^{\N}/\mathcal{U}$ yields a Case-II order $\widehat{E} : \Z^4 \to \Ell(B^2_{\widehat{K}})$ still containing $I_0$ at every vertex, with exact exponential-axis count $r \in \{1, 2, 3, 4\}$. If $r = 1$, Sections~\ref{sec:subcaseII1}--\ref{sec:wall1} refute $\widehat{E}$; if $r \in \{2, 3, 4\}$, Lemma~\ref{lem:submult} forces $\widehat{E}$ into the Near-$1$ Maximal-Width Regime, which is refuted by Theorem~\ref{thm:branchM1}.

\emph{Branch~1B \textup{(}All-Osculating Limit $\to$ Two-Vertex $\mu$-Boost\textup{)}.} Otherwise Branch~1A fails: for every $n \in \N$ there is $N_n$ so no $B_M$ contains $[N_n]^4$ with $\rho_{\mathrm{pol}} \le 1 - \frac{1}{n}$ on all $2^4$-boxes. Two-coloring $2^4$-boxes in $B_{M_n}$ ($M_n := R_{\mathrm{Prod}}^{(4)}(\max(N_n, n + 5);\, 2)$) extracts $S^{(n)} \cong [\max(N_n, n + 5)]^4$ with $\rho_{\mathrm{pol}} > 1 - \frac{1}{n}$ on every $2^4$-box. Top-normalizing $E_{M_n}(u_{\max}^{(n)}) = B^2_K$ and passing to $K^* = K^{\N}/\mathcal{U}$ yields an embedding on $G^* := \N_0^4$ ($\N_0 := \{0, 1, 2, \dots\}$) with ambient top ellipse $E^*(u_{\max}^*) = B^2_{K^*}$ such that $\rho_{\mathrm{pol}}(E^*(u), E^*(u_{\max}^*)) \in 1 - \mK_{K^*}$ for every $u \in \N_0^4$.

Fix $M := \max(M_{\mathrm{2s}}, M_{\mathrm{sym}})$, re-normalize $E^*(M, M, M, 3) = B^2_{K^*}$, and inspect the three vertices $\mathbf{0} := (0,0,0,0)$, $u_A := (M, M, M, 2)$, and $u_B := (1, 1, 1, 3)$---all three having infinitesimal area for every $r \in \{2, 3, 4\}$ and $\rho_{\mathrm{pol}}(E^*(u), E^*(M, M, M, 3)) \in 1 - \mK_{K^*}$ by monotonicity of $\rho_{\mathrm{pol}}$. Lemma~\ref{lem:proj_contract}(2) supplies each $u \in \{\mathbf{0}, u_A, u_B\}$ with an exact $K^*$-contact direction $q_u'$ and normal half-width $a_0 \ll a_2 \ll a_3$. Rotate $B^2_{K^*}$ so $q_0 := \arg\max_{z \in E^*(\mathbf{0})}\|z\|_2 = (0, 1 - \Delta_0')$ ($\Delta_0' \ll a_0$) lies strictly on the positive $y$-axis. For $u \in \{u_A, u_B\}$, let $\alpha_u$ be the angle from $(0, +1)$ to $q_u'$; testing $q_0 \in E^*(\mathbf{0}) \subseteq E^*(u)$ in the $(q_u', q_u'^\perp)$ frame gives strip height $|\alpha_u| \le 3\sqrt{a_u}$, and writing $\alpha_u = \tau\sqrt{a_u}$ in the quadratic form of $E^*(u)$ yields $\tau^2 + (1 - \frac{1}{2}\tau^2)^2 + o(1) \le 1$, i.e., $\frac{1}{4}\tau^4 \le o(1)$, forcing $\tau \in \mK_{K^*}$ and hence $|\alpha_u| \ll \sqrt{a_u}$. Rotating Lemma~\ref{lem:A2_identity}(2) by $\alpha_u$ gives $w_{E^*(u)}(0, 1) = a_u(1 + o(1))$, $A_4(u) = 4(1 + o(1))$, $|A_2(u)| \ll a_u$, $|A_3(u)| \ll \sqrt{a_u}$, and $A_0(u) \ll 2 a_u a_0$. Setting
\[
  \mu \;:=\; \max_{u \in \{u_A, u_B\}}\!\left(\frac{|A_2(u)|}{a_u} + \frac{|A_3(u)|}{\sqrt{a_u}} + \left(\frac{a_0}{a_2}\right)^{1/2}\right) \in \mK_{K^*}, \qquad \rho^2 \;:=\; \sqrt{\mu}\, a_2,
\]
and applying $g_\rho \in \SO^+(2,1)(K^*)$ (Lemma~\ref{lem:exactQ}(4)) to $[M]^3 \times \{2, 3\}$ puts $E_A := g_\rho(E^*(u_A))$ in Case~I with $\tilde{A}_4(E_A) = 4\sqrt{\mu}(1 + o(1)) =: C_A \in \mK_{K^*}$ and lower coefficients $\ll C_A$, while $d_H(g_\rho(E^*(u_B)), B^2_{K^*}) \ll C_A$. Monotonicity $g_\rho(E^*(u_B)) \subseteq g_\rho(E^*(z, 3)) \subseteq B^2_{K^*}$ puts all of Slice~$3$ within $s_B \ll C_A$ of $B^2_{K^*}$, landing inside Definition~\ref{def:wall1} and contradicting Theorem~\ref{thm:wall1}.
\end{proof}

\subsubsection*{Closure of Case~2}

\begin{lemma}[$\Lambda$-Iteration Boost]
\label{lem:lambda_boost}
If $E_0 \subseteq E_1 \subseteq E_2$ are centrally symmetric convex bodies in $K^2$ with $c_0 + \Lambda_1(E_0 - c_0) \subseteq E_1$ and $c_1 + \Lambda_2(E_1 - c_1) \subseteq E_2$ \textup{(}$\Lambda_1, \Lambda_2 > 1$\textup{)}, then $c_0 + \Lambda_1(\Lambda_2 - 1)(E_0 - c_0) \subseteq E_2$.
\end{lemma}

\begin{proof}
For $v_0 \in E_0 - c_0$, $(c_0 - c_1) \pm \Lambda_1 v_0 \in E_1 - c_1$ implies $\Lambda_1 v_0, c_0 - c_1 \in E_1 - c_1$; taking the convex combination $\frac{1}{\Lambda_2}(c_0 - c_1) + \frac{\Lambda_2 - 1}{\Lambda_2}(\Lambda_1 v_0) \in E_1 - c_1$, scaling by $\Lambda_2$, and adding $c_1$ yields $c_0 + \Lambda_1(\Lambda_2 - 1) v_0 \in E_2$.
\end{proof}

By Lemma~\ref{lem:lambda_boost}, thinning by stride $n M_1$ and passing to $K^* = K^{\N}/\mathcal{U}$ turns Case~2 into an order $E : [M_0']^4 \to \Ell(K^{*2})$ (arbitrary $M_0'$) whose diagonal step $\one$ has \emph{all-direction infinite expansion}: $c(E(x)) + \Lambda^*(x)(E(x) - c(E(x))) \subseteq E(x + \one)$ with $\Lambda^*(x) \in K^* \setminus \OK_{K^*}$ (hereditary on subgrids).

\begin{lemma}[Diagonal Support-Axis Equivalence]
\label{lem:diag_axis}
On any Lemma~\ref{lem:lex_ramsey}(1) subgrid $[M']^4$ \textup{(}$M' \ge 5$, basepoint $m_0 \le \one$\textup{)} with all-direction infinite diagonal expansion, for every $u \in S^1_{K^*}$, $H_x^\pm(u) := h_{E(x)}(\pm u) - h_{E(m_0)}(\pm u)$ are non-constant and share the same top lex axis $j_+(u) = j_-(u)$.
\end{lemma}

\begin{proof}
We have $H_{x+\one}^\pm(u) \ge \frac{\Lambda^*(x) - 1}{2}\max(H_x^+(u), H_x^-(u)) > 0$. If $j_+(u) = a \neq b = j_-(u)$, setting $x = (1_a, 3_b, 1, 1)$, $x' = x + \one$, $y = (3_a, 1_b, 1, 1)$, $z = y + \one$ gives $H_z^-(u) \gg H_y^+(u) > H_{x'}^+(u) \gg H_x^-(u)$, contradicting $j_-(u) = b$ since $x_b = 3 > 2 = z_b$.
\end{proof}

\begin{lemma}[Angle-Containment Bound]
\label{lem:angle_bound}
For any $E_1 \subseteq E_2$ in $K^{*2}$ with major-axis directions $v_i = (\cos\theta_i, \sin\theta_i)$, we have $a_{\min}(E_1) \le a_{\min}(E_2)$, $a_{\max}(E_1) \le a_{\max}(E_2)$, and $a_{\max}(E_1)|\sin(\theta_2 - \theta_1)| \le a_{\min}(E_2)$.
\end{lemma}

\begin{proof}
Evaluate $w_{E_1}(u) \le w_{E_2}(u)$ at $u = v_2^\perp$ and $u = v_1$.
\end{proof}

\begin{theorem}[Refutation of Case~2]
\label{thm:case2}
There exists a finite integer $M_{\mathrm{C2}} \in \N$ such that no 4D ellipse order $E : [M_{\mathrm{C2}}]^4 \to \Ell(K^{*2})$ has all-direction infinite diagonal expansion.
\end{theorem}

\begin{proof}
Let $R_{\mathrm{lex}, 1}^{(4)}(m)$ be the 4D threshold of Lemma~\ref{lem:lex_ramsey}(1), and fix the four-fold iterated thresholds $N_0 := 6$, $N_{i+1} := R_{\mathrm{lex}, 1}^{(4)}(N_i)$ ($i = 0, 1, 2, 3$), $M_3 := N_4 + 2$, $M_2 := R_{\mathrm{lex}}^{(4)}(2 M_3 + 1, 4)$, and $M_{\mathrm{C2}} := R_{16\text{-col}}^{(4)}(M_2;\, 1)$ (4D vertex Product Ramsey for $16$ colors). Color each $x \in [M_{\mathrm{C2}}]^4$ by \emph{round} ($a_{\max}/a_{\min} \le 10$) vs.\ \emph{needle} ($> 10$) and the $\frac{\pi}{8}$-arc containing $\theta(x)$ ($16$ colors) to extract $[M_2]^4$. In the needle case with non-constant $\theta$, rotate so $\theta \in [-\frac{\pi}{16}, \frac{\pi}{16}]$, apply Lemma~\ref{lem:lex_ramsey} ($C' = 4$, top axis $k_\theta$, reflecting $Y \mapsto -Y$ if needed so $\sigma_{k_\theta} = +1$), and take odd slices $\{1, 3, \dots, 2 M_3 - 1\}$ along $k_\theta$ to obtain $[M_3]^4$ with global angle extrema $\mathbf{m}_\theta, \mathbf{M}_\theta$ satisfying uniformly:
\begin{itemize}
  \item \emph{shrinking:} $\theta(\mathbf{M}_\theta) - \theta(t + 1, \cdot) \le \frac{1}{4}(\theta(\mathbf{M}_\theta) - \theta(t, \cdot))$;
  \item \emph{comparable:} $\theta(t + 1, \cdot) - \theta(t, \cdot) \ge \Delta\theta$ and $\theta(\mathbf{M}_\theta) - \theta(\mathbf{m}_\theta) \le 12 M_3\Delta\theta$;
  \item \emph{growing:} $\theta(t, \cdot) - \theta(\mathbf{m}_\theta) \le \frac{1}{4}(\theta(t + 1, \cdot) - \theta(\mathbf{m}_\theta))$.
\end{itemize}
In the non-constant-angle needle case, rotate $\theta_* := \theta(\mathbf{M}_\theta)$ (shrinking/comparable) or $\theta(\mathbf{m}_\theta)$ (growing) to $0$, so every angle lies in $[-\frac{\pi}{8}, \frac{\pi}{8}]$ and obeys $|\theta(t, \cdot)|, |\theta(t + 1, \cdot)| \le 12 M_3|\theta(t + 1, \cdot) - \theta(t, \cdot)|$; in the constant-$\theta$ needle case ($\theta \equiv \theta_0$), rotate $\theta_0 \mapsto 0$ directly; in the round case ($a_{\max}/a_{\min} \le 10$), no rotation is needed.

Apply Lemma~\ref{lem:lex_ramsey}(1) four times in succession on $\{2, \dots, M_3 - 1\}^4 \cong [N_4]^4$ to $H_x^+(e_1)$, $H_x^-(e_1)$, $H_x^+(e_2)$, and $H_x^-(e_2)$ to extract $G_4 \cong [6]^4$. By Lemma~\ref{lem:diag_axis}, $S := \{j_+(e_1), j_-(e_1), j_+(e_2), j_-(e_2)\}$ has $|S| \le 2$, so $|S \cup \{k_\theta\}| \le 3 < 4$; choose $a \in \{1, 2, 3, 4\} \setminus (S \cup \{k_\theta\})$. Define the axis-aligned bounding box $\mathrm{Box}_{e_1, e_2}(E) := \{z \in K^{*2} : -h_E(-e_i) \le \langle z, e_i\rangle \le h_E(e_i),\; i = 1, 2\}$. Set $w_0 := (3,3,3,3)$, $p := w_0 + 2 e_a - \sum_{j \in S} e_j \in \{2, 3, 5\}^4$, $W := w_0 + e_{k_\theta}$ in the non-constant-$\theta$ needle case (or $W := w_0$ in the round and constant-$\theta$ needle cases), and $w_2 := W + \one \in \{4, 5\}^4$. Then $p \not\le w_2$ (since $(w_2)_a = 4 < 5 = p_a$), yet $p_j = 2 < 3 = (w_0)_j$ for all $j \in S$ implies $h_{E(p)}(\pm e_i) \le h_{E(w_0)}(\pm e_i)$ ($i = 1, 2$) by strict lex dominance, hence $E(p) \subseteq \mathrm{Box}_{e_1, e_2}(E(w_0))$. In the round case ($W = w_0$), $a_{\max}(w_0) \le 10 a_{\min}(w_0)$ directly gives $\mathrm{Box}_{e_1, e_2}(E(w_0)) \subseteq c(W) + 15(E(W) - c(W)) \subsetneq E(w_2)$. In the needle cases, either $\sin\theta \equiv 0$ (constant-$\theta$, $W = w_0$) or $|\sin\alpha| \le |\alpha| \le 2|\sin\alpha|$ on $[-\frac{\pi}{4}, \frac{\pi}{4}]$ with Lemma~\ref{lem:angle_bound} on $E(w_0) \subseteq E(W)$ yields $a_{\max}(w_0)\max(|\sin\theta(w_0)|, |\sin\theta(W)|) \le 24 M_3\, a_{\min}(W)$, giving
\[
  \mathrm{Box}_{e_1, e_2}(E(w_0)) \;\subseteq\; c(W) + (96 M_3 + 5)\big(E(W) - c(W)\big) \;\subsetneq\; E(w_2),
\]
contradicting $p \not\le w_2$.
\end{proof}

\begin{corollary}[Complete Refutation of Case~II]
\label{cor:frontB}
Combining Sections~\ref{sec:subcaseII1}--\ref{sec:wall2}, there exists a positive integer $M_{\mathrm{exp}} \in \N$ such that no planar ellipse order $E : [M_{\mathrm{exp}}]^4 \to \Ell(\R^2)$ satisfies $\Area(E(y, t + 1)) \ge 2\Area(E(y, t))$ for all $y \in [M_{\mathrm{exp}}]^3$ and $t \in [M_{\mathrm{exp}} - 1]$.
\end{corollary}

\section{Elementary Real-Field Refutation of the Near-Disk Regime and \texorpdfstring{$\Trig_{\le 2}(S^1)$}{Trig\_2(S1)}}
\label{sec:frontA}

Having refuted Case~II unconditionally at a finite threshold $M_{\mathrm{exp}} \ge 2$ (Corollary~\ref{cor:frontB}), we now refute Case~I directly over $\R$, completing Theorem~\ref{thm:main}(1) and deducing Theorem~\ref{thm:main}(2).

\begin{lemma}[North-Pole Polarity Transfer and Exact Boost Area Formula]
\label{lem:boost_area}
Let $K$ be any real closed field \textup{(}in particular $K = \R$\textup{)} and $E \subseteq B^2_K$ a closed ellipse with $d_H(E, B^2_K) \le \eta \le 10^{-3}$ and $\delta(E) := 1 - h_E(0, 1) \ge 0$. Then:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item $h_{E^\circ}(0, 1) - 1 \in \big[\delta(E),\; (1 + 20\eta)\delta(E)\big]$;
  \item for every $\rho \in K$ with $0 < \rho \le \sqrt{2\eta}$ \textup{(}with no upper bound on $\rho^{-2}\delta(E)$\textup{)}, the north-pole boost $g_\rho \in \SO^+(2,1)(K)$ satisfies
  \[
    \Area_K(g_\rho(E)) \;=\; \frac{\Area_K(E)}{\gamma_\rho(E)^{3/2}} \;=\; \frac{\pi}{\big(1 + \frac{1}{2}\rho^{-2}\delta(E)\big)^{3/2}}\,(1 + O(\eta)),
  \]
  where the multiplicative error factor lies in $[0.95, 1.05]$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Applying Lemma~\ref{lem:deriv_val} to $1 - h_E(\theta) \ge 0$ gives $|x_N| = |h_E'(\pi/2)| \le \sqrt{20\eta\,\delta(E)}$ for the north supporting point $p_N = (-h_E'(\pi/2), 1 - \delta(E)) \in \partial E$. Since $E$ has minimum boundary curvature radius $r_{\min} = a_{\min}^2/a_{\max} \ge (1 - \eta)^2 > 1 - 5\eta$, the inscribed disk of radius $r_{\min}$ at $p_N$ shows that the radial boundary intercept $r_E(0, 1) := \max\{t > 0 : (0, t) \in E\}$ satisfies $1 - \delta(E) \ge r_E(0, 1) \ge 1 - (1 + 12\eta)\delta(E)$, and $h_{E^\circ}(0, 1) = 1/r_E(0, 1)$ yields (1).

(2) By Lemma~\ref{lem:exactQ}(4), $M^*(g_\rho(E)) = \gamma_\rho(E)^{-1} G_\rho M^*(E) G_\rho^T$ with $\det G_\rho = 1$ and $\det M^*(E) = -\det\Sigma(E)$, giving $\Area_K(g_\rho(E)) = \Area_K(E)/\gamma_\rho(E)^{3/2}$ with $\Area_K(E) \in [\pi(1 - 3\eta), \pi]$. Expanding $\gamma_\rho(E) = \frac{1}{4}\rho^{-2} A_0(E) + \frac{1}{2}(1 - c_y^2 + \Sigma_{yy}) + \frac{1}{4}\rho^2 A_4(E)$ with $A_0(E) = 2\delta(E)(1 \pm \eta)$, $\frac{1}{2}(1 - c_y^2 + \Sigma_{yy}) = 1 \pm 2\eta$, and $0 \le \frac{1}{4}\rho^2 A_4(E) \le \eta^2$ yields $\gamma_\rho(E) = (1 + \frac{1}{2}\rho^{-2}\delta(E))(1 \pm 3\eta)$ for all $\rho \in (0, \sqrt{2\eta}]$.
\end{proof}

\begin{lemma}[Finite-Stage Exponential-Area Exclusion over $\R$]
\label{lem:A4}
Set $M_{\mathrm{A4}} := M_{\mathrm{exp}} + 3$, and let $E : [M_{\mathrm{A4}}]^4 \to \Ell(B^2_{\R})$ satisfy $d_H(E(x), B^2_{\R}) \le \eta \le 10^{-4}$ for all $x \in [M_{\mathrm{A4}}]^4$. Suppose that \textup{(}after rotating a direction $u_0 \in S^1_{\R}$ to $(0, +1)$ and relabeling the top axis to $x_4$\textup{)} the function $f(x) := h_{E(x)}(0, +1)$ is strictly increasing in a lexicographic order with top axis $x_4$ \textup{(}all signs $+1$\textup{)} whose unit $x_4$-steps $d_t(y) := f(y, t + 1) - f(y, t) > 0$ satisfy either $d_{t+1}(y') \le \frac{1}{100} d_t(y)$ uniformly \textup{(}factor-$100$ shrinking\textup{)} or $d_{t+1}(y') \ge 100\, d_t(y)$ uniformly \textup{(}factor-$100$ growing\textup{)}. Then a contradiction with Corollary~\ref{cor:frontB} ensues.
\end{lemma}

\begin{proof}
Write $\mathbf{M}_{\mathrm{A4}} := (M_{\mathrm{A4}}, M_{\mathrm{A4}}, M_{\mathrm{A4}})$ and $\one_3 := (1, 1, 1)$ for the extremal $3$-tuples on each $x_4$-slice.

In the \emph{shrinking case}, top-normalize $T_{\mathrm{top}} : E(\mathbf{M}_{\mathrm{A4}}, M_{\mathrm{A4}} - 1) \mapsto B^2_{\R}$ and post-compose with the unique rotation $R \in \SO(2)$ so $(R A_{\mathrm{top}})^T(0, 1) = \lambda(0, 1)$ ($\lambda > 0$). For every $x \in [M_{\mathrm{exp}}]^3 \times [M_{\mathrm{A4}} - 1]$, $R T_{\mathrm{top}}(E(x)) \subseteq B^2_{\R}$ satisfies $d_H \le \frac{\eta}{1 - \eta} < 2\eta < 10^{-3}$ and
\[
  \delta(x) \;:=\; 1 - h_{R T_{\mathrm{top}}(E(x))}(0, 1) \;=\; \lambda\big(f(\mathbf{M}_{\mathrm{A4}}, M_{\mathrm{A4}} - 1) - f(x)\big).
\]
For every $y \in [M_{\mathrm{exp}}]^3$ and $t \in [M_{\mathrm{exp}}]$, strict lex order on slice $M_{\mathrm{A4}} - 1$ bounds its slice width $W_{M_{\mathrm{A4}} - 1} := f(\mathbf{M}_{\mathrm{A4}}, M_{\mathrm{A4}} - 1) - f(\one_3, M_{\mathrm{A4}} - 1) < d_{M_{\mathrm{A4}} - 1}(\one_3) \le 10^{-4} d_t(y)$. Telescoping from $t$ to $M_{\mathrm{A4}} - 1$ gives $\lambda^{-1}\delta(y, t) \in [d_t(y), 1.03\, d_t(y)]$ and hence $\delta(y, t)/\delta(y, t + 1) \ge \frac{100}{1.03} > 97$. Setting $\rho := \sqrt{\min_{y \in [M_{\mathrm{exp}}]^3}\delta(y, M_{\mathrm{exp}})}$, we have $\delta(y, M_{\mathrm{exp}}) \ge \lambda d_{M_{\mathrm{exp}}}(y) > 0$, so $\rho \in (0, \sqrt{2(2\eta)}]$, and monotonicity gives $\frac{1}{2}\rho^{-2}\delta(y, t + 1) \ge \frac{1}{2}$. Applying Lemma~\ref{lem:boost_area}(2) yields
\[
  \frac{\Area\big(g_\rho(R T_{\mathrm{top}}(E(y, t + 1)))\big)}{\Area\big(g_\rho(R T_{\mathrm{top}}(E(y, t)))\big)} \;\ge\; 0.9\left(\frac{\delta(y, t)}{3\,\delta(y, t + 1)}\right)^{3/2} \;>\; 0.9\left(\frac{97}{3}\right)^{3/2} \;>\; 165 \;>\; 2,
\]
contradicting Corollary~\ref{cor:frontB}.

In the \emph{growing case}, bottom-normalize $T_0 : E(\one_3, 1) \mapsto B^2_{\R}$ with rotation $R$ so $(R A_0)^T(0, 1) = \lambda(0, 1)$ ($\lambda > 0$). Then $B^2_{\R} \subseteq R T_0(E(x)) \subseteq \frac{1}{1 - \eta} B^2_{\R}$ (so $0 \in \intr(R T_0(E(x)))$), and the polar dual $F(x) := (R T_0(E(x)))^\circ \subseteq B^2_{\R}$ obeys $d_H(F(x), B^2_{\R}) \le \eta < 10^{-3}$ with $\delta_F(x) := 1 - h_{F(x)}(0, 1) \in [(1 - 20\eta)\lambda(f(x) - f(\one_3, 1)),\; \lambda(f(x) - f(\one_3, 1))]$ by Lemma~\ref{lem:boost_area}(1). On $y \in [M_{\mathrm{exp}}]^3$ and $t \in \{3, \dots, M_{\mathrm{exp}} + 2\}$, telescoping from $1$ to $t$ gives $\delta_F(y, t + 1)/\delta_F(y, t) > 96$ and $\delta_F(y, 3) \ge (1 - 20\eta)\lambda d_2(y) > 0$. Reversing all four coordinates via $\widetilde{F}(\tilde{y}, \tilde{t}) := F(M_{\mathrm{exp}} + 1 - \tilde{y}_1, M_{\mathrm{exp}} + 1 - \tilde{y}_2, M_{\mathrm{exp}} + 1 - \tilde{y}_3, M_{\mathrm{exp}} + 3 - \tilde{t})$ and applying $g_\rho$ at $\rho := \sqrt{\min_{y}\delta_F(y, 3)} \in (0, \sqrt{\eta}]$ gives area ratio $> 0.9(96/3)^{3/2} > 162 > 2$ at every $\tilde{t}$-step, again contradicting Corollary~\ref{cor:frontB}.
\end{proof}

\begin{theorem}[Real-Field Refutation of the Near-Disk Regime]
\label{thm:frontA}
With $M_{\mathrm{exp}}$ from Corollary~\ref{cor:frontB}, set $M_{\mathrm{A4}} := M_{\mathrm{exp}} + 3$, $M_{\mathrm{fin}} := 1000^{M_{\mathrm{A4}}} + 2$, and $N_{\mathrm{A}} := R_{\mathrm{lex}}^{(4)}(M_{\mathrm{fin}}, 100)$. Then there is no order-embedding $E : [N_{\mathrm{A}}]^4 \to \Ell(B^2_{\R})$ with $d_H(E(x), B^2_{\R}) \le 10^{-4}$ for all $x \in [N_{\mathrm{A}}]^4$.
\end{theorem}

\begin{proof}
Suppose such an embedding $E : [N_{\mathrm{A}}]^4 \to \Ell(B^2_{\R})$ exists. For any properly nested ellipses $E_1 \subsetneq E_2$, mapping $E_2 \mapsto B^2_{\R}$ gives a nonzero nonnegative dual quartic $Q_{T(E_1)}(w) \in \R[w]_{\le 4}^+$ (Lemma~\ref{lem:exactQ}(1)), which has at most two real contact points on $S^1_{\R}$ (every real zero has even multiplicity $\ge 2$). Choosing $u_0 \in S^1_{\R}$ outside the finite union of at most $2\binom{N_{\mathrm{A}}^4}{2}$ bad tangency directions and rotating $u_0 \mapsto (0, +1)$ makes $f(x) := h_{E(x)}(0, +1)$ coordinatewise strictly increasing on $[N_{\mathrm{A}}]^4$.

Apply Lemma~\ref{lem:lex_ramsey} ($d = 4$, $C' = 100$) to $f$ on $[N_{\mathrm{A}}]^4$ to extract $[M_{\mathrm{fin}}]^4$ (all four axes active with signs $+1$; relabel top axis to $x_4$, steps $d_t(y) > 0$). If $d_t$ is factor-$100$ shrinking or growing, restricting to $[M_{\mathrm{A4}}]^4$ immediately contradicts Lemma~\ref{lem:A4}. If $d_t(y) \in [\Delta, 6\Delta]$ is universal comparable, retain the $M_{\mathrm{A4}}$ top-axis positions $t_j := 1000^{j-1}$ ($1 \le j \le M_{\mathrm{A4}}$, $t_{M_{\mathrm{A4}}} < M_{\mathrm{fin}}$) and restrict the other three coordinates to $[M_{\mathrm{A4}}]^3$. Every retained $x_4$-step $d_j^{\mathrm{ret}}(y) = \sum_{s = t_j}^{t_{j+1} - 1} d_s(y)$ obeys
\[
  \frac{d_{j+1}^{\mathrm{ret}}(y')}{d_j^{\mathrm{ret}}(y)} \;\ge\; \frac{999\cdot 1000^j\,\Delta}{6\cdot 999\cdot 1000^{j-1}\,\Delta} \;=\; \frac{1000}{6} \;>\; 166 \;>\; 100,
\]
which again immediately contradicts Lemma~\ref{lem:A4}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(1) and~(2)]
Part~(1) follows immediately from Theorem~\ref{thm:root_dichotomy}, Corollary~\ref{cor:frontB} (refuting Case~II at $M = M_{\mathrm{exp}}$), and Theorem~\ref{thm:frontA} (refuting Case~I at $N = N_{\mathrm{A}}, \varepsilon = 10^{-4}$); transfer to every real closed field $K$ holds by Tarski--Seidenberg. Since every finite $3$-dimensional poset is a planar ellipse order (Proposition~\ref{prop:3d_collinear}), the exact universality threshold is $d_{\max}(\Ell(\R^2)) = 3$.

For Part~(2), set $N_0 := N_{\mathrm{A}}$ and suppose $f : [N_0]^4 \to (\Trig_{\le 2}(S^1), \le_{\mathrm{pt}})$ is an order-embedding. Let $\gamma_0 := \min_{y \not\le y'}\max_{\theta}(f(y)(\theta) - f(y')(\theta)) > 0$, choose $0 < \delta_0 < \frac{\gamma_0}{8 N_0}$, and set $\tilde{f}(x) := f(x) + \delta_0(x_1 + x_2 + x_3 + x_4)$, so $\min_\theta(\tilde{f}(y) - \tilde{f}(x)) \ge \delta_0 > 0$ for all $x < y$ and $\max_\theta(\tilde{f}(y) - \tilde{f}(y')) > \frac{1}{2}\gamma_0$ for all $y \not\le y'$. Writing $\tilde{f}(x)(\theta) = a_0(x) + a_1(x)\cos\theta + b_1(x)\sin\theta + a_2(x)\cos 2\theta + b_2(x)\sin 2\theta$, define
\[
  c(x) \;:=\; \begin{pmatrix} a_1(x) \\ b_1(x) \end{pmatrix}, \qquad
  S(x) \;:=\; 2\begin{pmatrix} a_0(x) + a_2(x) & b_2(x) \\ b_2(x) & a_0(x) - a_2(x) \end{pmatrix},
\]
so $\tilde{f}(x)(\theta) = \langle c(x), u(\theta)\rangle + \frac{1}{2} u(\theta)^T S(x) u(\theta)$ identically. The planar ellipses $E_\varepsilon(x)$ with center $\varepsilon c(x)$ and shape $\Sigma_\varepsilon(x) = I_2 + \varepsilon S(x)$ satisfy $h_{E_\varepsilon(x)}(\theta) = 1 + \varepsilon\tilde{f}(x)(\theta) + O(\varepsilon^2)$ uniformly on $[N_0]^4 \times S^1_{\R}$. For all sufficiently small $\varepsilon > 0$, top-normalizing $E_\varepsilon(N_0\one) \mapsto B^2_{\R}$ gives an order-embedding $[N_0]^4 \to \Ell(B^2_{\R})$ with $d_H \le 10^{-4}$, contradicting Theorem~\ref{thm:frontA}.
\end{proof}

\section{Sharpness for Small Four-Dimensional Grids (\texorpdfstring{$M_0 \ge 6$}{M0 >= 6})}
\label{sec:sharpness}

We complement our impossibility theorem by proving that $[3]^4$ (and hence $[2]^4 \subset [3]^4$), $[4]^4$, and $[5]^4$ all admit planar ellipse inclusion representations.

\begin{proposition}[Closed-Form Planar Ellipse Embedding of ${[3]^4}$]
\label{prop:3grid}
Set $v_1 := (2, 0, 1)^T$, $v_2 := (0, 2, 1)^T$, $v_3 := (-2, 0, 1)^T$, $v_4 := (0, -2, 1)^T$. For any $0 < \varepsilon \le \frac{1}{100}$ and every $a = (a_1, a_2, a_3, a_4) \in \{0, 1, 2\}^4$, define
\[
  Q(a) \;:=\; \diag(1, 1, -1) - \varepsilon\sum_{k=1}^4 a_k\, v_k v_k^T, \qquad
  E(a) \;:=\; \big\{(x, y) \in \R^2 : (x, y, 1)\, Q(a)\, (x, y, 1)^T \le 0\big\}.
\]
Then every $E(a)$ belongs to $\Ell(\R^2)$ and $a \le b \iff E(a) \subseteq E(b)$ on $\{0, 1, 2\}^4$.
\end{proposition}

\begin{proof}
The top-left $2 \times 2$ block of $Q(a)$ is $\succeq (1 - 16\varepsilon) I_2 \succ 0$ and $B^2_{\R} \subseteq E(a)$, so $E(a) \in \Ell(\R^2)$. If $a \le b$, then $Q(a) - Q(b) = \varepsilon\sum_{k=1}^4 (b_k - a_k) v_k v_k^T \succeq 0$, whence $(x, y, 1) Q(b)(x, y, 1)^T \le (x, y, 1) Q(a)(x, y, 1)^T \le 0$ for all $(x, y) \in E(a)$, proving $E(a) \subseteq E(b)$.

Conversely, if $a \not\le b$, by quarter-turn $C_4$ symmetry assume $a_1 \ge b_1 + 1$ and note $b_k - a_k \le 2$ for $k = 2, 3, 4$. Let $p_* = (r_a, 0, 1)^T$ be the positive $x$-axis boundary intercept of $E(a)$ ($p_*^T Q(a) p_* = 0$). Since $B^2_{\R} \subseteq E(a) \subseteq E(2, 2, 2, 2)$, we have $1 \le r_a \le \sqrt{(1 + 8\varepsilon)/(1 - 16\varepsilon)} \le \sqrt{9/7} < 1.15$. Evaluating $Q(b)$ at $p_*$ yields
\[
  p_*^T Q(b) p_* \;=\; p_*^T\big(Q(b) - Q(a)\big) p_* \;\ge\; \varepsilon\Big((2 r_a + 1)^2 - 2\big(2 + (1 - 2 r_a)^2\big)\Big) \;=\; \varepsilon(2 r_a - 1)(5 - 2 r_a) \;\ge\; 3\varepsilon \;>\; 0,
\]
so $(r_a, 0) \in E(a) \setminus E(b)$ and $E(a) \not\subseteq E(b)$ (Figure~\ref{fig:cert_ellipses} illustrates the exact geometry at $\varepsilon = \frac{1}{100}$).
\end{proof}

\begin{figure}[htbp]
  \centering
  \resizebox{\textwidth}{!}{%
\begin{tikzpicture}[font=\sffamily, >=Latex]

\begin{scope}[xshift=0cm, yshift=0cm]
  \draw[draw=black!50, rounded corners=3pt, fill=white] (-4.1, -3.85) rectangle (4.1, 4.15);
  \node[font=\sffamily\bfseries\small, anchor=west] at (-3.82, 3.78)
    {(a) Exact $[3]^4$ Family ($\varepsilon = 1/100$, full plane)};

  \begin{scope}[scale=2.22, yshift=0.06cm]
    \draw[->, gray!60, line width=0.5pt] (-1.38, 0) -- (1.42, 0) node[right, font=\scriptsize, text=black!75] {$x$};
    \draw[->, gray!60, line width=0.5pt] (0, -1.30) -- (0, 1.34) node[right, font=\scriptsize, text=black!75] {$y$};

    \filldraw[fill=gray!8, draw=black!65, densely dotted, line width=0.95pt]
      (0,0) circle (1.1339);

    \filldraw[fill=blue!12, fill opacity=0.65, draw=blue!70!black, dash pattern=on 6pt off 2pt on 1.5pt off 2pt, line width=1.15pt]
      (-0.0435, 0) ellipse (1.0743 and 1.1243);

    \filldraw[fill=orange!24, fill opacity=0.58, draw=orange!80!black, dashed, line width=1.2pt]
      (0.0208, 0) ellipse (1.0259 and 1.0052);

    \filldraw[fill=green!14, fill opacity=0.75, draw=green!45!black, line width=0.95pt]
      (0,0) circle (1.0000);

    \draw[red!75!black, densely dashed, line width=0.8pt] (0.93, -0.34) rectangle (1.18, 0.34);

    \fill[red!75!black] (1.0468, 0) circle (0.030);

    \node[font=\scriptsize, text=orange!75!black, fill=white, inner sep=1pt] at (0.56, 0.28) {$a_1 \uparrow (+x)$};
    \node[font=\scriptsize, text=blue!70!black, fill=white, inner sep=1pt] at (-0.42, 0.56) {$a_2 \uparrow (+y)$};
    \node[font=\scriptsize, text=blue!70!black, fill=white, inner sep=1pt] at (-0.56, -0.24) {$a_3 \uparrow (-x)$};
    \node[font=\scriptsize, text=blue!70!black, fill=white, inner sep=1pt] at (0.00, -0.62) {$a_4 \uparrow (-y)$};

    \node[font=\scriptsize, text=green!35!black] at (0, 0.02) {$E(0,0,0,0) = B^2$};
  \end{scope}

  \draw[green!45!black, line width=1.1pt] (-3.25, -3.22) -- (-2.75, -3.22);
  \node[font=\scriptsize, anchor=west] at (-2.70, -3.22) {$E(0,0,0,0)$};
  \draw[orange!80!black, dashed, line width=1.2pt] (0.25, -3.22) -- (0.75, -3.22);
  \node[font=\scriptsize, anchor=west] at (0.80, -3.22) {$E(1,0,0,0)$};

  \draw[blue!70!black, dash pattern=on 6pt off 2pt on 1.5pt off 2pt, line width=1.15pt] (-3.25, -3.58) -- (-2.75, -3.58);
  \node[font=\scriptsize, anchor=west] at (-2.70, -3.58) {$E(0,2,2,2)$};
  \draw[black!65, densely dotted, line width=1.0pt] (0.25, -3.58) -- (0.75, -3.58);
  \node[font=\scriptsize, anchor=west] at (0.80, -3.58) {$E(2,2,2,2)$};
\end{scope}

\begin{scope}[xshift=8.65cm, yshift=0cm]
  \draw[draw=black!50, rounded corners=3pt, fill=white] (-4.1, -3.85) rectangle (4.1, 4.15);
  \node[font=\sffamily\bfseries\small, anchor=west] at (-3.82, 3.78)
    {(b) Zoom at $+x$: $E(1,0,0,0) \not\subseteq E(0,2,2,2)$};

  \begin{scope}[yshift=0.22cm]
    \draw[gray!45, line width=0.5pt] (-3.3, -2.55) rectangle (3.3, 2.55);
    \draw[->, gray!65, line width=0.5pt] (-3.3, 0) -- (3.48, 0) node[right, font=\scriptsize, text=black!75] {$x$};

    \foreach \xv in {0.95, 1.00, 1.05, 1.10, 1.15, 1.20} {
      \pgfmathsetmacro{\Xp}{(\xv - 1.075)*22.7586}
      \draw[gray!60] (\Xp, -2.55) -- (\Xp, -2.67);
      \node[font=\scriptsize, text=black!75, anchor=north] at (\Xp, -2.67) {$\xv$};
    }

    \begin{scope}
      \clip (-3.3, -2.55) rectangle (3.3, 2.55);

      \fill[red!22, fill opacity=0.78]
        plot[domain=-0.260:0.260, samples=40] ({(0.020833 + 1.025949*sqrt(1 - (\x/1.005195)^2) - 1.075)*22.7586}, {\x*7.55})
        -- plot[domain=0.260:-0.260, samples=40] ({(-0.043478 + 1.074285*sqrt(1 - (\x/1.124325)^2) - 1.075)*22.7586}, {\x*7.55})
        -- cycle;

      \draw[green!45!black, line width=1.15pt, domain=-0.34:0.34, samples=70, smooth]
        plot ({(sqrt(1 - \x*\x) - 1.075)*22.7586}, {\x*7.55});

      \draw[blue!70!black, dash pattern=on 6pt off 2pt on 1.5pt off 2pt, line width=1.45pt, domain=-0.34:0.34, samples=70, smooth]
        plot ({(-0.043478 + 1.074285*sqrt(1 - (\x/1.124325)^2) - 1.075)*22.7586}, {\x*7.55});

      \draw[orange!80!black, dashed, line width=1.55pt, domain=-0.34:0.34, samples=70, smooth]
        plot ({(0.020833 + 1.025949*sqrt(1 - (\x/1.005195)^2) - 1.075)*22.7586}, {\x*7.55});

      \draw[black!65, densely dotted, line width=1.15pt, domain=-0.34:0.34, samples=70, smooth]
        plot ({(sqrt(1.285714 - \x*\x) - 1.075)*22.7586}, {\x*7.55});
    \end{scope}

    \pgfmathsetmacro{\Xwit}{(1.04678 - 1.075)*22.7586}
    \pgfmathsetmacro{\Xblue}{(1.03081 - 1.075)*22.7586}
    \fill[red!75!black] (\Xwit, 0) circle (2.6pt);
    \fill[blue!70!black] (\Xblue, 0) circle (2.1pt);

    \draw[->, thick, red!75!black] (1.06, 1.66) -- (\Xwit + 0.08, 0.08);
    \node[font=\sffamily\bfseries\scriptsize, text=red!75!black, align=left, anchor=west, fill=white, inner sep=1.5pt]
      at (1.02, 1.92) {Witness $p_* = (r_a, 0)$\\[1pt]$r_a \approx 1.047 > 1.031$};

    \node[font=\scriptsize, text=green!40!black, anchor=east, fill=white, inner sep=1pt] at (-1.85, 0.35) {$E(0,0,0,0)$};

    \node[font=\scriptsize, text=blue!70!black, anchor=west, fill=white, inner sep=1pt] at (-1.20, 2.25) {$E(0,2,2,2)$};
    \draw[->, thin, blue!70!black] (-1.22, 2.25) -- (-1.68, 2.25);

    \node[font=\scriptsize, text=orange!75!black, anchor=east, fill=white, inner sep=1pt] at (0.20, -2.05) {$E(1,0,0,0)$};
    \draw[->, thin, orange!75!black] (-1.18, -2.05) -- (-1.34, -2.05);

    \node[font=\scriptsize, text=black!65, anchor=west, fill=white, inner sep=1pt] at (1.35, -1.95) {$E(2,2,2,2)$};
    \draw[->, thin, black!65] (1.33, -1.95) -- (0.72, -1.95);

    \draw[|<->|, thick, red!75!black] (\Xblue, -0.58) -- (\Xwit, -0.58);
    \draw[->, thin, red!75!black] (1.30, -0.78) -- ({(\Xblue+\Xwit)/2 + 0.12}, -0.58);
    \node[font=\scriptsize, text=red!75!black, anchor=west, fill=white, inner sep=1.2pt] at (1.32, -0.82) {Protrusion lune};
  \end{scope}

  \node[font=\scriptsize, text=black!75, align=center] at (0, -3.40)
    {Same 4-ray separation scales to $[4]^4$ ($256$)\\and $[5]^4$ ($625$) exact rational certificates};
\end{scope}

\end{tikzpicture}
}
  \caption{Exact geometry of Proposition~\ref{prop:3grid} at $\varepsilon = \frac{1}{100}$. \textbf{(a)}~Full-plane view of $E(0,0,0,0) = B^2_{\R}$, the incomparable pair $E(1,0,0,0)$ and $E(0,2,2,2)$, and the outer disk $E(2,2,2,2)$. \textbf{(b)}~Magnification around the positive $x$-axis showing the exact protrusion lune of $E(1,0,0,0) \setminus E(0,2,2,2)$ and the positive $x$-axis witness $p_* = (r_a, 0)$ ($r_a \approx 1.047 > 1.031$).}
  \label{fig:cert_ellipses}
\end{figure}

For $[4]^4$ and $[5]^4$, exact inclusion and non-inclusion are certified in exact rational arithmetic via the S-lemma (which characterizes containment of one quadratic sublevel set inside another by a single scalar multiplier). Represent each ellipse as $E_x = \{z \in \R^2 : (z, 1)^T Q_x (z, 1) \le 0\}$ with $Q_x \in \Sym_3(\Q)$ built from an exact rational center $c_x \in \Q^2$ and lower-triangular Cholesky factor $L_x = \begin{pmatrix} \ell_{00} & 0 \\ \ell_{10} & \ell_{11} \end{pmatrix}$ via
\[
  Q_x \;=\; \begin{pmatrix} A_x & -A_x c_x \\ -c_x^T A_x & c_x^T A_x c_x - 1 \end{pmatrix}, \qquad A_x \;=\; L_x L_x^T \;\succ\; 0.
\]
Strict containment $E_x \subset \intr(E_y)$ follows from exhibiting a rational $\lambda > 0$ such that all three leading principal Sylvester minors $M_1, M_2, M_3$ of $\lambda Q_x - Q_y$ are strictly positive. By transitivity of inclusion, certifying all $4 n^3(n - 1)$ covering edges $x \lessdot y$ establishes $E_x \subseteq E_y$ for every comparable pair $x \le y$ in $[n]^4$. Conversely, if $x \not\le y$ in $[n]^4$, then $x_k \ge t + 1$ and $y_k \le t$ for some coordinate $k \in \{1, 2, 3, 4\}$ and $t \in \{1, \dots, n - 1\}$, so $L_k(t + 1) \le x$ and $y \le U_k(t)$ (where $L_k(t + 1)$ has coordinate $k$ equal to $t + 1$ and all other coordinates $1$, while $U_k(t)$ has coordinate $k$ equal to $t$ and all other coordinates $n$); hence exhibiting exact rational witness points $p_* \in \Q^2$ satisfying $(p_*, 1)^T Q_{L_k(t+1)} (p_*, 1) < 0 < (p_*, 1)^T Q_{U_k(t)} (p_*, 1)$ on all $4(n - 1)$ critical incomparable pairs proves $E_x \not\subseteq E_y$ for every incomparable pair in $[n]^4$.

\begin{theorem}[Exact Rational S-Lemma Certificates for ${[4]^4}$ and ${[5]^4}$]
\label{thm:45grid}
Both $[4]^4$ and $[5]^4$ embed into $(\Ell(\R^2), \subseteq)$, verified in exact rational arithmetic \textup{(}Python \texttt{fractions.Fraction}, with no floating-point operations, via \texttt{python3 verify\_rational\_cert.py rational\_cert\_44.json rational\_cert\_54.json}\textup{)} using the ancillary files accompanying this paper summarized in Table~\ref{tab:certs}. Together with Theorem~\ref{thm:main}(1), this proves $6 \le M_0 < \infty$.
\end{theorem}

\begin{table}[htbp]
  \centering
  \footnotesize
  \caption{Exact rational S-lemma certificates verifying $[4]^4, [5]^4 \hookrightarrow (\Ell(\R^2), \subseteq)$.}
  \label{tab:certs}
  \begin{tabular}{@{}llrrl@{}}
    \toprule
    Ancillary file & Scope & Ellipses & Checks & SHA-256 prefix \\
    \midrule
    \texttt{verify\_rational\_cert.py} & Exact rational verifier & --- & Sylvester $M_1, M_2, M_3 > 0$ & \texttt{b2e8ec1ec63a...} \\
    \texttt{rational\_cert\_44.json} & $[4]^4$ (denom $10^7$) & $256$ & $768$ cov.\ + $12$ crit. & \texttt{76deb28a9d7e...} \\
    \texttt{rational\_cert\_54.json} & $[5]^4$ (denom $10^8$) & $625$ & $2{,}000$ cov.\ + $16$ crit. & \texttt{b58d6d3b7ebf...} \\
    \bottomrule
  \end{tabular}
\end{table}

\section{Discussion}
\label{sec:discussion}

The resolution of the Felsner--Fishburn--Trotter conjecture clarifies a fundamental phenomenon in geometric order theory highlighted by Fishburn and Trotter \cite{FishburnTrotter1999}: degrees-of-freedom counting \cite{AlonScheinerman1988} can strictly overshoot the true universality threshold of natural algebraic shape families. Just as circular disks ($\dof = 3$) already fail at dimension $3$ rather than $4$, planar ellipses ($\dof = 5$) fail at dimension $4$ rather than $6$---a gap of two full dimensions below the Alon--Scheinerman bound.

From a methodological standpoint, the proof reveals why the problem resisted direct metric or linearized approaches for nearly three decades. Two ellipses can cross four times, and affine stretch destroys circular symmetry, so the classical circle-order separation geometry breaks down completely. What restores rigidity is passing to the projective Klein-disk model and its exact nonnegative dual quartic $Q_E(w) \ge 0$ (Lemma~\ref{lem:exactQ}), together with $\SO^+(2,1)$ hyperbolic boosts. Remarkably, once the exponential-area regime (Case~II) is eliminated via curvature wedges, dual-quartic dip immunity, and the affine-invariant maximal-width ratio $\mu_{\max}$, the near-disk regime (Case~I) is refuted by a short elementary argument directly over $\R$---and carries the five-dimensional trigonometric space $\Trig_{\le 2}(S^1)$ down with it.

Four natural questions remain open and are directly illuminated by our results.

First, our proof establishes $6 \le M_0 < \infty$ for the smallest non-representable $4$-dimensional grid $[M_0]^4$, while the Ramsey machinery yields only a tower-type upper bound on $M_0$. Because the $4$-ray construction of Proposition~\ref{prop:3grid} and the rational certificates of Theorem~\ref{thm:45grid} already tighten margins noticeably from $[4]^4$ to $[5]^4$, finding the exact threshold $M_0$---and the smallest number of elements of any $4$-dimensional non-ellipse poset---is a compelling quantitative challenge.

\begin{problem}
Determine the exact minimal integer $M_0 \ge 6$ such that $[M_0]^4$ is not a planar ellipse containment order, and determine whether $[6]^4$ embeds into $(\Ell(\R^2), \subseteq)$.
\end{problem}

Second, Adaricheva, Agarwal, and Nevo \cite[Theorem~4.2]{AdarichevaAgarwalNevo2023}---building on Kincses \cite{Kincses2017}---proved that every finite poset is an ellipsoid containment order if the ambient Euclidean dimension $k$ is allowed to grow with the poset. For \emph{fixed} ambient dimension $k \ge 3$, ellipsoids in $\R^k$ form a $\big(\binom{k+2}{2} - 1\big)$-parameter family (e.g., $\dof = 9$ in $\R^3$), so Alon--Scheinerman gives $d_{\max}(\Ell(\R^k)) \le \binom{k+2}{2} - 1$. Our result establishes $d_{\max}(\Ell(\R^2)) = 3 < 5$, suggesting that fixed-space ellipsoid orders may likewise fail well below their parameter count.

\begin{problem}
For each fixed ambient dimension $k \ge 3$, determine the universality threshold dimension $d_{\max}(\Ell(\R^k))$ of ellipsoid containment orders in $\R^k$---in particular, whether $d_{\max}(\Ell(\R^3)) < 9$.
\end{problem}

Third, between circles ($\dof = 3$, $d_{\max} = 2$) and general ellipses ($\dof = 5$, $d_{\max} = 3$) sits the four-parameter family $\Ell(r)$ of \emph{similar} planar ellipses of fixed aspect ratio $r \in (0, 1)$, highlighted by Fishburn and Trotter \cite{FishburnTrotter2002}. They proved $d_{\max}(\Ell_0(r)) = 2$ for origin-centered similar ellipses and asked whether unrestricted centers suffice to represent all $3$-dimensional posets; Theorem~\ref{thm:main}(1) implies $d_{\max}(\Ell(r)) \le 3$, leaving only $d = 3$ open.

\begin{problem}[Fishburn--Trotter \cite{FishburnTrotter2002}]
Does every finite $3$-dimensional poset admit an inclusion representation by similar planar ellipses $\Ell(r)$ of fixed minor-to-major axis ratio $r \in (0, 1)$?
\end{problem}

Finally, consider the $(2k + 1)$-dimensional vector space $\Trig_{\le k}(S^1)$ of degree-$\le k$ trigonometric polynomials on $S^1$, ordered pointwise. Picking $k + 1$ distinct points $\theta_1, \dots, \theta_{k+1} \in S^1$ and setting $p_i(\theta) := \prod_{j \neq i}(1 - \cos(\theta - \theta_j)) \in \Trig_{\le k}(S^1)$ ($p_i \ge 0$, $p_i(\theta_j) = 0$ for $j \neq i$, $p_i(\theta_i) > 0$) yields a linear order-embedding $x \mapsto \sum_{i=1}^{k+1} r_i(x)\, p_i(\theta)$ of every finite $(k + 1)$-dimensional poset into $(\Trig_{\le k}(S^1), \le_{\mathrm{pt}})$, while Alon--Scheinerman \cite{AlonScheinerman1988} gives $d_{\max}(\Trig_{\le k}(S^1)) \le 2k + 1$. Thus $k + 1 \le d_{\max}(\Trig_{\le k}(S^1)) \le 2k + 1$ for every $k \ge 1$. For $k = 1$, circular-disk support functions $r + c_x\cos\theta + c_y\sin\theta$ identify $(\Disk(\R^2), \subseteq)$ directly with $(\Trig_{\le 1}(S^1), \le_{\mathrm{pt}})$ (after adding a positive constant so $r > 0$), so \cite{FelsnerFishburnTrotter1999} yields $d_{\max}(\Trig_{\le 1}(S^1)) = 2$; for $k = 2$, Theorem~\ref{thm:main}(2) pins down the exact value $d_{\max}(\Trig_{\le 2}(S^1)) = 3$. Determining whether this sharp $(k + 1)$ law persists at higher degrees bridges geometric containment orders with Chebyshev-system and trigonometric moment theory.

\begin{problem}
For each integer $k \ge 3$, determine the universality threshold dimension $d_{\max}(\Trig_{\le k}(S^1))$---in particular, whether $d_{\max}(\Trig_{\le k}(S^1)) = k + 1$ for all $k \ge 1$.
\end{problem}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author takes full responsibility for the paper.

\appendix

\section{Shrinking-Case Dual Verification of Lemma~\ref{lem:sym2}}
\label{app:sym2}

We record here the complete explicit verification of \emph{Case~II \textup{(}infinitesimally shrinking $a$\textup{)}} in Step~3 of Lemma~\ref{lem:sym2} on $S_4 \cong [605]^3$:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{$k_{\tilde{c}} = 2 \neq 1$, $\tilde{c}$ shrinking \textup{(}$L := 3$\textup{)} or comparable \textup{(}$L := 602$\textup{)}:} On $p = (1, 1, 2)$, $u = (1, L, 2)$, $v = (3, 1, 2)$, $w = (3, L, 2)$, $s = (3, L, 1)$ ($p \not\le s$), the inequality $\tilde{q}_s - \tilde{q}_p \ge \frac{1}{2}(\tilde{q}_w - \tilde{q}_u) + \frac{1}{2}(\tilde{q}_w - \tilde{q}_v) - (\tilde{q}_w - \tilde{q}_s)$ yields a positive semidefinite quadratic forcing $\tilde{q}_s \ge \tilde{q}_p$, contradiction.
  \item \emph{$k_{\tilde{c}} = 2 \neq 1$, $\tilde{c}$ growing:} On $p = (1, 1, 2) \le u = (3, 1, 2) \ge q = (3, 1, 1) \le s = (3, 4, 1)$ ($p \not\le s$), $\tilde{q}_s - \tilde{q}_p = (\tilde{q}_s - \tilde{q}_q) + (\tilde{q}_u - \tilde{q}_p) - (\tilde{q}_u - \tilde{q}_q)$ has $\Delta a(s - q), \Delta a(u - q) \le W_3^{(a)} \ll A := \Delta a(u - p)$ and $\Delta\tilde{c}(u - p), \Delta\tilde{c}(u - q) \le W_1^{(\tilde{c})} \le 10^{-4} C$ ($C := \Delta\tilde{c}(s - q)$), forcing $\tilde{q}_s \ge \tilde{q}_p$, contradiction.
  \item \emph{$k_{\tilde{c}} = 1$, $\tilde{c}$ growing \textup{(}$L := 2$\textup{)} or comparable \textup{(}$L := 600$\textup{)}:} On $p = (1, 1, 2) \le u = (3, 1, 2) \ge q = (3, 1, 1) \le s = (3 + L, 1, 1)$ ($p \not\le s$), the same bridge identity has $\Delta a(s - q), \Delta a(u - q) \ll A := \Delta a(u - p)$ and $\Delta\tilde{c}(u - p), \Delta\tilde{c}(u - q) \le 0.02 C$ ($C := \Delta\tilde{c}(s - q)$), forcing $\tilde{q}_s \ge \tilde{q}_p$, contradiction.
  \item \emph{$k_{\tilde{c}} = 1$, $\tilde{c}$ factor-$100$ shrinking \textup{(}relabeling $\{2, 3\}$ so $k_X \in \{1, 2\}$\textup{)}:}
  \begin{itemize}
    \item \emph{Pass~1:} On $w_0 = (9, 3, 2)$, $s_0 = (9, 3, 1)$, $p_0 = (3, 3, 2)$, $u_1 = (4, 3, 2)$ ($p_0 \not\le s_0$), $\tilde{q}_{u_1} - \tilde{q}_{p_0} + \tilde{q}_{w_0} - \tilde{q}_{u_1} < \tilde{q}_{w_0} - \tilde{q}_{s_0}$ with $\Delta a(w_0 - s_0) \ll \Delta a(w_0 - u_1) \ll \Delta a(u_1 - p_0)$, $\Delta\tilde{c}(w_0 - s_0) < 10^{-6}\Delta\tilde{c}(w_0 - u_1)$, and $\Delta\tilde{c}(w_0 - s_0) < 10^{-8}\Delta\tilde{c}(u_1 - p_0)$ forces $r(p_0 \to u_1) \asymp r(u_1 \to w_0)$, hence $\Delta\tilde{c}(3 \to 4) \gg \Delta\tilde{c}(4 \to 9) > W_6^{(\tilde{c})}$.
    \item \emph{Pass~2:} On $w_1^{\mathrm{top}} = (6, 3, 2)$, $s_1^{\mathrm{top}} = (6, 3, 1)$, $p_1 = (1, 1, 2)$ ($p_1 \not\le s_1^{\mathrm{top}}$), $v_1 = (1, 1, 2)$, $v_2 = (3, 3, 2)$ with $E_1 = (v_1 \to (2, 1, 2))$ and $E_2 = (v_2 \to (4, 3, 2))$, Pass~1 locks $\Delta a(w_1^{\mathrm{top}} - s_1^{\mathrm{top}}) \ll \Delta a(E_2) \ll \Delta a(E_1)$ and $\Delta\tilde{c}(w_1^{\mathrm{top}} - s_1^{\mathrm{top}}) \le W_6^{(\tilde{c})} \ll \Delta\tilde{c}(E_2) < \Delta\tilde{c}(E_1)$. Squeezing $e(v_i) \subseteq E_i$ ($\Delta a(e(v_i)) = (1 - o(1))\Delta a(E_i)$) at a witness $\widetilde{X}_* \neq 0$ of $p_1 \not\le s_1^{\mathrm{top}}$ locks $X_{\min}(v_i) - X_* = \widetilde{X}_*(1 + O(\mK_{K^*}))$ for $i = 1, 2$, contradicting constant $X_{\min}$ or~\eqref{eq:sym2_ratio}.
  \end{itemize}
\end{enumerate}

\section{Explicit Box Placements and Corner Box for Theorem~\ref{thm:hquad}}
\label{app:hquad}

\subsection*{Six Explicit Placements for Step~2 (Cases~1--3)}
Every index below lies strictly inside $S_3 \cong [1, 4m + 40]^3$ ($m := m_{\mathrm{box}}$, $B_{\mathrm{sup}}^\star = \prod_{j=1}^3\{i_j^{(1)} < \dots < i_j^{(m_{\mathrm{core}})}\} \subseteq B_{\mathrm{sup}}^\circ$) and satisfies~\eqref{eq:sep14} with $C_1 = 10^8 - 1$:
\begin{enumerate}[label=\textbf{Case~\arabic*.}, leftmargin=4.2em]
  \item[\textbf{1a.}] \emph{$k_2 = 3 \neq 1$, $h_0$ shrinking, $\alpha_2$ growing:} $B_{\mathrm{sup}}^\circ := [6, m+5] \times [m+5, 2m+4]^2$; $y := (3, i_2^{(6)}, i_3^{(1)})$, $u_1 := (i_1^{(1)}, i_2^{(6)}, i_3^{(1)})$, $u_0 := (i_1^{(1)}, i_2^{(1)}, i_3^{(1)})$, $z' := (i_1^{(4)}, i_2^{(5)}, i_3^{(1)}) \in B_{\mathrm{sup}}^\star$, $z := (i_1^{(4)}, i_2^{(5)}, 3m+10) > z'$ ($y_2 > z_2$). Write $h(z) - h(y) = (h(u_1) - h(y)) + (h(z) - h(u_0)) - (h(u_1) - h(u_0))$ with $N := h(u_1) - h(u_0)$ ($N(0) < d_6 \le C_1^{-3} S_1(0)$), $S_1 := (3, i_2^{(6)}, i_3^{(1)}) \to (4, i_2^{(6)}, i_3^{(1)}) \subset h(u_1) - h(y)$ inside $B_1^\circ := [3, m+2] \times [i_2^{(6)}, i_2^{(6)} + m - 1] \times [i_3^{(1)}, i_3^{(1)} + m - 1]$ (top $x_3 \le 3m+3$), and $P_{\mathrm{wide}} := h(z) - h(u_0)$ dominating $V_{\mathrm{pos}} := \{i_1^{(1)}, i_1^{(2)}, i_1^{(3)}\} \times \{i_2^{(1)}, i_2^{(2)}, i_2^{(3)}\} \times \{3m+8, 3m+9, 3m+10\}$ ($x_1 \ge 6$ gives $a_0 \le C_1^{-3} S_1(0)$, and $x_3 \ge 3m+8$ beats both $B_1^\circ, B_{\mathrm{sup}}^\circ$ by $\ge 5$ slices).
  \item[\textbf{1b.}] \emph{$k_2 = 3 \neq 1$, $h_0$ growing, $\alpha_2$ shrinking:} $B_{\mathrm{sup}}^\circ := [m+10, 2m+9]^3$; $y := (i_1^{(1)}, i_2^{(2)}, 2)$, $u_1 := (i_1^{(4)}, i_2^{(6)}, i_3^{(m_{\mathrm{core}})})$, $u_0 := (i_1^{(4)}, i_2^{(1)}, i_3^{(m_{\mathrm{core}})}) \in B_{\mathrm{sup}}^\star$, $z := (2m+14, i_2^{(1)}, i_3^{(m_{\mathrm{core}})}) > u_0$ ($y_2 > z_2$). Write $h(z) - h(y) = (h(z) - h(u_0)) + (h(u_1) - h(y)) - (h(u_1) - h(u_0))$ with $N := h(u_1) - h(u_0)$ ($N(0) < d_{2m+9} \le C_1^{-4} S_1(0)$), $S_1 := (2m+13, i_2^{(1)}, i_3^{(m_{\mathrm{core}})}) \to (2m+14, i_2^{(1)}, i_3^{(m_{\mathrm{core}})}) \subset h(z) - h(u_0)$ inside $B_1^\circ := [m+15, 2m+14] \times [i_2^{(1)} - m + 1, i_2^{(1)}] \times [i_3^{(m_{\mathrm{core}})} - m + 1, i_3^{(m_{\mathrm{core}})}]$ (bottom $x_3 \ge 35$), and $P_{\mathrm{wide}} := h(u_1) - h(y)$ dominating $V_{\mathrm{pos}} := \{i_1^{(1)}, i_1^{(2)}, i_1^{(3)}\} \times \{i_2^{(2)}, i_2^{(3)}, i_2^{(4)}\} \times \{2, 3, 4\}$ ($x_1 \le 2m+9$, $x_3 \le 4$ beats $B_1^\circ, B_{\mathrm{sup}}^\circ$ by $\ge 30$ slices).
  \item[\textbf{2a.}] \emph{$k_2 = 3 \neq 1$, both shrinking:} $B_{\mathrm{sup}}^\circ := [10, m+9]^2 \times [15, m+14]$; $y := (i_1^{(1)}, i_2^{(2)}, 2)$, $z := (i_1^{(6)}, i_2^{(1)}, i_3^{(1)}) \in B_{\mathrm{sup}}^\star$, $w := (i_1^{(6)}, i_2^{(5)}, i_3^{(1)}) \in B_{\mathrm{sup}}^\star$ ($y_2 > z_2$). Use the two-path split $h(w) - h(y) \ge \frac{1}{2}((h(w) - h(i_1^{(2)}, i_2^{(2)}, i_3^{(1)})) + (h(w) - h(i_1^{(4)}, i_2^{(2)}, 2)))$, with $N := h(w) - h(z)$ ($N(0) < d_{i_1^{(6)}} \le C_1^{-4} S_1(0)$), $S_1 := (i_1^{(2)}, i_2^{(2)}, i_3^{(1)}) \to (i_1^{(3)}, i_2^{(2)}, i_3^{(1)})$ inside $B_1^\circ := [i_1^{(2)}, i_1^{(2)} + m - 1] \times [i_2^{(2)}, i_2^{(2)} + m - 1] \times [i_3^{(1)}, i_3^{(1)} + m - 1]$ (bottom $x_3 \ge 15$), and $P_{\mathrm{wide}} := h(w) - h(i_1^{(4)}, i_2^{(2)}, 2)$ dominating $V_{\mathrm{pos}} := \{i_1^{(4)}, i_1^{(5)}, i_1^{(6)}\} \times \{i_2^{(2)}, i_2^{(3)}, i_2^{(4)}\} \times \{2, 3, 4\}$ ($x_1 \ge i_1^{(4)} \implies a_0 \le C_1^{-2} S_1(0)$, $x_3 \le 4$ beats $B_1^\circ, B_{\mathrm{sup}}^\circ$ by $\ge 11$ slices).
  \item[\textbf{2b.}] \emph{$k_2 = 3 \neq 1$, both growing:} $B_{\mathrm{sup}}^\circ := [m+10, 2m+9]^3$; $m_0 := (i_1^{(1)}, i_2^{(1)}, i_3^{(1)})$, $y := (i_1^{(1)}, i_2^{(5)}, i_3^{(1)})$, $z' := (i_1^{(6)}, i_2^{(4)}, i_3^{(1)}) \in B_{\mathrm{sup}}^\star$, $z := (i_1^{(6)}, i_2^{(4)}, 2m+16) > z'$ ($y_2 > z_2$). Use $h(z) - h(m_0) \ge \frac{1}{2}((h(i_1^{(6)}, i_2^{(4)}, i_3^{(1)}) - h(m_0)) + (h(i_1^{(3)}, i_2^{(4)}, 2m+16) - h(m_0)))$, with $N := h(y) - h(m_0)$ ($N(0) < d_{i_1^{(1)} - 1} \le C_1^{-5} S_1(0)$), $S_1 := (i_1^{(5)}, i_2^{(4)}, i_3^{(1)}) \to (i_1^{(6)}, i_2^{(4)}, i_3^{(1)})$ inside $B_1^\circ := [i_1^{(6)} - m + 1, i_1^{(6)}] \times [i_2^{(4)} - m + 1, i_2^{(4)}] \times [i_3^{(1)} - m + 1, i_3^{(1)}]$ (top $x_3 \le 2m+9$), and $P_{\mathrm{wide}} := h(i_1^{(3)}, i_2^{(4)}, 2m+16) - h(m_0)$ dominating $V_{\mathrm{pos}} := \{i_1^{(1)}, i_1^{(2)}, i_1^{(3)}\} \times \{i_2^{(1)}, i_2^{(2)}, i_2^{(3)}\} \times \{2m+14, 2m+15, 2m+16\}$ ($x_1 \le i_1^{(3)} \implies a_0 \le C_1^{-3} S_1(0)$, $x_3 \ge 2m+14$ beats $B_1^\circ, B_{\mathrm{sup}}^\circ$ by $\ge 5$ slices).
  \item[\textbf{3a.}] \emph{$k_2 = 1$, $h_0$ shrinking, $\alpha_2$ growing:} $B_{\mathrm{sup}}^\circ := [6, m+5] \times [10, m+9]^2$; $y := (2, i_2^{(5)}, i_3^{(1)})$, $u_1 := (i_1^{(1)}, i_2^{(5)}, i_3^{(1)})$, $u_0 := (i_1^{(1)}, i_2^{(1)}, i_3^{(1)})$, $z' := (i_1^{(m_{\mathrm{core}})}, i_2^{(4)}, i_3^{(4)}) \in B_{\mathrm{sup}}^\star$, $z := (m+12, i_2^{(4)}, i_3^{(4)}) > z'$ ($y_2 > z_2$). Write $h(z) - h(y) = (h(u_1) - h(y)) + (h(z) - h(u_0)) - (h(u_1) - h(u_0))$ with $N := h(u_1) - h(u_0)$ ($N(0) < d_6 \le C_1^{-4} S_1(0)$), $S_1 := (2, i_2^{(5)}, i_3^{(1)}) \to (3, i_2^{(5)}, i_3^{(1)}) \subset h(u_1) - h(y)$ inside $B_1^\circ := [2, m+1] \times [i_2^{(5)}, i_2^{(5)} + m - 1] \times [i_3^{(1)}, i_3^{(1)} + m - 1]$ (top $x_1 = m+1 < m+5$), and $P_{\mathrm{wide}} := h(z) - h(u_0)$ dominating $V_{\mathrm{pos}} := \{m+10, m+11, m+12\} \times \{i_2^{(1)}, i_2^{(2)}, i_2^{(3)}\} \times \{i_3^{(1)}, i_3^{(2)}, i_3^{(3)}\}$ ($x_1 \ge m+10$ gives $a_0 \le C_1^{-7} S_1(0)$ and beats $B_1^\circ, B_{\mathrm{sup}}^\circ$ by $\ge 5$ slices).
  \item[\textbf{3b.}] \emph{$k_2 = 1$, $h_0$ growing, $\alpha_2$ shrinking:} $B_{\mathrm{sup}}^\circ := [15, m+14] \times [m+10, 2m+9]^2$; $y := (2, i_2^{(2)}, i_3^{(2)})$, $u_1 := (i_1^{(m_{\mathrm{core}})}, i_2^{(5)}, i_3^{(5)})$, $u_0 := (i_1^{(m_{\mathrm{core}})}, i_2^{(1)}, i_3^{(5)}) \in B_{\mathrm{sup}}^\star$, $z := (m+20, i_2^{(1)}, i_3^{(5)}) > u_0$ ($y_2 > z_2$). Write $h(z) - h(y) = (h(z) - h(u_0)) + (h(u_1) - h(y)) - (h(u_1) - h(u_0))$ with $N := h(u_1) - h(u_0)$ ($N(0) < d_{m+14} \le C_1^{-5} S_1(0)$), $S_1 := (m+19, i_2^{(1)}, i_3^{(5)}) \to (m+20, i_2^{(1)}, i_3^{(5)}) \subset h(z) - h(u_0)$ inside $B_1^\circ := [21, m+20] \times [i_2^{(1)} - m + 1, i_2^{(1)}] \times [i_3^{(5)} - m + 1, i_3^{(5)}]$ (bottom $x_1 = 21 > 15$), and $P_{\mathrm{wide}} := h(u_1) - h(y)$ dominating $V_{\mathrm{pos}} := \{2, 3, 4\} \times \{i_2^{(2)}, i_2^{(3)}, i_2^{(4)}\} \times \{i_3^{(2)}, i_3^{(3)}, i_3^{(4)}\}$ ($x_1 \le 4$ gives $a_0 \le C_1^{-15} S_1(0)$ and beats $B_1^\circ, B_{\mathrm{sup}}^\circ$ by $\ge 11$ slices).
\end{enumerate}

\subsection*{Single $\rho_\Delta$-Minimal Corner Box $B_{\mathrm{corner}} \subset S_3$ for Step~3 Pass~1}
When some $c_j^* \neq 0$, place $B_{\mathrm{corner}} \subset S_3 \cong [L_3]^3$ (with $S_{\mathrm{Pass2}} = [2m + 31, L_3 - 2m - 30]^3$, leaving $\ge m + 3$ face margins on all six faces of $S_3$ for every $B_u$):
\begin{itemize}
  \item On each transverse axis $j \in \{2, 3\}$: $B_{\mathrm{corner}}^\circ$ sits on $[m + 4, 2m + 3]$ if $c_j^* \in \{0, +1\}$, or on $[L_3 - 2m - 3, L_3 - m - 4]$ if $c_j^* = -1$.
  \item On axis $x_1$: in Shrink, put $V_{\mathrm{pos}}$ on $[m + 4, m + 9]$ and $B_{\mathrm{corner}}^\circ$ on $[m + 17, 2m + 16]$ if $c_1^* \in \{0, +1\}$, or $V_{\mathrm{pos}}$ on $[L_3 - 2m - 18, L_3 - 2m - 13]$ and $B_{\mathrm{corner}}^\circ$ on $[L_3 - 2m - 5, L_3 - m - 6]$ if $c_1^* = -1$; in Grow, put $B_{\mathrm{corner}}^\circ$ on $[m + 4, 2m + 3]$ and $V_{\mathrm{pos}}$ on $[2m + 7, 2m + 12]$ if $c_1^* \in \{0, +1\}$, or $B_{\mathrm{corner}}^\circ$ on $[L_3 - 2m - 16, L_3 - m - 17]$ and $V_{\mathrm{pos}}$ on $[L_3 - m - 13, L_3 - m - 8]$ if $c_1^* = -1$.
\end{itemize}
Walking $v \to u$ from any $v \in V_4 \subset V_{\mathrm{pos}}$ to any $u \in S_{\mathrm{Pass2}}$ advances $\ge 12$ steps in the increasing-$\rho_\Delta$ direction along every active $c_j^* \neq 0$ axis (factor $> K_0^{12}$) while losing at most $K_0^{-2}$ along the $\le 2$ zero axes, giving $\rho_\Delta(e_{\mathrm{orig}}(u)) > K_0^{10}\rho_\Delta(e_{\mathrm{orig}}(v)) = 10^{100}\rho_\Delta(e_{\mathrm{orig}}(v))$.

\section{Explicit Box Placements for Theorem~\ref{thm:wall1} (Stage~2)}
\label{app:wall1}

\subsection*{Two-Zone Separation Condition and Stage~2 Case~1 Placements}
In Stage~2 Case~1, whenever $y \not\le z$ in $S$ satisfy $h(z, B) - h(y, B) \ge \frac{1}{2}(Q_1 + Q_2) - Q_3$ with $Q_i \ge 0$ inside exact $m_1^3$ $C_0$-balanced boxes $B_i \subseteq [2 m_1 + 2]^3 \subseteq S$ obeying~\eqref{eq:good_box} ($C_h = C_2 - 1 > 10^{12}(1 + C_0)^2$, $a_4^{\mathrm{sup}}(Q_2) := f_{Q_2}(0, -1)$) such that
\begin{equation}
  \label{eq:sep2z}
  \begin{aligned}
    h_0\text{-span}(B_1) &\le 1.01\, Q_1(0), & h_4\text{-span}(B_1) &\le 2 C_h^{-1} a_4^{\mathrm{sup}}(Q_2), \\
    h_4\text{-span}(B_2) &\le 1.01\, a_4^{\mathrm{sup}}(Q_2), & h_0\text{-span}(B_2) &\le 2 C_h^{-1} Q_1(0), \\
    h_0\text{-span}(B_3) &\le 2 C_h^{-1} Q_1(0), & h_4\text{-span}(B_3) &\le 2 C_h^{-1} a_4^{\mathrm{sup}}(Q_2),
  \end{aligned}
\end{equation}
every witness $w_* \in \mK_K$ yields a contradiction: if $Q_1(0) \ge C_h^{-1} a_4^{\mathrm{sup}}(Q_2)$, then $\frac{1}{2}(Q_1 + Q_2)(w_*) - Q_3(w_*) \ge 0.49 Q_1(0) > 0$; if $Q_1(0) < C_h^{-1} a_4^{\mathrm{sup}}(Q_2)$, splitting at $\rho_* := (Q_1(0)/a_4^{\mathrm{sup}}(Q_2))^{1/4}$ gives $\frac{1}{2} Q_1(w_*) - Q_3(w_*) \ge 0.47 Q_1(0) > 0$ on $|w_*| \le \rho_*$ and $\frac{1}{2} Q_2(w_*) - Q_3(w_*) \ge 0.47 a_4^{\mathrm{sup}}(Q_2) w_*^4 > 0$ on $|w_*| > \rho_*$ via~\eqref{eq:good_box} and Lemma~\ref{lem:exactQ}(3). All six sub-cases satisfy~\eqref{eq:sep2z}:
\begin{enumerate}[label=\textbf{1\alph*.}, leftmargin=3.5em]
  \item[\textbf{1a.}] \emph{$k^* = 1$, $h_4$ shrinking, $h_0$ growing:} $y := (1, 1, m_1 + 1)$, $u^* := (m_1, 1, m_1 + 1)$, $u_*^- := (m_1, 1, m_1)$, $z := (2 m_1 + 1, m_1, m_1)$; $Q_2 := h(u^*) - h(y)$ in $B_2 := [1, m_1]^2 \times [m_1 + 1, 2 m_1]$, $Q_1 := h(z) - h(u_*^-)$ in $B_1 := (\{m_1\} \cup [m_1 + 3, 2 m_1 + 1]) \times [1, m_1]^2$, $Q_3 := h(u^*) - h(u_*^-)$ in $B_3 := [m_1, 2 m_1 - 1] \times [1, m_1] \times [m_1, 2 m_1 - 1]$.
  \item[\textbf{1b.}] \emph{$k^* = 1$, $h_4$ growing, $h_0$ shrinking:} Same $y, u^*, u_*^-, z$ and boxes with swapped roles $Q_1 := h(u^*) - h(y)$ in $B_1 := [1, m_1]^2 \times [m_1 + 1, 2 m_1]$ and $Q_2 := h(z) - h(u_*^-)$ in $B_2 := (\{m_1\} \cup [m_1 + 3, 2 m_1 + 1]) \times [1, m_1]^2$.
  \item[\textbf{1c.}] \emph{$k^* = 2 \neq 1$, $h_4$ shrinking, $h_0$ growing:} $y := (1, 1, m_1 + 1)$, $u^* := (m_1, 1, m_1 + 1)$, $u_*^- := (m_1, 1, m_1)$, $z := (2 m_1 - 1, 2 m_1 + 1, m_1)$; $Q_2 := h(u^*) - h(y)$ in $B_2 := [1, m_1]^2 \times [m_1 + 1, 2 m_1]$, $Q_1 := h(z) - h(u_*^-)$ in $B_1 := [m_1, 2 m_1 - 1] \times (\{1\} \cup [m_1 + 3, 2 m_1 + 1]) \times [1, m_1]$, $Q_3 := h(u^*) - h(u_*^-)$ in $B_3 := [m_1, 2 m_1 - 1] \times [1, m_1] \times [m_1, 2 m_1 - 1]$.
  \item[\textbf{1d.}] \emph{$k^* = 2 \neq 1$, $h_4$ growing, $h_0$ shrinking:} Swap $(x_1 \leftrightarrow x_2, h_4 \leftrightarrow h_0)$ in 1c.
  \item[\textbf{1e.}] \emph{$k^* = 2 \neq 1$, both shrinking:} $y := (1, 1, m_1 + 1) \not\le (m_1, m_1, m_1) =: z$, join $w := (m_1, m_1, m_1 + 1)$, $Q_2 := h(w) - h(1, m_1, m_1 + 1)$ in $B_2 := [1, m_1] \times [m_1, 2 m_1 - 1] \times [m_1 + 1, 2 m_1]$, $Q_1 := h(w) - h(m_1, 1, m_1 + 1)$ in $B_1 := [m_1, 2 m_1 - 1] \times [1, m_1] \times [m_1 + 1, 2 m_1]$, $Q_3 := h(w) - h(z)$ in $B_3 := [m_1, 2 m_1 - 1]^3$.
  \item[\textbf{1f.}] \emph{$k^* = 2 \neq 1$, both growing:} $m := (m_1, m_1, m_1)$, $y := (m_1, m_1, m_1 + 1) \not\le (2 m_1 - 1, 2 m_1 - 1, m_1) =: z$, $Q_2 := h(2 m_1 - 1, m_1, m_1) - h(m)$ in $B_2 := [m_1, 2 m_1 - 1] \times [1, m_1]^2$, $Q_1 := h(m_1, 2 m_1 - 1, m_1) - h(m)$ in $B_1 := [1, m_1] \times [m_1, 2 m_1 - 1] \times [1, m_1]$, $Q_3 := h(y) - h(m)$ in $B_3 := [1, m_1]^2 \times [2, m_1 + 1]$.
\end{enumerate}

\subsection*{Stage~2 Case~2 Comparison Placements (Subcases~2a and~2b)}
Inside $[2 m_1 + 3]^3 \subseteq G$ (picking $j = 1$ first if $c_1^* \neq 0$, else $j \in \{2, 3\}$ and swapping $x_2 \leftrightarrow x_3$ if $j = 3$):
\begin{itemize}
  \item \emph{Growing:} Set $m := (1, m_1, m_1)$, $y := (1, m_1, m_1 + 1)$, $u := (m_1 + 2, m_1, m_1)$, $v := (2 m_1 + 2, m_1, m_1)$, $w := (2 m_1 + 2, 2 m_1 + 2, m_1)$, and $z := v$ (in Subcase~2a with $j = 1$, or in Subcase~2b) or $z := w$ (in Subcase~2a with $j \in \{2, 3\}$). Write $h(z) - h(y) = P_1 + P_2 - P_3$ with exact $m_1^3$ product boxes: $P_1 := h(u) - h(m)$ inside $B_1 := (\{1\} \cup [4, m_1 + 2]) \times [1, m_1]^2$; $P_2 := h(z) - h(u)$ inside $B_2 := (\{m_1 + 2\} \cup [m_1 + 4, 2 m_1 + 2]) \times [1, m_1]^2$ (for $z = v$) or $B_2 := (\{m_1 + 2\} \cup [m_1 + 4, 2 m_1 + 2]) \times (\{m_1\} \cup [m_1 + 4, 2 m_1 + 2]) \times [1, m_1]$ (for $z = w$); and $P_3 := h(y) - h(m)$ inside $B_3 := [1, m_1]^2 \times [2, m_1 + 1]$ (top $x_1$-slice $m_1 = u_1 - 2$, giving $A_0(B_3) \le 5 C_h^{-2} P_1(0)$ and $a_4(B_3) \le 5 C_h^{-2} f_{P_1}(0, -1)$).
  \item \emph{Shrinking:} Set $u_{\mathrm{join}} := (2 m_1 + 2, m_1 + 3, m_1 + 3)$, $z_{\mathrm{rev}} := (2 m_1 + 2, m_1 + 3, m_1 + 2)$, $u_{\mathrm{rev}} := (m_1 + 1, m_1 + 3, m_1 + 3)$, and $y_{\mathrm{rev}} := (1, m_1 + 3, m_1 + 3)$ (in Subcase~2a with $j = 1$, or in Subcase~2b) or $y_{\mathrm{rev}} := (1, 1, m_1 + 3)$ (in Subcase~2a with $j \in \{2, 3\}$). Write $h(z_{\mathrm{rev}}) - h(y_{\mathrm{rev}}) = P_1 + P_2 - P_3$ with exact $m_1^3$ product boxes: $P_1 := h(u_{\mathrm{rev}}) - h(y_{\mathrm{rev}})$ inside $B_1 := (\{1\} \cup [3, m_1 + 1]) \times [m_1 + 3, 2 m_1 + 2]^2$ (for $j = 1$ or Subcase~2b) or $B_1 := (\{1\} \cup [3, m_1 + 1]) \times (\{1\} \cup [5, m_1 + 3]) \times [m_1 + 3, 2 m_1 + 2]$ (for $j \in \{2, 3\}$); $P_2 := h(u_{\mathrm{join}}) - h(u_{\mathrm{rev}})$ inside $B_2 := (\{m_1 + 1\} \cup [m_1 + 4, 2 m_1 + 2]) \times [m_1 + 3, 2 m_1 + 2]^2$ (bottom corner $u_{\mathrm{rev}}$, top $x_1$-slice $2 m_1 + 2 = (u_{\mathrm{join}})_1$); and $P_3 := h(u_{\mathrm{join}}) - h(z_{\mathrm{rev}})$ inside $B_3 := [m_1 + 3, 2 m_1 + 2]^2 \times [m_1 + 2, 2 m_1 + 1]$ (bottom $x_1$-slice $m_1 + 3 = (u_{\mathrm{rev}})_1 + 2$).
\end{itemize}
In Subcase~2a, splitting witnesses at $c_1\max(R(u), R(z))$ (growing) or $c_1\max(R_{\mathrm{rev}}(y_{\mathrm{rev}}), R_{\mathrm{rev}}(u_{\mathrm{rev}}))$ (shrinking) gives $P_1 + P_2 - P_3 > 0$. In Subcase~2b with $r_G \gtrsim 1$ (unboosted), or with $r_G \in \mK_K$ and $p_1 = (0, +1)$ or $p_1 = (0, -1)$ (inside $[2 m_1 + 3]^3 \subseteq G^\star$), balanced scales on $B_1, B_3$ give $P_1(w_*) \ge \frac{1}{2} P_1(0) \gg 6 C_h^{-2} P_1(0) \ge P_3(w_*)$ (or symmetrically at $(0, -1)$), yielding a contradiction even when $P_3(0) = 0$ or $f_{P_3}(0, -1) = 0$.

\end{document}